\def\IVAuthor{Ziheng Wang}
\def\LUTitle{Arithmeticity of rational two-parabolic groups}
\def\LUSubject{Congruence subgroups, matrix membership and unipotent elements}
\def\LURunning{ARITHMETICITY}

\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=26mm,right=26mm,top=24mm,bottom=24mm,headheight=23pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.94]{inconsolata}
\usepackage[final]{microtype}
\usepackage{xcolor,titlesec,booktabs,array,enumitem,fancyhdr}
\definecolor{ink}{HTML}{142F44}
\definecolor{teal}{HTML}{056B68}
\definecolor{body}{HTML}{182734}
\definecolor{slate}{HTML}{446179}
\definecolor{rulecolor}{HTML}{C5D7DA}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdfauthor={\IVAuthor},
  pdftitle={\LUTitle},
  pdfsubject={\LUSubject},
  pdfkeywords={rational matrix groups, parabolic generators, arithmeticity, matrix membership, S-arithmetic groups}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[1]
\renewcommand{\headrulewidth}{.45pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\textcolor{teal}{\thesection}}{.55em}{}
\titlespacing*{\section}{0pt}{15pt}{8pt}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\textcolor{teal}{\thesubsection}}{.6em}{}
\titlespacing*{\subsection}{0pt}{11pt}{5pt}
\titleformat{\paragraph}[runin]{\sffamily\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\paragraph}{0pt}{7pt}{.5em}
\newtheoremstyle{lu}{8pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{lu}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\code}[1]{\textcolor{ink}{\texttt{#1}}}
\newcommand{\chapterline}{{\color{teal}\rule{\linewidth}{1.25pt}}\par}
\newcommand{\minorheading}[1]{\par\medskip\noindent\textsf{\textbf{\color{teal}#1}}\par\nobreak\smallskip}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Comm}{Comm}
\newcommand{\cC}{\mathcal C}
\newcommand{\cP}{\mathcal P}

\newcommand{\Ga}{\Gamma}
\newcommand{\La}{\Lambda}
\newcommand{\ep}{\varepsilon}
\newcommand{\dn}{\operatorname{den}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\bbF}{\mathbb F}

\begin{document}
\color{body}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\sffamily\bfseries\small\color{teal}PREPRINT\hfill 15 DECEMBER 2026}\par
\noindent\chapterline
\vspace{6mm}
\noindent{\raggedright\sffamily\bfseries\fontsize{25}{29}\selectfont\color{ink}
Arithmeticity of rational\\two-parabolic groups\par}
\vspace{4mm}
\noindent{\sffamily\bfseries\large\color{ink}\IVAuthor\par}
\vspace{2mm}
\noindent{\sffamily\color{slate}Relations in two-parabolic groups\enspace
\textperiodcentered\enspace Paper IV\par}
\minorheading{Abstract}
\noindent
Let \(q=s/t\) be a rational number in lowest terms with \(t>0\) and
\(0<|q|<4\). We prove that the upper and lower elementary shears
with parameters \(1\) and \(q\) generate exactly the subgroup of
\(\mathrm{SL}_2(\mathbb{Z}[1/t])\) fixing the first basis vector
modulo \(s\). Its index is \(s^2\prod_{p\mid |s|}(1-p^{-2})\).
This resolves Hao's Conjecture~1.2 and gives a membership test for
rational matrices.

We also classify the subgroups of \(\mathrm{SL}_2(\mathbb{Q})\)
that are dense in \(\mathrm{SL}_2(\mathbb{R})\) and contain a
nonidentity unipotent. Up to rational conjugacy these are exactly
the congruence subgroups over rings obtained by inverting a nonempty
set of primes in \(\mathbb{Z}\). This set consists of the primes at
which the group is unbounded. It is finite precisely when the group
is finitely generated.

The main step constructs a nonintegral upper translation. We compare
integral matrices in real shells with bounded matrices of prescribed
denominator. Finite counts of word products and congruence classes
give two moment inequalities. Iterating them produces a column
with a small nonzero lower numerator. A character sum argument
using primes with smooth predecessor then gives the translation.
Both main theorems are formalized in Lean~4.
\minorheading{A guide to the proof}
\noindent
Section~\ref{sec:algebra} shows why one new translation suffices.
The count producing it occupies Sections~\ref{sec:geometry}--\ref{sec:smooth}.
Section~\ref{sec:dense} passes from two generators to arbitrary
rational subgroups. Section~\ref{sec:scope} matches the argument
to the companion Lean development.

\medskip
\noindent{\sffamily\small\color{slate}\textbf{MSC 2020}\quad
20H05, 20G30, 11L40, 11N36\par}
\noindent{\sffamily\small\color{slate}\textbf{Keywords}\quad
arithmeticity, parabolic generators, congruence subgroups, matrix membership\par}
\vfill
\noindent{\color{rulecolor}\rule{\linewidth}{.6pt}}\par
\noindent{\small OpenAI Codex contributed substantially to the derivations,
formalization, testing and writing. This preprint has not undergone
independent peer review.\par}
\clearpage
\markboth{Contents}{}
\pdfbookmark[1]{Contents}{toc}
\begingroup
\setlength{\parskip}{0pt}
\setlength{\parindent}{0pt}
\makeatletter
\renewcommand*{\l@section}[2]{%
  \vspace{3pt}\@dottedtocline{1}{0em}{2.25em}{#1}{#2}}
\section*{Contents}
\@starttoc{toc}
\makeatother
\endgroup
\vfill
\minorheading{Notation}
\noindent
The first basis vector is \(e_1=(1,0)^{\mathsf T}\).
The height \(\norm g\) is the maximum absolute entry, and \(D(g)\)
is the least positive integer clearing the entries of \(g\).
For prime \(p\), \(e_p(g)\) is the exponent of \(p\) in \(D(g)\).
The natural numbers include zero. A product over primes dividing
a nonzero integer counts each distinct prime once.
\clearpage

\section{Statements and proof strategy}\label{sec:main}

For \(x\in\Q\) let
\[
 U(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\qquad
 L(x)=\begin{pmatrix}1&0\\x&1\end{pmatrix}.
\]
Write \(q=s/t\) in lowest terms with \(t>0\). Our notation is
\[
 \Gamma_q=\langle U(1),L(q)\rangle,\qquad
 R_t=\Z[1/t],\qquad M_t=\SL(R_t),\qquad \La=\SL(\Z).
\]
The notation \(\Ga_1(s,R_t)\) means the subgroup of \(M_t\) fixing
\((1,0)^{\mathsf T}\) modulo \(sR_t\). In particular, both diagonal
entries are congruent to \(1\) and the lower left entry is congruent
to zero.

\begin{theorem}\label{thm:main}
If \(0<|q|<4\), then
\[
 \Gamma_q=\Ga_1(s,R_t),\qquad
 [M_t:\Gamma_q]=s^2\prod_{p\mid s}(1-p^{-2}).
\]
\end{theorem}

Here and below the empty product is one. Thus membership of a
determinant-one rational matrix is decided by checking its denominators
and its first column modulo \(sR_t\). For \(x,y\in\Q\) with \(0<|xy|<4\),
conjugation by \(\diag(x^{-1},1)\) sends \(\langle U(x),L(y)\rangle\)
to \(\Gamma_{xy}\). The index formula applies in the resulting
coordinates with \(q=xy\).

For a set \(S\) of primes let \(R(S)=\Z[1/p:p\in S]\). Write
\(\Ga(m,R)\) for the kernel of reduction of \(\SL(R)\) modulo
\(mR\). We call any subgroup of \(\SL(R)\) containing this kernel
for some integer \(m>0\) a congruence subgroup.

\begin{theorem}\label{thm:dense}
For \(G\le\SL(\Q)\) the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \(G\) is dense in \(\SL(\R)\) and contains a nonidentity
unipotent.
\item After conjugation by a matrix in \(\mathrm{GL}_2(\Q)\),
\(G\) is a congruence subgroup of \(\SL(R(S))\) for a nonempty,
possibly infinite, set \(S\) of primes.
\end{enumerate}
In this case \(S\) is exactly the set of primes at which \(G\)
is unbounded. The group is finitely generated if and only if
\(S\) is finite. For finite \(S\), it is commensurable with
\(M_T\) for \(T=\prod_{p\in S}p\).
\end{theorem}

Two subgroups are commensurable when their intersection has finite
index in both. We reserve the usual \(S\)-arithmetic terminology
for finite \(S\).

\subsection{Relation to the literature}

The equality in Theorem~\ref{thm:main} is
Hao's Conjecture~1.2 \cite{Hao}. For \(0<q<4\) with prime denominator,
interchanging the two coordinate axes gives the group and the index
in Nyberg-Brodda's Conjecture~1 \cite{NB}. This interchange takes
\(U(1),L(q)\) to \(L(1),U(q)\) and exchanges the two off-diagonal
congruence conditions. The index is the second Jordan totient of
\(|s|\).

Brody, Fisher, Mj and van Limbeek \cite[Theorem~3.10]{BFMvL} deduced
finite index for nonintegral rational parameters in this interval from
the Greenberg--Shalom commensurator hypothesis. Detinko, Flannery
and Hulpke \cite[Theorem~3.7]{DFH} computed the arithmetic closure
for a symmetric normalization. Finite congruence images alone would
require a separate closedness argument to give membership in the
generated group.

Hao's Theorem~D \cite{Hao} relates arithmeticity to the stabilizer
of infinity. The criterion in Proposition~\ref{alg:criterion}
uses a specific enlargement of that stabilizer, an upper translation
by a noninteger. For the relative elementary generation step, compare
the general theorems of Vaserstein and Liehl \cite{Vas,Liehl}.
We give the column argument over \(\Z[1/t]\), including the
primes chosen in arithmetic progressions.

The earlier collected edition \cite{Earlier} treated the propagation
of denominators but left open the existence of the first fractional
translation in general. The present argument supplies it.
The proof is independent of the non-freeness argument in
\cite{PaperI}. For \(t>1\), non-freeness also follows from the first
theorem because the translations by \(R_t\) form a noncyclic abelian
subgroup.

For finite sets of primes, one can compare the passage to larger
groups with the overgroup result of Fisher, Mj and van Limbeek
\cite[Lemma~4.1]{FMvL}. The proof here constructs a single
congruence level even with infinitely many denominator primes.
The final commensurator statement concerns integral sections of
rational groups. The general Greenberg--Shalom hypothesis is
neither assumed nor proved.

\subsection{How the counts produce a translation}

We describe the argument in the order in which one can check it.
For \(t>1\) suppose that \(\Ga_q\) has no fractional upper
translation. If \(x\in\Ga_q\) has lower left entry \(c\ne0\),
then \(xU(1)x^{-1}\) and \(U(1)\) give a copy of the problem at
\(c^2\). Conjugation for this copy fixes the whole upper root group.
Consequently a failure can be taken in \(0<q<1/1024\). Minimizing
the number of denominator primes has a useful effect. A sufficiently
small nonzero lower left entry must retain \emph{every} one of
these primes in its denominator.

There are now two counts, the integral shell count \(b_j\) at
height \(2^j\) and the count \(A(D)\) at exact denominator \(D\)
and height at most four. The first must have exponent two.
The proof compares two counts of repetitions of a quotient
in Proposition~\ref{growth:real}. Its main input,
Theorem~\ref{growth:slab}, bounds the fraction of words with
a small product between two fixed matrices. The method is related
to real flattening arguments such as \cite[Lemma~4.1]{BISG}.
We prove the estimate for the rational words used here by
successively counting cells, escaping line stabilizers and
constructing separated sets of matrix products.

At the finite places, counting in individual congruence classes
forces a minimal counterexample to have just one denominator prime
\(p\). We then prove a mixing estimate on the finite quotients
modulo \(p^e\). For context, classical congruence spectral estimates
are discussed in \cite{BGS}. The needed bound here follows by a
finite trace calculation, including the last kernel at each level.
Two midpoint counts then transfer density between the real shells
and the layers at \(p\). Iterating the losses at integer scales
gives, for each sufficiently large integer \(u\), an \(n\) with
\[
               n\ge2^{u^{100}},\qquad
               A(p^n)\ge p^{2n}2^{-u^{102}} .
\]
This quantitative form matters. Two first columns now give a
quotient with a primitive column \((A,c)^{\mathsf T}/d\), where
\(p^n\mid d\) and \(0<|c|\le B_{\rm num}(n)\) with the bound
in \eqref{ret:scale}. A shifted-prime estimate and a character
sum argument yield congruences for a suitable numerator
\(As-c-ksc\). The identity \eqref{sm:five} converts the congruences
into a fractional upper translation, which rules out the obstruction.

Finally, for the second theorem, normalize a unipotent and use a
small second pivot to obtain a two-generator subgroup. The key
point in extending the result is to choose one level before enlarging
the finite sets of primes that occur in individual matrices.

\section{From a single translation to the exact group}\label{sec:algebra}

We first separate the algebraic part of Theorem~\ref{thm:main} from
the existence problem. Throughout this section \(q=s/t\ne0\) is in
lowest terms, \(t>0\). Write \(\mathsf F(q)\) for the assertion
\[
             U(z)\in\Ga_q\quad\text{for some }z\in\Q\setminus\Z .
\]
We will reduce the theorem to proving \(\mathsf F(q)\) on a fixed interval
of small positive parameters, with additional freedom to prescribe a
square and a power condition on its denominator. No bound on the
length of the word giving the translation will be needed.

\subsection{Propagation among the primes of the denominator}

For \(v\ne0\), conjugation by
\(\begin{pmatrix}0&1\\v&0\end{pmatrix}\) defines the involution
\[
 J_v\begin{pmatrix}a&b\\c&d\end{pmatrix}
       =\begin{pmatrix}d&c/v\\vb&a\end{pmatrix}.
\]
In particular \(J_q\) exchanges the two generators, so
\begin{equation}\label{alg:exchange}
 U(x)\in\Ga_q\quad\Longleftrightarrow\quad L(qx)\in\Ga_q .
\end{equation}
Suppose \(U(1/m)\in\Ga_q\) for a positive integer \(m\).
The images under \(J_{mq}\) of \(U(1)\) and \(L(q)\) are
\(L(mq)\) and \(U(1/m)\). Thus \(J_{mq}\) maps \(\Ga_q\)
into itself. Applying it to \(L(qx)\) gives the division rule
\begin{equation}\label{alg:divide}
 U(x),\,U(1/m)\in\Ga_q \quad\Longrightarrow\quad U(x/m)\in\Ga_q .
\end{equation}

\begin{proposition}\label{alg:lifting}
Suppose \(t>1\). Then \(\mathsf F(q)\) is equivalent to
\(U(1/t)\in\Ga_q\), and either assertion gives
\(U(R_t),L(sR_t)\subseteq\Ga_q\).
\end{proposition}

\begin{proof}
Replacing \(s\) by \(-s\) inverts the lower generator, so take
\(s>0\). If \(U(a/b)\in\Ga_q\) with \((a,b)=1\), \(b>1\), then
B\'ezout's identity and \(U(1)\in\Ga_q\) give \(U(1/b)\).
Taking a power gives \(U(1/p)\) for some prime \(p\mid b\).
This prime divides \(t\), since the generators have entries in \(R_t\).
By \eqref{alg:divide} and \eqref{alg:exchange} we already have
\(U(\Z[1/p])\) and \(L(q\Z[1/p])\).

Fix any prime \(r\mid t\) different from \(p\). We need positive
integers \(k,b_0,X,C\) satisfying
\begin{equation}\label{alg:powers}
 p^k=1+r^{b_0}X,\qquad r^{b_0+1}=1+sC,\qquad r\nmid X .
\end{equation}
Start with \(p^{\varphi(r^2)}\), whose difference from \(1\) has
some exact \(r\)-adic valuation \(j\ge2\). If \(r\nmid x\) and
\(j\ge2\), then
\[
 (1+r^j x)^r\equiv 1+r^{j+1}x\pmod{r^{j+2}}.
\]
Indeed all terms of degree at least two in the binomial expansion
are divisible by \(r^{2j}\). This also covers \(r=2\).
Successive \(r\)-th powers therefore attain every exact valuation
\(b_0\ge j\). Choose \(b_0+1\) divisible by \(\varphi(s)\).
Euler's theorem, using \((r,s)=1\), gives \eqref{alg:powers}.

Set \(P=p^k\), \(x=X/r\) and \(y=sC\). Then
\(P=1+x(1+y)\), and direct multiplication gives
\begin{equation}\label{alg:change}
 U(x)L(y)U(1)L(-xy/P)=L(y/P)U(P).
\end{equation}
Each lower parameter is in \(q\Z[1/p]\). In fact the three quotients
by \(q\) are \(Ct\), \(-XC(t/r)/P\) and \(Ct/P\).
It follows by cancellation that \(U(X/r)\in\Ga_q\), whence
\(U(1/r)\in\Ga_q\). For \(r=p\) the conclusion holds already.

Repeated division, with multiplicities, now gives \(U(1/t)\), then
all of \(U(R_t)\). The lower parameters in \eqref{alg:exchange}
range over \(qR_t=sR_t\). Conversely \(1/t\notin\Z\).
\end{proof}

\subsection{Relative elementary generation}

Let \(E(s,t)=\langle U(R_t),L(sR_t)\rangle\).
The immediate inclusions are
\[
              \Ga_q\ \le\ E(s,t)\ \le\ \Ga_1(s,R_t)\ \le\ M_t .
\]
We give the argument for the opposite inclusion used in the formal
proof. Its prime choices use Dirichlet's theorem on primes in
coprime arithmetic progressions.

\begin{proposition}\label{alg:generation}
If \(s\ne0\), \(t>1\) and \((s,t)=1\), then
\(E(s,t)=\Ga_1(s,R_t)\).
\end{proposition}

\begin{proof}
Take \(s>0\), since changing its sign does not affect either group.
Represent a first column \((a,sb)^{\mathsf T}\) by the pair \((a,b)\).
Call a pair attainable if it can be reached from \((1,0)\) by
\begin{equation}\label{alg:moves}
 (a,b)\longmapsto(a+sbx,b),\qquad
 (a,b)\longmapsto(a,b+ay),\qquad x,y\in R_t .
\end{equation}
Both moves are reversible. They are precisely the left actions of
the indicated upper and lower generators. If \(g\in M_t\) has an
attainable column, choose \(h\in E(s,t)\) with that column. Then
\(h^{-1}g\) fixes the first coordinate vector, so it is \(U(z)\)
for some \(z\in R_t\).

For every unit \(u\in R_t^\times\), replacing \(b\) by \(ub\)
preserves attainability in both directions. Along a word producing
\((a,b)\), replace every upper parameter \(x\) by \(u^{-1}x\) and
every lower parameter \(y\) by \(uy\) in \eqref{alg:moves}.
If also \(u=1+sx\) with \(x\in R_t\), we may scale the first
coordinate alone by \(u\). Indeed the successive moves with parameters
\(x,1,-x/u,-u\), starting with a lower move, give
\[
 (a,b)\longmapsto(a,b+ax)\longmapsto(ua+sb,b+ax)
 \longmapsto(ua+sb,u^{-1}b)\longmapsto(ua,u^{-1}b).
\]
Rescale the second coordinate as above. The same argument applies
to \(u^{-1}=1-sx/u\).

\paragraph{Passing to integral pairs}
A first column from \(\Ga_1(s,R_t)\) satisfies
\(a=1+sx\) and \(ad+bf=1\) for some \(x,d,f\in R_t\), by the
determinant equation. If \(b=0\), then \(a\) is a unit and the
scaling just proved suffices. Otherwise multiply \(a\) by a power
\(t^j\) large enough to clear \(x\), choosing \(j\) divisible by
\(\varphi(s)\). The new first coordinate is an integer congruent
to \(1\) modulo \(s\). Among positive integers obtainable by
multiplying \(b\) by a unit, take the least. Such integers exist
by clearing denominators and choosing a sign. Still denoting the
two coordinates by \(a,b\), we have \(ad'+bf'=1\) in \(R_t\).
If a prime divided both integers, that identity would make the
prime a unit in \(R_t\), contradicting minimality of \(b\).
We are reduced to
\begin{equation}\label{alg:intpair}
    a,b\in\Z,\qquad a\equiv1\pmod s,\qquad (a,sb)=1 .
\end{equation}
If \(b\) is even, \(a\) is odd and the lower move \(b\mapsto b+a\)
preserves \eqref{alg:intpair} and makes \(b\) odd.

\paragraph{Two prime choices}
Write \(a=1+sx\), and put \(d=a-sb^2x\). Then
\(d\equiv a\bmod sb\) and \(d\equiv1\bmod4\), since \(b\) is odd.
Thus \(-d\) is coprime to \(4sb\). Choose a prime \(A>3\) in this
class modulo \(4|sb|\). We have
\[
        A=4k+3,\quad k\ge1,\quad -A\equiv a\pmod{sb}.
\]
An upper move replaces \(a\) by \(-A\). By Fermat's theorem,
\(b^{2k+1}\equiv\pm1\bmod A\). Since \(2k+1\) is odd, a choice of
sign gives \(z=\pm b\) with \(z^{2k+1}\equiv1\bmod A\).
The second-coordinate scaling permits this sign. Choose a prime
\(p>A+s+t\) congruent to \(z\) modulo \(A\). We have reached
\((-A,p)\) and have arranged that \(p^{2k+1}\equiv1\bmod A\).

\paragraph{A third prime and a power of the inverted integer}
Put
\[
       K=(p-1)\varphi(s),\qquad u=t^K,\qquad e=v_p(u-1).
\]
Here \(u>1\), \(e\ge1\), and \(u\equiv1\bmod s\).
As \(p\nmid s(2k+1)A\), the Chinese remainder theorem and
Dirichlet's theorem give a prime \(R>p\) satisfying
\[
       R\equiv-1\pmod{s(2k+1)},\qquad R\equiv A\pmod{p^e}.
\]
For \(m=(R-1)k\) we have
\[
       p^m\equiv p\pmod A,\qquad p^m\equiv1\pmod R .
\]
Indeed \(m-1=k(R+1)-(2k+1)\) is divisible by \(2k+1\), and
\(R-1\mid m\).

There exists \(0\le j<p^m\) with \(Au^j\equiv R\bmod p^m\).
To see this, the \(p^m\) values \(Au^j\) in that range are all
congruent to \(A\) modulo \(p^e\), and they are distinct modulo
\(p^{e+m}\). For \(j'>j\) the valuation of the difference is
\(e+v_p(j'-j)\), since \(p\nmid Au\) and \(p\) is odd. This
valuation formula follows by expanding a power prime to \(p\),
which preserves the valuation of \(u-1\), and then taking successive
\(p\)-th powers, each of which increases it by one. In the latter
expansion the intermediate binomial coefficients are divisible by
\(p\) and the last term has valuation at least \(e+2\).
The values therefore exhaust the lifts of \(A\), including the
residue of \(R\).

With \(i=Kj\) we obtain \(t^i\equiv1\bmod s\) and
\(At^i\equiv R\bmod p^m\). Also \(-A\equiv-R\equiv1\bmod s\).
As \((s,p)=1\), it follows that
\(-At^i\equiv-R\bmod sp^m\). The remaining reduction is
\[
 \begin{aligned}
 (-A,p)&\longmapsto(-A,p^m)\longmapsto(-At^i,p^m)
       \longmapsto(-R,p^m)\\
       &\longmapsto(-R,1)\longmapsto(1,1)\longmapsto(1,0).
 \end{aligned}
\]
The second arrow scales the first coordinate by the permitted unit
\(t^i\). Every other arrow is a move in \eqref{alg:moves}, by the
congruences above. Reversibility proves attainability and completes
the proof.
\end{proof}

The prime-progression input here is the mathlib theorem
\code{Nat.forall\_exists\_prime\_gt\_and\_zmodEq}.
The argument proves the required generation statement directly.

\subsection{The integer case and the index}

\begin{lemma}\label{alg:integral}
For \(0<|s|\le4\) one has \(\Ga_s=\Ga_1(s,\Z)\).
\end{lemma}

\begin{proof}
Here \(E(s,1)=\Ga_s\), since both additive parameter groups are
cyclic. For a first column \((a,sb)^{\mathsf T}\) in the indicated
level group we have \(a=1+sx\) and \(ad+sbf=1\) over \(\Z\).
Use the moves \eqref{alg:moves}, now with integral parameters,
and induct on \(|a|\). If \(a=0\), the upper move with parameter
\(f\) gives \(1\) in the first coordinate, and a lower move finishes.
Otherwise replace \(b\) by \(B=b+ay\) with \(2|B|\le|a|\) by taking
a nearest integer. If \(B=0\), then \(a\) is a unit congruent to
\(1\) modulo \(s\), so the first-coordinate scaling applies.
For \(B\ne0\), take \(A=a+sBz\) with \(2|A|\le|sB|\). Thus
\[
                |A|\le \tfrac14|s|\,|a| .
\]
For \(|s|=4\), the first inequality \(2|B|\le|a|\) is strict,
since \(a\) is odd. In every case \(|A|<|a|\).
Both the congruence and the condition \((A,sB)=1\) persist,
so induction proves attainability. The same-column argument from
Proposition~\ref{alg:generation} completes the proof.
\end{proof}

\begin{lemma}\label{alg:index}
For every \(s\ne0\) and \(t\ge1\) coprime to \(s\),
\[
       [M_t:\Ga_1(s,R_t)]=s^2\prod_{p\mid s}(1-p^{-2}).
\]
\end{lemma}

\begin{proof}
Write \(N=|s|\). For \(N=1\) the level group is \(M_t\).
Otherwise reduction sends \(a/t^j\) to \(a(t^{-1})^j\) in
\(\Z/N\Z\), since \(t\) is a unit there. This surjection has
kernel \(sR_t\). In a determinant-one matrix with entries
\(a,b,c,d\) in reading order, \(a=1+sa'\), \(c=sc'\) imply
\(d-1=s(c'b-a'd)\). The column condition therefore imposes both
diagonal congruences. The first column modulo \(N\) determines
the coset \(g\Ga_1(s,R_t)\), and its two entries generate the
unit ideal by the determinant equation.

Every such pair \((x,y)\) occurs. Choose \(u\) making \(v=x+uy\)
a unit. Modulo each prime power exactly dividing \(N\), take
\(u=0\) if \(x\) is a unit there and \(u=(1-x)y^{-1}\) otherwise.
Combine the choices by the Chinese remainder theorem. The sequence
of first columns modulo \(N\)
\[
 (1,0)\longmapsto (1,1)\longmapsto (v,1)
 \longmapsto(v,y)\longmapsto(x,y)
\]
uses lower, upper, lower and upper shears with respective parameters
\(1,v-1,(y-1)v^{-1},-u\). Any integral lifts of the parameters
produce a representative in \(\La\). Modulo \(p^e\) the count of
pairs is \(p^{2e}-p^{2e-2}\), since the excluded pairs have both
entries divisible by \(p\). Multiplication over the prime powers
gives the formula.
\end{proof}

\begin{proposition}\label{alg:criterion}
For \(t>1\) and \(q=s/t\ne0\) in lowest terms one has
\[
 \mathsf F(q)
 \ \Longleftrightarrow\ U(1/t)\in\Ga_q
 \ \Longleftrightarrow\ \Ga_q=\Ga_1(s,R_t)
 \ \Longleftrightarrow\ [M_t:\Ga_q]<\infty .
\]
Whenever they hold the index is given by Lemma~\ref{alg:index}.
\end{proposition}

\begin{proof}
Propositions~\ref{alg:lifting} and~\ref{alg:generation} give
the equality of groups from \(\mathsf F(q)\), and the preceding
lemma gives finite index. Conversely, for index \(n\), two of the
\(n+1\) powers with exponents \(0,\dots,n\) of \(U(1/t^n)\)
lie in the same coset. Thus \(U(m/t^n)\in\Ga_q\) for some
\(1\le m\le n<t^n\).
\end{proof}

\paragraph{The outer range}
The threshold in the integer reduction also has a direct
group-theoretic interpretation. If \(\rho=|q|>4\), every first
column \((a,c)^{\mathsf T}\) in \(\Ga_q\) satisfies
\[
              |c|\le 2|a|\qquad\text{or}\qquad \rho|a|\le2|c|.
\]
Indeed for \(n\in\Z\setminus\{0\}\), \(L(nq)\) takes the first
region into the second by \(|c+nqa|\ge(\rho-2)|a|\).
Similarly \(U(n)\) takes the second into the first by
\(|a+nc|\ge(1-2/\rho)|c|\). Starting with \((1,0)\), read an
alternating product from the right, ignoring any initial upper
action. Put \(N=|s|\) and
\[
         X=\begin{pmatrix}1-2N&N-1\\4N&1-2N\end{pmatrix}
             \in\Ga_1(s,R_t).
\]
The first column of \(X^j\) is \((-1)^j(A,-C)^{\mathsf T}\),
where \((A,C)\) starts at \((1,0)\) and evolves by
\[
 A'=(2N-1)A+(N-1)C,\qquad C'=4NA+(2N-1)C .
\]
Here \(A>0\), \(C\ge0\) and \(C'-2A'=2A+C>0\). Also
\[
 \rho A'-2C'=(2N(\rho-4)-\rho)A+(N(\rho-4)-\rho+2)C>0
\]
because \(N\ge4t+1\) gives \(N(\rho-4)\ge\rho\).
No positive power of \(X\) lies in \(\Ga_q\), so the index
is infinite. At \(|q|=4\) reducedness forces \(t=1\) and
Lemma~\ref{alg:integral} applies.

\subsection{Triangular elements and transfer to squares}

\begin{lemma}\label{alg:reciprocal}
Let \(g=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\SL(\Q)\).
If \(gL(q)g^{-1}\in\Ga_q\) and \(md^2=1\) for some integer \(m\),
then \(U(1/m)\in\Ga_q\).
\end{lemma}

\begin{proof}
Put \(X=U(b/d)\). Direct multiplication shows that
\(gL(q)g^{-1}=XL(qd^2)X^{-1}\). Taking the \(m\)-th power gives
\(XL(q)X^{-1}\in\Ga_q\). As \(X\) commutes with \(U(1)\),
this proves \(X\Ga_q X^{-1}\le\Ga_q\).
The inclusions obtained by repeatedly conjugating by \(X\) return
to \(\Ga_q\) after \(\dn(b/d)\) steps, since that power of \(X\)
is in \(\Ga_q\). Hence equality holds at every step.
Consequently \(L(qd^2)\in\Ga_q\), and \eqref{alg:exchange}
gives the claim.
\end{proof}

\begin{corollary}\label{alg:rigidity}
If \(t>1\) and \(\mathsf F(q)\) fails, the upper triangular
elements of \(\Ga_q\) are precisely the \(U(n)\), \(n\in\Z\).
\end{corollary}

\begin{proof}
For such an element with diagonal entries \(a,d\), conjugating
\(U(1)\) by the element and its inverse gives \(U(a^2),U(d^2)\).
Both parameters are positive integers of product one.
If \(d=-1\), membership in \(\Ga_1(s,R_t)\) gives \(s\mid 2\)
in \(\Z\) by coprimality with \(t\). Then \(s\mid t-1\), since
\(t(t-1)\) is even. The element
\[
             L(q)U(-(t-1)/s)\in\Ga_q
\]
has bottom right entry \(1/t\). Lemma~\ref{alg:reciprocal} gives
\(U(1/t^2)\), a contradiction. Thus \(a=d=1\), and the remaining
entry is integral by hypothesis.
\end{proof}

\begin{lemma}\label{alg:square}
Let \(H\le\SL(\Q)\) contain \(U(1)\) and an element \(g\) with
lower left entry \(c\ne0\). For every \(z\in\Q\),
\[
                        U(z)\in\Ga_{c^2}\ \Longrightarrow\ U(z)\in H .
\]
\end{lemma}

\begin{proof}
The matrix \(B=gU(1)g^{-1}\) has trace \(2\) and lower left
entry \(C=-c^2\). The trace and determinant equations give
\[
 B=U(x)L(C)U(-x),\qquad x=(B_{11}-1)/C .
\]
Conjugating \(\Ga_C=\Ga_{c^2}\) by \(U(x)\) therefore puts both
generators in \(H\) while leaving every upper translation fixed.
\end{proof}

In particular, for \(g\in\Ga_q\) with \(g_{21}=c\ne0\),
\(\mathsf F(c^2)\) implies \(\mathsf F(q)\).
Using \(g=L(q)\) and iterating shows that
\(\mathsf F(q^{2^k})\) implies \(\mathsf F(q)\) for every \(k\ge0\).
Also \(\mathsf F(mq)\) implies \(\mathsf F(q)\) for every nonzero
integer \(m\), by inclusion of the generated groups.

\subsection{Reduction to an arbitrarily small interval}

\begin{proposition}\label{alg:window}
Fix rational \(0\le a<b\le2\) and an integer \(k\ge0\).
The assertion \(\mathsf F(q)\) for every nonintegral rational
\(0<|q|<4\) is equivalent to the assertion
\[
 \mathsf F(x^2)\quad\text{for every rational }a<x<b
 \quad\text{with }\dn(x)=w^{\,2^{k+1}}\text{ for an integer }w>1 .
\]
\end{proposition}

\begin{proof}
One direction follows from \(0<x^2<4\) and
\(\dn(x^2)=\dn(x)^2\). Conversely, after replacing \(q\) by
\(|q|\), take \(0<q=s/t<4\), \(t>1\). Put
\[
   D=L(q)U(-1),\quad c_n=(D^n)_{21},\quad
   J=\begin{pmatrix}2-q&-1\\1&0\end{pmatrix},\quad
   T=\begin{pmatrix}1&q-1\\0&q\end{pmatrix}.
\]
For \(n\ge1\) we have \(\dn(c_n)=t^n\). Indeed the first column
of \(t^nD^n\) starts at \((t,s)^{\mathsf T}\) for \(n=1\)
and evolves by
\[
              (X,Y)\longmapsto(t(X-Y),sX+(t-s)Y).
\]
The conditions \(t\mid X\) and \((Y,t)=1\) are preserved, so in
particular \(c_n\ne0\).

The relation \(DT=TJ\) gives \(c_n=q(J^n)_{21}\). The form
\(X^2-(2-q)XY+Y^2\) is positive definite and preserved by \(J\).
The first columns \(v_i=J^i(1,0)^{\mathsf T}\) thus remain bounded.
Two of them with \(i<j\) can be taken arbitrarily close, by dividing
a bounded square into sufficiently small squares. Their determinant
is then arbitrarily small, since
\(\det(v_i,v_j)=\det(v_i,v_j-v_i)\). It equals \((J^{j-i})_{21}\).
We can therefore choose \(n\ge1\) such that
\[
            0<|c_n|<\min\{1,(b-a)/(t+1)\}.
\]
Set \(d=(c_n^2)^{2^k}\), so \(0<d\le|c_n|\) and
\(\dn(d)=(t^n)^{2^{k+1}}\).
The integer \(m=1+t(\lfloor a/(td)\rfloor+1)\) satisfies
\[
              a<md\le a+(t+1)d<b,\qquad (m,t)=1 .
\]
Thus \(x=md\) has the required denominator. The restricted assertion
and the transfer rules give
\[
 \mathsf F(x^2)\Longrightarrow\mathsf F(x)
 \Longrightarrow\mathsf F(d)\Longrightarrow\mathsf F(c_n^2)
 \Longrightarrow\mathsf F(q).
\]
\end{proof}

\begin{corollary}\label{alg:failure}
It suffices for Theorem~\ref{thm:main} to rule out a rational
\(q=s/t\) in lowest terms satisfying
\begin{equation}\label{alg:bad}
                 0<q<1/1024,\qquad t>1,\qquad \neg\mathsf F(q).
\end{equation}
For any such \(q\) and any \(g\in\Ga_q\) with \(0<|g_{21}|<1/32\),
the rational \(g_{21}^2\) also satisfies \eqref{alg:bad}. All primes
in its denominator divide \(t\).
\end{corollary}

\begin{proof}
Apply Proposition~\ref{alg:window} with \(a=0\), \(b=1/32\)
and \(k=0\), followed by Proposition~\ref{alg:criterion} and
Lemmas~\ref{alg:integral} and~\ref{alg:index}.
For the second assertion, use Lemma~\ref{alg:square} and
\(\Ga_q\le M_t\). The square lies strictly between \(0\)
and \(1/1024\), so is nonintegral.
\end{proof}

\section{A minimal obstruction and two kinds of coordinates}\label{sec:geometry}

Suppose that Theorem~\ref{thm:main} fails. By Corollary~\ref{alg:failure}
we can choose a parameter satisfying \eqref{alg:bad} with the fewest
distinct prime divisors of \(t\). Fix this \(q=s/t\), and put
\[
 \Ga=\Ga_q,\quad H=\Ga\cap\La,\quad S=\{p:p\text{ prime},\ p\mid t\}.
\]
For a rational matrix \(x\) of determinant one let \(D(x)\) be its
least positive common denominator, \(e_p(x)=v_p(D(x))\), and put
\[
       \norm x=\max_{i,j}|x_{ij}|.
\]
Inversion preserves both \(D\) and the height \(\norm{\cdot}\).
We have \(D(xy)\mid D(x)D(y)\) and
\(\norm{xy}\le2\norm x\norm y\). All denominators in \(\Ga\) are
supported on \(S\).

\begin{lemma}\label{geom:drop}
If \(p\in S\), \(x\in\Ga\), \(e_p(x)=0\) and \(|x_{21}|<1/32\),
then \(x_{21}=0\).
\end{lemma}
\begin{proof}
Otherwise \(r=x_{21}^2\) is positive and less than \(1/1024\), and
its denominator is greater than one. A fractional upper translation
at \(r\) would give one at \(q\) by \ref{alg:square}. The prime
support of the denominator of \(r\) omits \(p\) and is contained in
\(S\), contrary to minimality.
\end{proof}

The two counting problems use the finite sets
\begin{align*}
 {\cal B}_j&=\{x\in H:2^j\le\norm x<2^{j+1}\},&
 b_j&=|{\cal B}_j|,\\
 {\cal A}(D)&=\{x\in\Ga:D(x)=D,\ \norm x\le4\},&
 A(D)&=|{\cal A}(D)|.
\end{align*}
We also put \(B(j)=\#\{x\in H:\norm x\le 2^j\}\).
When a prime \(p\) is fixed, write \(a_n=A(p^n)\).
All indices of shells and all exponents of denominators here are
nonnegative integers. These counts distinguish matrices, even when
the matrices have many word representations.

\subsection{Finite places by primitive rows}

Fix a prime \(p\) and abbreviate \(e_p\) to \(e\).
Use the rows of \(D(x)x\) to label \(x\). At least one entry of this
integer matrix is a \(p\)-unit, since an extra common factor of \(p\)
would contradict minimality when \(p\mid D(x)\), and otherwise its
determinant is a unit. The rows span one primitive line modulo
\(p^{2e(x)}\), since their determinant is \(D(x)^2\). A line is a
rank-one summand, and a primitive vector has a unit coordinate.
At depth zero we use a single label. Denote the depth and line
together by \(\ell_p(x)\), and write \(v_p(x)=\ell_p(x^{-1})\) for
the corresponding forward label. Here \(v_p\) on matrices denotes
a label, while \(v_p\) on positive integers denotes the valuation.

\begin{lemma}\label{geom:tree}
Put
\[
  [x,y]_p=e(x)+e(y)-e(xy^{-1}).
\]
For \(k\ge0\), the condition \(k\le[x,y]_p\) means that every
cross determinant of a row for \(x\) and a row for \(y\) vanishes
modulo \(p^k\). It follows that
\[
 [x,z]_p\ge\min\{[x,y]_p,[y,z]_p\},\qquad
 \ell_p(x)=\ell_p(y)\ \Longleftrightarrow\ e(xy^{-1})=0.
\]
At \(e(x)=n\) there are at most \(2p^{2n}\) labels.
For \(0\le k\le 2n\), a family at this level with pairwise bracket at least \(k\) has at
most \(2p^{2n-k}\) labels. In particular, if
\(e(x)=e(xY^{-1})=n\), there are at most \(2p^{2n-e(Y)}\)
possible \(\ell_p(x)\).
\end{lemma}
\begin{proof}
Up to signs and order, the cross determinants are the entries of
\(D(x)D(y)xy^{-1}\). The least valuation among the entries of a
determinant-one matrix is the negative of its denominator exponent.
This proves the test. If all rows of \(x\) and \(z\) are parallel
modulo \(p^k\) to a primitive row of \(y\), they are parallel to each
other. This proves the inequality. The triangle inequality for \(e\)
gives \([x,y]_p\le 2\min(e(x),e(y))\), so equality of the full labels
is exactly the asserted zero-distance condition.

For positive depth \(d\) use the two charts \((1,u)\) and \((u,1)\),
using the latter only when the first coordinate is a nonunit.
A common prefix of length \(k\) fixes \(u\bmod p^k\) in each chart.
The number of lifts to depth \(2n\) gives the bound. For the last
assertion \([x,Y]_p=e(Y)\) for every \(x\) in the family.
\end{proof}

We will use the four-point inequality
\begin{equation}\label{eq:fourpoint}
 e(xz^{-1})+e(yw^{-1})\le
 \max\{e(xy^{-1})+e(zw^{-1}),e(xw^{-1})+e(yz^{-1})\}.
\end{equation}
Apply the bracket inequality to \(xw^{-1},yw^{-1},zw^{-1}\) and
cancel. The forward overlap is
\((x|y)_p=[x^{-1},y^{-1}]_p=e(x)+e(y)-e(x^{-1}y)\).
If \(e(ux)=e(u)+e(x)\) and similarly for \(y\), left
multiplication by \(u\) increases this overlap by \(2e(u)\).

\begin{lemma}\label{geom:fibres}
For each \(p\in S\), the multiplicities of either \(v_p\) or
\(\ell_p\) on \(\{x\in\Ga:\norm x\le4\}\) are bounded by an absolute
constant. Thus for every \(D\ge1\),
\[
                  A(D)\ll p^{2v_p(D)}.
\]
\end{lemma}
\begin{proof}
Choose the row \(i\) of a largest entry of the first column, breaking
ties consistently. Then \(|x_{i1}|\ge1/8\), by expanding the
determinant. Record \(i\) and the two integers
\[
 \left\lfloor1024\,x_{3-i,1}/x_{i1}\right\rfloor,\qquad
 \left\lfloor x_{i2}/x_{i1}\right\rfloor.
\]
Their absolute values are at most \(1024\) and \(32\). For two
matrices \(x,y\) with the same three records, the first-column
determinant has magnitude at most \(16/1024\). If their forward
labels agree, Lemma~\ref{geom:drop} applied to \(x^{-1}y\)
makes this determinant zero. By \ref{alg:rigidity} we have
\(y=xU(z)\) with \(z\in\Z\). This adds \(z\) to the second recorded
integer, whence \(z=0\). Apply inversion for the other label and use
Lemma~\ref{geom:tree} for the count.
\end{proof}

\subsection{Real coordinates and shell intersections}

\begin{lemma}\label{geom:bucket}
At scale \(R=2^j\) the region \(R/8\le\norm x\le16R\)
has \(O(R^2)\) labels such that equal labels for \(x,y\) imply
\(\norm{y^{-1}x}\le4\). The ball \(\norm x\le R\) admits such
a partition with \(O(R^2)\) parts as well.
If \(x\) and \(xz^{-1}\) are in the scale region, the number of
labels of \(x^{-1}\) is \(O(1+R^2/\norm z)\).
\end{lemma}
\begin{proof}
Choose a largest entry \(x_{ij}\), let \(h_x=\norm x\),
\(\sigma_x=x_{3-i,j}/x_{ij}\), and record
\[
           i,\qquad \lfloor16h_x/R\rfloor,\qquad
                 \lfloor256R^2\sigma_x\rfloor.
\]
The other row is \(\sigma_x\) times row \(i\) up to errors bounded
by \(1/h_x\), by the determinant identity. For equal records each
entry of \(y^{-1}x\) is bounded in absolute value by
\[
 \frac{h_x}{h_y}+\frac{h_y}{h_x}
             +h_xh_y|\sigma_x-\sigma_y|\le4.
\]
Indeed the heights differ by less than \(R/16\).
For the ball, group the matrices by the smallest \(l\ge0\) with
\(h_x\le2^l\), then use these records at scale \(2^l\). The bound
\(h_x\ge1/\sqrt2\) deals with \(l=0\).

For the last assertion put \(u=x^{-1}\). For any row \((a,b)\)
of \(z\), ordered with coordinate \(i\) first, the pivot column of
\(u\) gives \(|a+b\sigma_u|\le128\). Taking a row containing an
entry of magnitude \(\norm z\), we have \(\norm z\le128+|b|\).
Thus for any two such matrices with the same \(i\),
\(\norm z\,|\sigma_u-\sigma_v|\le512\). The asserted count follows
by counting intervals for the third record.
\end{proof}

\begin{lemma}\label{geom:shell}
Write \(\La_j=\{x\in\La:2^j\le\norm x<2^{j+1}\}\). For
\(2^m\le\norm z<2^{m+1}\),
\[
  \#\{x\in\La_j:zx\in\La_k\}\ll 2^{j+k-m}.
\]
If \(P:\La\to[0,\infty)\) and \(2^kP(y)\le B_0\) for every
\(k\ge0\) and every \(y\in\La_k\),
then, for integral \(z\) in shell \(m\),
\begin{equation}\label{eq:shell-step}
  2^m\sum_{x\in\La_j} P(zx^{-1})
             \le C_{\rm sh}(2j+7)2^j B_0 .
\end{equation}
\end{lemma}
\begin{proof}
Use the preceding calculation directly for \(x,zx\) in shells \(j,k\).
The bound \(128\) becomes \(2^{k+1-j}\). Thus there are
\(O(1+2^{j+k-m})\) labels. The constant is absorbed since
\(\norm z\le2\norm{zx}\norm x\). Each label occurs at most
\(\#\{h\in\La:\norm h\le4\}\) times by the quotient bound.
For the sum apply this to \(x^{-1}\) and separate the shells of
\(zx^{-1}\). The product inequalities in both directions imply
\(|k-m|\le j+3\), giving at most \(2j+7\) terms.
\end{proof}

\section{Short matrices and words with readable prefixes}\label{sec:alphabet}

We continue with the minimal obstruction of Section~\ref{sec:geometry}.
All constants in this section may depend on \(q\). Put
\[
  F_k=t^{16k},\qquad C_k=\#\{x\in\Ga:\norm x\le4,\ D(x)\mid F_k\}.
\]
Write \(\tau(d)\) for the number of positive divisors of \(d\).

\begin{lemma}\label{alphabet:many}
For some integer \(T\ge1\) we have \(F_k,C_k\le 2^{Tk}\) for \(k\ge1\).
For every sufficiently large \(k\),
\[
        2^{2k}\le C_k\le\tau(F_k)A(D)
             \quad\text{for some }D\mid F_k.
\]
\end{lemma}
\begin{proof}
The upper bounds follow by counting entries with denominator dividing
\(F_k\). For the lower bound take all words of length \(8k\) in the
two letters \(U(\pm1)L(q)\). If the first column after \(m\) steps
is \(t^{-m}(u,w)^{\mathsf t}\), prepending the digit \(a=\pm1\) gives
\[
  t^{-m-1}(tu+av,v)^{\mathsf t},\qquad v=su+tw.
\]
Starting with \((1,0)^{\mathsf t}\), both \(v\) and the next top
numerator are coprime to \(t\). The ratio modulo \(t\) recovers \(a\)
since \(t>2\). Removing this digit inductively proves distinctness.

In each column, bounds \(32z,z\) on the two entries become bounds
\(32z',z'\) with \(z'=17z/16\), since \(q<1/1024\). Hence the
words have height at most \(32(17/16)^{8k}\le 2^{k+5}\).
By Lemma~\ref{geom:bucket}, some part of the ball contains
\(\gg 2^{8k-2k}\) words. Multiply on the left by the inverse of
one of these words. All resulting matrices have height at most four
and denominator dividing \(t^{16k}\). Partition by exact denominator
to obtain the last assertion.
\end{proof}

\subsection{Controlled representatives}

\begin{lemma}\label{alphabet:clear}
There is an integer \(C\) such that for every \(D\) supported on \(S\)
and every \(L>0\),
\[
 \#\{x\in\Ga:D(x)\mid D,\ \norm x\le L\}
 \ \le\ 4^{|S|}D^2\,\#\{h\in H:\norm h\le2D^C L\}.
\]
\end{lemma}
\begin{proof}
The tuple \((v_p(x))_{p\in S}\) has at most \(4^{|S|}D^2\)
possibilities by summing Lemma~\ref{geom:tree} over the levels at
each prime. Equal tuples give integral left quotients \(x^{-1}y\).
We construct a representative \(z\in\Ga\) of height at most \(D^C\)
for any occurring tuple, so that \(z^{-1}x\) gives the desired injection
on a single part.

For \(p\in S\), the group contains \(L(s/p)\) by taking a power of
\(L(q)\). For \(0\le k,l<p^2\), define
\[
   r=(L(-s/p)U(k)L(sl))^{-1}.
\]
This has denominator \(p\). The second row of \(pr^{-1}\) is
\[
           \big(-s+(p-sk)sl,\ p-sk\big).
\]
It can represent any prescribed line modulo \(p^2\). For \((1,u)\)
take \(l=0\) and solve for \(k\). For \((u,1)\) take \(k=1\)
and solve for \(l\), since \(s(p-s)\) is a unit. Thus when
\(e_p(x)>0\), match \(v_p(x)\) at depth two. The overlap is exactly
two, so \(e_p(r^{-1}x)=e_p(x)-1\). The other exponents do not
change since \(r\) is integral with integral inverse at those primes.
Repeat until the residual matrix is integral. The product of the
chosen \(r\)'s is \(z\). Choosing \(C\) so that \(2\norm r\le p^C\)
for the finitely many choices gives the bound, including \(z=I\).
\end{proof}

\subsection{Coding successive letters}

\begin{definition}\label{alphabet:code}
For \(D>1\) a finite set \(A\subset\SL(\Q)\) is a code of
denominator \(D\) if \(D(x)=D\) for all \(x\in A\) and if for
each \(p\mid D\), with \(d=v_p(D)>0\),
\[
 e_p(xy)=2d\quad(x,y\in A),\qquad
        v_p\big|_A\text{ and }\ell_p\big|_A\text{ are injective}.
\]
We call the three conditions at a single prime, including
\(e_p(x)=d\), the alphabet conditions at \(p\).
\end{definition}

For a word \(u\) let \(\bar u\) denote its matrix product. In a
product set \(A^m\) we count distinct matrices. When sampling words
we count strings in \(A^{\times m}\).

\begin{lemma}\label{alphabet:read}
Under the alphabet conditions at \(p\), every word of length \(m\)
has \(e_p(\bar u)=md\). If two words have length at least \(j\)
and forward overlap at least \(2jd\), they agree in their first
\(j\) letters. Both assertions hold for the inverse alphabet.
In particular \(|A^m|=|A|^m\), and for \(0\le j\le m\) at most \(|A|^{m-j}\) products
of length \(m\) have forward overlap at least \(2jd\) with a given
matrix.
\end{lemma}
\begin{proof}
If \(e_p\) adds on \(xy\) and \(yz\), with \(e_p(y)>0\), it adds
on \(xyz\). Indeed \((x^{-1}|y)_p=0\) and
\((y|yz)_p=2e_p(y)>0\), hence \((x^{-1}|yz)_p=0\).
This proves additivity by induction. Each nonempty word has overlap
\(2d\) with its initial letter. Two words with overlap at least \(2d\)
therefore have initial letters with the same forward label. Remove
that common letter and subtract \(2d\) from the overlap. This proves
decoding. The final estimate follows by comparing any two products
in the indicated set. Inversion interchanges the two labels and
reverses multiplication.
\end{proof}

\begin{lemma}\label{alphabet:multiplier}
Let \(A\) be a code of denominator \(D\). Let \(X,V,X',V'\)
each be a product of \(m\) letters followed by an integral
determinant-one matrix. If \(Y=V^{-1}X=V'^{-1}X'\) and the first
\(j\le m\) letters for \(X,V\) differ as strings, then
\[
                          D(X'X^{-1})\mid D^{2j}.
\]
\end{lemma}
\begin{proof}
Fix \(p\mid D\) and put \(n=mv_p(D)\). The four exponents equal
\(n\). The right integral factors leave forward labels and forward
overlaps unchanged. Since \(XY^{-1}=V\) and \(X'Y^{-1}=V'\),
\([X,Y]_p=[X',Y]_p=e_p(Y)\). Consequently
\[
 e_p(X'X^{-1})\le 2n-e_p(Y)=(V|X)_p<2jv_p(D)
\]
by Lemmas~\ref{geom:tree} and~\ref{alphabet:read}.
Other primes contribute nothing.
\end{proof}

\begin{proposition}\label{alphabet:base}
There are a fixed rational \(K\ge1\) and an integer \(T\ge1\) such that,
for every integer \(R\ge1\), there are arbitrarily large \(k\)
and a code \(A\subset\Ga\) of denominator \(D\) satisfying
\begin{gather}
 D\mid F_k,\qquad 1<D\le 2^{Tk},\qquad
 \max_{x\in A}\norm x\le K,\qquad N=|A|\ge2^k,\label{eq:code-base}\\
             C_{jk}^R\le(N^R2^{2k})^j\qquad(j\ge1).\label{eq:code-rate}
\end{gather}
\end{proposition}
\begin{proof}
With \(T\) as in Lemma~\ref{alphabet:many}, choose a large lower
cutoff \(k_0\). Choose \(k\ge k_0\) such that
\(k^{-1}\log_2 C_k\) is within \(1/R\) of the supremum over that
tail. This gives \(C_{jk}^R\le(C_k^R2^k)^j\).
Choose \(D\mid F_k\) as in the lemma. Since
\(\tau(F_k)=\prod_{p\in S}(1+16k v_p(t))\), we have
\(A(D)\to\infty\) and in particular \(D>1\).

We retain a fixed fraction of \({\cal A}(D)\).
First select matrices greedily, discarding at each choice the
matrices sharing either label at any \(p\mid D\).
Lemma~\ref{geom:fibres} bounds the loss per choice by a constant.
Next retain a single residue of the four entries of \(Dx\)
modulo \(\prod_{p\mid D}p\). This too costs a bounded factor.
For each prime choose a nonzero row \((a,b)\) and a nonzero column
\((c,d)^{\mathsf t}\) of this common residue over \(\bbF_p\).
For \(w=U(k')L(sl')\) their contraction with \(w\) is
\[
                 ac+bd+k'ad+sl'bc+sl'k'ac.
\]
It is nonzero for some \(k',l'\) even over \(\bbF_2\). Otherwise
its values at the four corners \(0,1\) force
\(ac=ad=bc=bd=0\). Choose a simultaneous pair of residues by
the Chinese remainder theorem, taking \(0\le k',l'<\prod_{p\in S}p\).
Then \(D^2xwy\) has a unit entry at each such prime for every
retained \(x,y\). Left multiplication of all retained letters by
\(w\in H\) preserves both injectivities and gives the required code.
The finitely many \(w\)'s give a fixed height bound \(K\).

We have \(C_k\ll\tau(F_k)N\). For fixed \(R\), by increasing
\(k_0\) we have \(C_k^R\le 2^k N^R\) and \(N\ge2^k\).
This proves both assertions.
\end{proof}

\section{The real growth exponent}\label{sec:growth}

The purpose of coding is to compare two counts of quadruples.
Two samples \(\bar u h\), with \(u\) a short word and \(h\) a large
integral matrix, often have a quotient of small height. When many
pairs have the same quotient, Lemma~\ref{alphabet:multiplier}
makes the repeated pairs countable by integral matrix estimates.
For the real coordinate we need the following uniform bound.
We state it here to exhibit exactly where it is used, and prove it
below, ending in Section~\ref{sec:flat-end}.

\begin{theorem}[Word estimate]\label{growth:slab}
Fix \(\ep>0\), a rational \(K\ge1\) and an integer \(T\ge1\).
There exists an integer \(B_*\ge1\) with the following property
for all sufficiently large integers \(k\). Let \(A\subset\SL(\Q)\)
be any code of denominator \(1<D\le 2^{Tk}\), size \(N\ge2^k\)
and height at most \(K\). For all sufficiently large \(n\) there is
an integer \(m\) with
\[
                        n\le km\le B_* n
\]
such that simultaneously for \(m/2\le i\le m\),
\(U,V\in\SL(\Q)\) and \(W\in\Q_{>0}\) with
\(\norm U\norm V\le W2^{6n}\),
\begin{equation}\label{eq:slab}
 \#\{w\in A^{\times i}:\norm{U\bar w V}\le W\}
                 \ \le\ N^i\frac{W\,2^{\ep n}}{\norm U\norm V}.
\end{equation}
Here the lower bound on \(n\) may depend on the chosen code.
\end{theorem}

Put
\[
 g_j=2^{-2j}b_j,\qquad M_g(l)=\sum_{j=0}^l 2^j g_j .
\]
Say that a sequence \(f_n\ge0\) has \emph{seeds} if for every
\(B,L\in\N\) there are \(n,d\in\N\) such that
\begin{equation}\label{eq:seeds}
       d\ge L,\qquad n\ge Bd,\qquad 2^df_n\ge1 .
\end{equation}
Thus the exponential loss can be made small compared with the level.
The auxiliary lower bound on \(d\) absorbs fixed constants.

\begin{lemma}\label{growth:links}
There is an integer \(a_0\ge1\), depending only on \(q\), such that
for all \(n,m\ge0\),
\[
                b_n B(m)\le2^{a_0} B(n+a_0+m).
\]
If \(g\) has seeds, for every integer \(R\ge1\) there exist positive
integers \(w,c\) with \(Rc\le w\) and
\begin{equation}\label{eq:real-block}
                  2^{jw}\le 2^{jc}M_g(jw)\qquad(j\ge1).
\end{equation}
Otherwise there is an \(\alpha\in(1,2)\) such that for every \(\eta>0\),
\[
  B(r)\ll_\eta 2^{(\alpha+\eta)r}\quad(r\ge0),\qquad
  b_n\ge 2^{(\alpha-\eta)n}\quad\text{for arbitrarily large }n .
\]
\end{lemma}
\begin{proof}
Let \(\mathcal W=\{I,U(1),L(s),U(1)L(s)\}\subset H\) and
\(K_0=\max_{w\in\mathcal W}\norm w\).
For any \(x,y\) one of these four matrices gives
\(z=xwy\) with \(\norm x\norm y\le5\norm z\).
Indeed the two first differences with \(I\) give the off-diagonal
matrix units after division by \(1,s\) respectively. The mixed
difference divided by \(s\) gives \(E_{11}\), and \(I-E_{11}=E_{22}\).
Since \(|s|\ge1\), each \(\norm{xE_{ij}y}\) is at most five times
the largest of the four heights. Their maximum is \(\norm x\norm y\).

Each chosen \(x\) satisfies
\(\norm x\norm{x^{-1}z}\le10K_0\norm z\). To bound the number of
choices use the inequality
\begin{equation}\label{eq:minors}
 \norm z\norm{x^{-1}u}
 \le 2\norm x\norm{z^{-1}u}+\norm{x^{-1}z}\norm u .
\end{equation}
In fact, subtract \((x^{-1}z)_{il}u_{kj}\) from
\(z_{kl}(x^{-1}u)_{ij}\). The difference is a sum of two entries
of \(x^{-1}\) times mixed minors of columns of \(z,u\), each minor
bounded by \(\norm{z^{-1}u}\). Choose the two maximizing entries.
For two possible left factors \(x,u\in{\cal B}_n\) we get
\(\norm{x^{-1}u}\le60K_0\). There are boundedly many such integral
quotients. Once \(x,w,z\) are known, \(y\) is fixed. Thus we can take
\[
  2^{a_0}\ge\max\big\{8K_0,\ 4\#\{v\in\La:\norm v\le60K_0\}\big\}
\]
to bound both the image height relative to \(2^{n+m}\) and the
multiplicity.

Iteration gives \(B(j(n+a_0))\ge (2^{-a_0}b_n)^j\).
From a seed with \(d\ge a_0+1\) and \(n\ge4Rd\), take
\(w=n+a_0\), \(c=d+3a_0\). Since \(B(r)\le2^r M_g(r)\),
we obtain \eqref{eq:real-block}.

To see that growth is strictly faster than exponent one, consider
\(U(a)L(sb)\) with \(2^j\le a<2^{j+1}\), \(0\le b<2^{m-j}\)
and \(0\le j\le m\), all parameters integral. These give
\((m+1)2^m\) different matrices of height at most \(2^{m+C_0}\)
for a fixed \(C_0\). Hence some \(b_n\ge2^{n+2a_0+1}\), since
the opposite bounds summed over the bands give \(B(r)\ll2^r\).
Iteration gives \(B(j(n+a_0))\ge2^{(n+a_0+1)j}\).

If \eqref{eq:seeds} fails for \(g\), taking \(d=\lfloor n/B\rfloor\)
for a fixed failing \(B\ge1\) gives an eventual band exponent below
two. Take \(\alpha\) to be the infimum of the exponents of exponential
upper bounds for the balls. The preceding two arguments put it
strictly between one and two. An eventual band bound of exponent
\(\alpha-\eta\) for \(0<\eta<\alpha\) sums to the same ball exponent,
a contradiction. This also gives the lower assertion for larger
\(\eta\) by decreasing it.
\end{proof}

\subsection{Two counts of repeated quotients}

\begin{proposition}\label{growth:real}
For the minimal obstruction \(q\), the real sequence \(g\) has
seeds and satisfies \eqref{eq:real-block} for every \(R\).
\end{proposition}
\begin{proof}
Assume otherwise and take \(\alpha\) from Lemma~\ref{growth:links}.
Let \(T,K\) be from Proposition~\ref{alphabet:base}. By
Lemma~\ref{alphabet:clear} we may fix \(C\ge1\) as follows.
If \(1\le a\le2\), \(B(r)\le2^{ar+u}\) for all \(r\),
\(1\le D_0\le 2^d\) is supported on \(S\), and \(d,l,u\) are
nonnegative integers with \(u\) sufficiently large,
then
\begin{equation}\label{eq:mult-count}
 \#\{z\in\Ga:D(z)\mid D_0,\ \norm z\le2^l\}
                  \le 2^{al+Cd+5u}.
\end{equation}
Indeed the ball on the right of the clearing lemma has index at
most \(l+1+C'd\), and the number of tuples is at most \(4^{|S|}2^{2d}\).

Choose an integer \(J\ge400\) sufficiently large that, for
\(\ep=1/J\), \(a=\alpha+\ep<2\), we have
\[
 \Delta=\min\{2(a-1)^2,2-a\}>0,\qquad
              4(66CT+100)<J\Delta .
\]
Take \(B_*\) from Theorem~\ref{growth:slab}. Use
Proposition~\ref{alphabet:base} with \(R=4B_*J\) to choose \(k\)
beyond the threshold of that theorem and with
\(k\ge B_* J\log_2(2K)\). Fix the resulting \(A,D,N\).
Choose a sufficiently large \(n\) with \(b_n\ge2^{(\alpha-\ep)n}\),
then \(m\) as in Theorem~\ref{growth:slab}. Set
\[
         u=2(\lfloor n/J\rfloor+1),\qquad
         j=\lfloor32u/k\rfloor+1,\qquad P=N^m.
\]
For large \(n\) we have
\[
\begin{gathered}
   2n\le Ju\le4n,\quad 100u\le n,\quad 3n+1\le2^u,\quad
   k\le u,\quad 2j\le m,\quad N^j\ge 2^{32u},\\
   B(r)\le2^{ar+u}\ (r\ge0),\qquad
   2^{an-u}\le b_n\le2^{an+3u}.
\end{gathered}
\]
All words of length at most \(m\) have height at most
\((2K)^m\le 2^u\). We may absorb any of the fixed geometric counting
constants below in \(2^u\).

\paragraph{Lower bound}
Consider the \(P b_n\) samples
\[
                   X=\bar w h,\qquad w\in A^{\times m},\
                    h\in{\cal B}_n.
\]
They are distinct by Lemma~\ref{alphabet:read}, since multiplication
on the right by an integral matrix preserves forward labels.
They have height at most \(2^{n+u+2}\). Partition this ball by
Lemma~\ref{geom:bucket} into at most \(2^{2n+6u}\) cells. Cauchy's
inequality gives at least \(P^2 2^{(2a-2)n-8u}\) ordered pairs in
a common cell.

For \(i=0\) or \(j\), fix a sample and count others in its cell
agreeing in the first \(i\) letters. Remove the common prefix
from both samples, leaving \(\bar v k_0\) fixed and \(\bar w' h\)
variable. The quotient has height at most four. We have
\[
 2^{2n-u-1}\le \norm{(\bar v k_0)^{-1}}\norm h
                       \le 2^{2n+u+3}.
\]
The lower bound follows by writing \(k_0=\bar v^{-1}\bar v k_0\).
Apply \eqref{eq:slab} at length \(m-i\) with \(W=4\), then
sum over \(h\). This gives the bound
\begin{equation}\label{eq:prefix-count}
             N^{m-i}2^{(a-2)n+7u}.
\end{equation}
Thus deleting pairs with equal first \(j\) letters costs at most
\(P^2 2^{(2a-2)n-22u}\). At least
\(P^2 2^{(2a-2)n-9u}\) pairs remain.
Their values \(V^{-1}X\) have height at most four and denominators
dividing \(F_{2mk}\). By \eqref{eq:code-rate} the number of values
is at most \(C_{2mk}\le P^2 2^u\), since \(4mk\le Ru\).
Another application of Cauchy's inequality shows that the number
\(\mathcal E\) of ordered pairs of retained pairs with equal value
satisfies
\begin{equation}\label{eq:repeat-lower}
               \mathcal E\ge P^2 2^{(4a-4)n-19u}.
\end{equation}

\paragraph{Upper bound}
For a repetition \(V^{-1}X=V'^{-1}X'\) put
\(z=X'X^{-1}=V'V^{-1}\). By Lemma~\ref{alphabet:multiplier},
\(D(z)\mid D^{2j}\), where \(D^{2j}\le2^d\) with
\(d=2jTk\le66Tu\). Classify \(z\) by the least \(l\ge0\)
with \(\norm z\le2^l\). Then
\(2^{l-1}\le\norm z\le 2^l\) and \(l\le2n+4u\).

For fixed \(z\), bound the number of samples \(X=\bar w h\)
for which \(zX=\bar v h'\) is also a sample. With \(y=h'h^{-1}\in H\)
we have
\[
     z\bar w y^{-1}=\bar v,\quad yh=h',\quad
             2^{l-3u}\le\norm y\le 2^{l+3u}.
\]
The last bounds follow by expressing \(y\) through \(z\) and
the words, and conversely. There are at most \(2^{al+7u}\)
choices for \(y\). For each, \eqref{eq:slab} with outside factors
\(z,y^{-1}\) and \(W=2^u\) permits at most
\(P2^{6u-2l}\) words \(w\). Indeed the product of the two heights
lies between \(2^{2l-3u-1}\) and \(2^{2l+3u}\), and
\(l\le2n+4u\) puts it in range. The number of \(h\)'s is bounded
both by \(b_n\) and by \(2^{2n-l+4u}\) from Lemma~\ref{geom:shell}
applied to the two integral shells for \(h,yh\). In particular
the number of such samples is at most
\[
              P 2^{(a-2)l+\min(an,2n-l)+50u}.
\]
Once \(X,z\) are given, count \(V\) in the cell of \(X\) by
\eqref{eq:prefix-count} with \(i=0\). The two remaining samples
are determined. Multiplying these bounds by \eqref{eq:mult-count}
gives at most
\[
        P^2 2^{(a-2)n+(2a-2)l+\min(an,2n-l)+Cd+62u}
\]
repetitions at level \(l\). The exponent before \(Cd+62u\) is
piecewise linear in \(l\). Up to \(2n\) its maximum occurs at
\((2-a)n\) or \(2n\), with respective deficits \(2(a-1)^2 n\)
and \((2-a)n\) from \((4a-4)n\). Beyond \(2n\) its slope is
at most one. Summing over at most \(2^u\) levels yields
\[
       \mathcal E\le P^2 2^{(4a-4-\Delta)n+Cd+67u}.
\]
Comparison with \eqref{eq:repeat-lower} forces
\(\Delta n\le Cd+86u\le(66CT+86)4n/J\), contradicting the
choice of \(J\). The block assertion follows from
Lemma~\ref{growth:links}.
\end{proof}

\section{Concentration of short words}\label{sec:slab}

We now prove Theorem~\ref{growth:slab}. The argument is independent
of the minimal obstruction. It uses a finite-place code to rule out
concentration near a proper subgroup and a real calculation to turn
that fact into separation at prescribed scales. We give the details
because a bound at just one length for each pair of outside factors
would not suffice in \eqref{eq:prefix-count}.

\subsection{A sequence of counterexamples}

Assume the assertion fails for fixed \(\ep,K,T\). We may decrease
\(\ep\) so that \(0<\ep\le1\). For each positive integer \(s\) take
\(B_*=128\cdot2^s\), choose a failing code with
\(k\ge sB_*\), and then a failing \(n\ge sk\).
Thus no \(m\) in the allowed range works. Write
\[
 Z=2^n,\quad r=Z^{-6},\quad l_0=2(\lfloor n/k\rfloor+1),\quad
 L=32\cdot 2^s l_0 .
\]
We have \(n\le kL\le B_*n\), \(L\le n/s\), and \(k\le n/s\).
Here and in the rest of the proof of the word estimate the limits
are along \(s\to\infty\). A positive factor at most \(Z^{o(1)}\)
is bounded by \(Z^\delta\) eventually for every fixed \(\delta>0\).
Any fixed polynomial in such factors has this same upper bound.
All word lengths used to concatenate separated sets below are fixed
before taking this limit.

Let \(A,N,D\) be the code, its size and denominator. Put
\[
                   \Sigma=A^8\cup(A^8)^{-1}.
\]
It has \(2N^8\) members by Lemma~\ref{alphabet:read}, since an
intersection would yield a word of length sixteen with zero exponent
at a prime dividing \(D\). We have \(D\le N^T\) and \(D\le Z^{o(1)}\).
The height of a letter of \(\Sigma\) is at most a fixed
\(V_0\ge1\). In particular \((2V_0)^L\le Z^{o(1)}\).

For a matrix \(x\) let \(\lambda(x)\) record the four floors
\(\lfloor x_{ij}/r\rfloor\). We use max-entry distance
\(\norm{x-y}\). In a set of diameter \(Cr\) there are at most
\((2\lceil C\rceil+1)^4\) labels. Inversion on determinant-one
matrices is an isometry, and multiplying by a matrix of height \(M\)
on either side is \(2M\)-Lipschitz. These facts will also be used
for products of a fixed number of matrices of height \(Z^{o(1)}\).

For a random matrix \(X\) of finite support let
\[
   E(X)=\sum_\lambda \Pr(\lambda(X)=\lambda)^2 .
\]
Here the index in the sum ranges over cell labels.
Write \(E_l\) for \(E(\bar u)\) with \(u\) a uniform string of
length \(l\) in \(\Sigma\). Products are always sampled with their
multiplicities.

\subsection{From a small energy to a uniform word estimate}

\begin{lemma}\label{slab:chart}
Suppose \(X\) is a finitely supported random element of \(\SL(\R)\)
of height at most \(M\ge1\), and each of its
cell probabilities is at most \(Q\), where \(Q\ge r^3\).
For \(U,V,W\) as in Theorem~\ref{growth:slab}, set
\(w=W/(\norm U\norm V)\ge r\). Then
\[
                \Pr(\norm{UXV}\le W)
                    \le (100M)^{100} Q w/r^3 .
\]
\end{lemma}
\begin{proof}
Complete a row of \(U/\norm U\) containing an entry of modulus one
to a determinant-one matrix \(P\) of height one, with the chosen
row first. This uses a signed coordinate vector as the other row.
Do the same with a column of \(V/\norm V\), obtaining \(R\).
The event in question implies that
\(PXR=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)\)
has \(|a|\le w\). All entries are bounded by \(4M\).
If \(8Mw>1\) the bound follows from \(Q\ge r^3\).
Otherwise \(ad-bc=1\) gives \(|c|\ge1/(8M)\).
Classify \(a,c,d\) into intervals of length \(r\). There are at most
\(5(w/r)(20M/r)^2\) triples. Within one triple the difference
of the determinant equations gives
\[
  |c|\,|b-b'|\le |ad-a'd'|+|b'|\,|c-c'|\le12Mr .
\]
Thus the original matrices have diameter at most \(384M^2r\)
in each part. The cell count above gives the bound.
\end{proof}

\begin{lemma}\label{slab:large}
For all sufficiently large \(s\),
\[
             E_l>Z^{-18+\ep/2}\qquad(0\le l\le 2^s l_0).
\]
\end{lemma}
\begin{proof}
Suppose a length \(l\) violates this bound. For \(L/2\le i\le L\)
write a random word of length \(i\) on \(A\) as two independent
blocks of length \(8l\) followed by a suffix, since \(16l\le i\).
Fix the suffix product \(z\). Denote the two block products by
\(x,y\) and their common distribution by \(\mu\). All three heights
are at most \(M=(2K)^L=Z^{o(1)}\).

For a fixed target label of \(xyz\) and fixed \(x\), the possible
\(y\)'s lie in a set of diameter at most \(4M^2 r\) by solving
for \(y\). The same holds for \(x\) with \(y\) fixed.
For each successful pair charge the endpoint whose own cell has
larger \(\mu\)-mass. If \(x\) is charged, the total admissible
mass of partners is at most
\((2\lceil4M^2\rceil+1)^4\mu(\lambda(x))\), writing the last
term for the mass of the cell. Summing over both orientations bounds
the probability of the target label by
\(2(2\lceil4M^2\rceil+1)^4 E(x)\).
A string of length \(8l\) on \(A\) splits injectively into \(l\)
positive letters in \(\Sigma\). Its normalized cell probabilities
are at most \(2^l\) times the corresponding probabilities on
\(\Sigma\). Hence \(E(x)\le 4^l E_l\).

After averaging over the suffix, all cell masses are at most
\(Q=Z^{-18+\ep/2+o(1)}\), where the factor multiplying
\(Z^{-18+\ep/2}\) can be taken at least one, uniformly in \(i,l\).
In particular \(Q\ge r^3\). By Lemma~\ref{slab:chart} the desired
probability is at most \(w Z^{\ep/2+o(1)}\le w Z^\ep\) for all
\(U,V,W\) in range. This is \eqref{eq:slab} with \(m=L\),
contrary to the choice of \(n\).
\end{proof}

Since \(E_{l_0}\le1\), some \(l=2^j l_0\), \(0\le j<s\), satisfies
\begin{equation}\label{eq:doubling}
              E_{2l}\ge Z^{-20/s}E_l .
\end{equation}
Otherwise \(E_{2^s l_0}<Z^{-20}\).
Fix this \(l\). If \(X,Y\) are the products of independent uniform
strings of length \(l\) on \(\Sigma\), then \(E(X)=E_l\) and
\(E(XY)=E_{2l}\). We also have \(N^{2l}\ge Z^4\).
The next section extracts a symmetric set of actual quotients
\(X^{-1}Y\) from \eqref{eq:doubling}.

\section{A set of quotients with few product cells}\label{sec:compress}

We include the weighted counting argument at the scale \(r\).
For a finite matrix set \(F\) let \(\mathcal N(F)\) be the number
of its occupied \(r\)-cells. The underlying probability on \(F\)
need not be uniform.

\begin{proposition}\label{flat:gate}
Let \(X,Y\) be independent, identically distributed determinant-one
rational matrices of finite support and height at most
\(M=Z^{o(1)}\), \(M\ge1\). Suppose
\(E(XY)\ge E(X)/X_0\) for \(1\le X_0=Z^{o(1)}\).
There is a finite symmetric set \(B\) containing \(I\) of height
at most \(2M^2\) such that
\[
     \Pr(X^{-1}Y\in B)\ge Z^{-o(1)},\qquad
     \mathcal N(B^j)\le E(X)^{-1} Z^{o(1)}
                      \quad\text{for each fixed }j\ge1 .
\]
The same \(B\) works for all these powers.
\end{proposition}
\begin{proof}
Write \(E=E(X)\), \(P=E^{-1}\), and \(\mu\) for the distribution
of the input label \(\lambda(X)\). Choose \(U\ge 2^{18}+X_0\),
still \(Z^{o(1)}\), dominating the following fixed polynomial bounds
in \(M\). A set of diameter \(Cr\) meets at most \(U\) cells for
\(C\le 10^4(1+M)^{10}\). We may, for instance, add
\((10^5(1+M)^{10})^4\) to \(2^{18}+X_0\).

\paragraph{Selecting cells of comparable mass}
Each output label of \(XY\) has probability at most \(2UE\).
For a fixed first factor the possible second factors meet at most
\(U\) cells, and conversely. Charge the endpoint of larger cell
mass as in Lemma~\ref{slab:large}. Let \(\mathcal Y\) consist of
the output labels of probability at least \(E/U^2\).
Then \(|\mathcal Y|\le PU^2\), and
\[
       \Pr(\lambda(XY)\in\mathcal Y)
         \ge \frac{E/U-E/U^2}{2UE}\ge\frac1{4U^2}.
\]
Indeed lighter labels contribute at most \(E/U^2\) to \(E(XY)\).

Restrict both input labels to masses in
\([E/U^{10},EU^{10}]\). At either end, masses above the interval
carry probability at most \(U^{-10}\) by the definition of \(E\).
With the other factor fixed, lighter labels contributing to
\(\mathcal Y\) have total mass at most
\(U|\mathcal Y|E/U^{10}\le U^{-7}\). The retained pairs
therefore have probability at least \(1/(8U^2)\).

Take one actual representative per retained input cell, forming
a set \(F\). Join \(x,y\in F\) in the two copies of a bipartite
graph if some retained pair in their cells has output in
\(\mathcal Y\). Each edge has probability at most \(E^2U^{20}\).
As \(|F|\le PU^{10}\), the number of edges is at least
\(P^2/(8U^{22})\), so
\[
              |F|\ge PU^{-20},\qquad
              \text{edge density}\ \ge\gamma=U^{-50}.
\]
Replacing the endpoints changes a product by at most \(4Mr\).
The product labels on edges thus lie in a set of size at most
\(PU^3\).

\paragraph{Counting four-edge walks}
Write \(f=|F|\), \(d=\gamma f\), \(t=\gamma^2 f/256\).
Call a pair of left vertices bad if it has fewer than \(t\) common
right neighbors. For a uniform right vertex let \(S\) be its
neighborhood and \(b(S)\) the number of ordered bad pairs in \(S\).
Then \(\mathbb E|S|\ge d\) and
\(\mathbb E b(S)\le f^2 t/f\). Hence some \(S\) satisfies
\(d|S|-16b(S)\ge d^2/2\), which gives \(|S|\ge d/2\) and
\(8b(S)\le |S|^2\).
Keep the vertices with at most \(|S|/4\) bad partners in \(S\),
obtaining \(F'\) with \(|F'|\ge\gamma f/4\).
Each \(x,y\in F'\) has at least
\[
       \tfrac12 |S|\,t^2\ \ge\ \gamma^5 f^3/2^{18}
\]
walks \(x,u,z,v,y\) on the two sides of the graph. Indeed at
least half the \(z\)'s in \(S\) are good with both endpoints.
The four edge products recover
\[
                  (xu)(zu)^{-1}(zv)(yv)^{-1}=xy^{-1}.
\]
Consider one pair of endpoints for each distinct label of \(xy^{-1}\).
For prescribed labels of the four products, the right side has
diameter at most \(32(2M^2)^3r\) by expanding the difference.
There are at most \(U\) chosen endpoint pairs. With one pair fixed,
the first three labels allow at most \(U^3\) choices of \(u,z,v\)
successively, since the representatives occupy different cells.
It follows that
\begin{equation}\label{eq:small-quotient}
 \mathcal N(F'(F')^{-1})
   \le \frac{(PU^3)^4 U^4 2^{18}}{\gamma^5 f^3}
   \le PU^{500},\qquad
       \frac{P}{4U^{70}}\le |F'|\le PU^{10}.
\end{equation}

\paragraph{Returning to actual quotients}
For \(a,b\in F'\), count the matches \(c,e\in F'\) satisfying
\(\lambda(ac^{-1})=\lambda(be^{-1})\).
Summing these counts gives the sum of squares of the multiplicities
of right quotient labels. By \eqref{eq:small-quotient} it is at least
\[
             |F'|^4/(PU^{500})\ge P^3/(256U^{780}).
\]
Each count is at most \(|F'|U\) by fixing \(c\) and solving for
the cell of \(e\). With \(w=P/U^{1000}\), at least \(P^2/U^{2000}\)
ordered pairs \((a,b)\) have \(w\) or more matches. Otherwise the
sum is bounded by \(|F'|^2w+(P^2/U^{2000})|F'|U\), too small.

For any such pair, multiplying the matched difference on the left
by \(a^{-1}\) and on the right by \(e\) shows that
\(\norm{a^{-1}b-c^{-1}e}\le4M^2r\).
If \(x,y\) lie in the input cells of \(a,b\), then
\[
             \norm{x^{-1}y-c^{-1}e}\le (4M^2+4M)r .
\]
Take \(B\) to consist of actual quotients \(x^{-1}y\) of support
elements that admit at least \(w\) representations within this
error as \(c^{-1}e\), \(c,e\in F'\). Inversion preserves distance,
and \(I\) has \(|F'|\ge w\) representations. By disjointness of the
ordered input cell pairs,
\[
              \Pr(X^{-1}Y\in B)\ge
                 (P^2/U^{2000})(E/U^{10})^2=U^{-2020}.
\]

\paragraph{Controlling every fixed power}
Let \(R_j=\mathcal N(B^j(F')^{-1})\). Choose one expression
\(ugx^{-1}\), \(u\in B^j,\ g\in B,\ x\in F'\), for each of the
\(R_{j+1}\) output labels. For every approximate representation
\(g\simeq c^{-1}e\) just defined, record
\[
                       \lambda(uc^{-1}),\quad \lambda(ex^{-1}).
\]
These records have at most \(R_j PU^{500}\) possibilities.
For fixed \(j\), all factors have height at most \(Z^{o(1)}\).
The two records determine \(ugx^{-1}\) to within \(rZ^{o(1)}\)
by multiplication, hence there are at most \(Z^{o(1)}\) possible
chosen expressions. For each expression the first record restricts
\(c\) to at most \(Z^{o(1)}\) cells by inversion and multiplication.
For each \(c\) the bound on \(\norm{g-c^{-1}e}\) restricts \(e\)
in the same way. Each of these cells contains at most one element
of \(F'\). Counting the records with multiplicity gives
\[
                R_{j+1}w\le R_j PU^{500} Z^{o(1)} .
\]
Since \(R_0\le PU^{10}\), induction gives \(R_j\le P Z^{o(1)}\).
Right multiplying by any fixed member of \(F'\) costs at most
\(Z^{o(1)}\) labels per cell and recovers \(B^j\) as a subset.
\end{proof}

Apply Proposition~\ref{flat:gate} to \eqref{eq:doubling}, taking
\(X_0=Z^{20/s}\). Lemma~\ref{slab:large} gives, for each fixed \(j\),
\begin{equation}\label{eq:gate-cap}
          \mathcal N(B^j)\le Z^{18-\ep/2+o(1)} .
\end{equation}
We will now contradict this bound. The first step uses the rational
denominators. The next two use real arithmetic and conjugation on
trace-zero matrices.

\section{Escape from line stabilizers and separated products}\label{sec:escape}

We use prefixes at a single prime to control the proportion of
strings whose product belongs to a prescribed coset. By varying the
length of a suffix we obtain two consequences for the same set of
matrix quotients. Short suffixes give matrices with a small common
denominator, and longer ones give many separated real points.

For real \(2\)-by-\(2\) matrices use the maximum entry norm
\(\norm{\cdot}\) and write
\[
 [X,Y]=XY-YX,\qquad \Ad(g)X=gXg^{-1},\qquad
 X^\circ=X-\tfrac12\operatorname{tr}(X)I .
\]
For a set \(D\subseteq\SL(\Q)\), define \(\mathrm{Moves}(D)\) by
\begin{equation}\label{esc:moves}
 \forall X\in M_2(\R),\quad
    X\ne0,\ \operatorname{tr}(X)=0\quad\Longrightarrow\quad
              \exists g\in D,\quad [X,\Ad(g)X]\ne0 .
\end{equation}

\begin{proposition}\label{flat:escape}
Let \(Z=2^n\to\infty\), and fix \(T\ge1\). At each scale let \(A\)
be a code as in Definition~\ref{alphabet:code}, with \(N=|A|\ge9\)
and denominator \(1<d\le N^T\), where \(d=Z^{o(1)}\). Put
\[
              \Sigma=A^8\cup(A^8)^{-1},\qquad
              \max_{x\in\Sigma}\norm x\le V,\quad V\ge1 .
\]
Let the integer \(\ell\ge1\) satisfy
\(N^{2\ell}\ge Z^4\) and \((2V)^\ell=Z^{o(1)}\).
Suppose \(B\subseteq\SL(\Q)\) is a finite symmetric set containing
\(I\), with \(\max_{x\in B}\norm x=Z^{o(1)}\). Let \(u,v\)
be independent uniform strings in \(\Sigma^{\times\ell}\) and assume
\[
             \rho=\Pr\{\bar u^{-1}\bar v\in B\}\ge Z^{-o(1)} .
\]
Then \(K=B^2\) has the following properties at all sufficiently
large scales.
\begin{enumerate}
\item There is a finite symmetric \(D\subseteq K\) containing
\(I\), satisfying \(\mathrm{Moves}(D)\), with a common positive
integer denominator \(d_0=Z^{o(1)}\). Thus \(d_0g\) is integral
for every \(g\in D\).
\item For any fixed \(0<b<4\) and \(c>4Tb\), the set \(K\)
contains at least \(Z^b\) points at pairwise distances at least
\(Z^{-c}\), once the scale is sufficiently large in terms of
\(b,c\).
\end{enumerate}
\end{proposition}

\subsection{A weighted count of returns}

Fix one scale and any prime \(p\mid d\). Put \(h=v_p(d)>0\),
\(e=e_p\) and \(s_\Sigma=|\Sigma|\).
The two sets \(A^8\) and \((A^8)^{-1}=(A^{-1})^8\) are disjoint,
since otherwise \(I\in A^{16}\), contrary to additivity of \(e\)
in Lemma~\ref{alphabet:read}. Thus
\[
                 s_\Sigma=2N^8,\qquad e(g)=8h\quad(g\in\Sigma).
\]
For \(x\in\SL(\Q)\) define
\[
 W(x)=N^{-\lfloor e(x)/(2h)\rfloor},\qquad
     j(g,x)=\left\lfloor\frac{(g|x)_p}{2h}\right\rfloor .
\]
Here \((g|x)_p=e(g)+e(x)-e(g^{-1}x)\) is the forward overlap.

\begin{lemma}\label{esc:schur}
For every \(x\in\SL(\Q)\),
\[
                  N^2\sum_{g\in\Sigma} W(g^{-1}x)
                       \le s_\Sigma W(x).
\]
\end{lemma}

\begin{proof}
We have \(0\le j(g,x)\le8\), since the overlap is at most \(2e(g)\).
For each \(j\in\{0,\ldots,8\}\) at most \(N^{8-j}\) elements
\(g\in A^8\) have \(j(g,x)=j\) by Lemma~\ref{alphabet:read}.
The same bound holds in the inverse half. For such an element,
\[
 \left\lfloor\frac{e(g^{-1}x)}{2h}\right\rfloor+j
      \ \ge\ \left\lfloor\frac{e(x)}{2h}\right\rfloor+3 .
\]
Indeed the two numbers before taking floors sum to
\(4+e(x)/(2h)\). Hence
\[
                 N^2 W(g^{-1}x)\le N^{j-1}W(x).
\]
Each of the nine depths contributes at most \(N^7W(x)\)
on each half. Since \(9\le N\), summing proves the claim.
\end{proof}

Let \(\mathcal W_j=\Sigma^{\times j}\) be the set of strings
of length \(j\), including the empty string when \(j=0\).
Iterating Lemma~\ref{esc:schur} by conditioning on the first letter
gives
\[
       N^{2j}\sum_{w\in\mathcal W_j} W(\bar w^{-1}x)
                                  \le s_\Sigma^j W(x).
\]
For \(x=I\) every return to \(I\) contributes \(1\), and all
other terms are nonnegative. Thus the number of returning strings
is at most \(s_\Sigma^j/N^{2j}\).

\subsection{Passing from the identity to cosets}

\begin{lemma}\label{esc:coset}
For every metabelian subgroup \(L\le\SL(\Q)\), every \(x\in\SL(\Q)\)
and every \(j\ge0\),
\begin{equation}\label{esc:escape}
            N^{2j}\#\{w\in\mathcal W_j:\bar w\in xL\}
                          \le s_\Sigma^j .
\end{equation}
\end{lemma}

\begin{proof}
First suppose the bound for \(L\) itself holds at every length.
For any family \(F\subseteq\mathcal W_j\) with products in \(xL\),
send \((u,v)\in F^2\) to the concatenation of the reversed
string of inverse letters of \(u\) with \(v\). This is a string in
\(\mathcal W_{2j}\) by symmetry, its product \(\bar u^{-1}\bar v\)
lies in \(L\), and the ordered pair is recovered by cutting in
the middle. Applying the bound at length \(2j\) to these
\(|F|^2\) strings proves the coset version.

Next assume the coset bound holds for the derived subgroup \(L'\).
Fix \(F\subseteq\mathcal W_j\) with all products in \(L\).
Concatenate \(k\) strings chosen from \(F\) in order. Since the
block length is fixed, the \(|F|^k\) choices give distinct strings
of length \(kj\). This holds also when \(j=0\), since then
\(|F|\le1\). Record how often each string of \(F\) occurs.
There are at most \((k+1)^{|F|}\) records. For a fixed record
all products agree in the abelian group \(L/L'\) and therefore
land in one coset of \(L'\). Thus for every \(k\ge1\),
\begin{equation}\label{esc:batch}
           (N^{2j}|F|)^k\le (k+1)^{|F|}(s_\Sigma^j)^k.
\end{equation}

To remove the polynomial factor, write \(a=N^{2j}|F|\),
\(b=s_\Sigma^j\), \(m=|F|\). If \(a>b\), then the binomial
expansion gives \((k+1)b^k\le b a^k\) for every \(k\ge1\).
Raise this to power \(m+1\) and apply \eqref{esc:batch} at
\(k(m+1)\). After cancellation we obtain
\[
        (k+1)^{m+1}\le b^{m+1}\bigl(k(m+1)+1\bigr)^m
                 \le b^{m+1}(m+1)^m(k+1)^m .
\]
Taking \(k=b^{m+1}(m+1)^m\) is impossible. This proves the
bound for \(L\) and hence for its cosets. Starting with the
return estimate, the first step gives the coset bound for the
trivial subgroup. Apply the second step twice, since \(L''=\{I\}\)
for metabelian \(L\).
\end{proof}

\subsection{The stabilizer of a traceless line}

Define
\[
        \langle X,Y\rangle=
          \operatorname{tr}(X)\operatorname{tr}(Y)-2\operatorname{tr}(XY).
\]
For all \(X,Y,W\in M_2(\R)\),
\begin{equation}\label{esc:triple}
       [X,[Y,W]]=\langle X,W\rangle Y^\circ
                                  -\langle X,Y\rangle W^\circ .
\end{equation}
Both sides are unchanged when scalar parts are removed. For
traceless \(A,B\), direct multiplication gives
\(AB+BA=\operatorname{tr}(AB)I\). Applying this to
\(XY+YX\) and \(XW+WX\) in the expanded double bracket gives
\(2\operatorname{tr}(XY)W-2\operatorname{tr}(XW)Y\) in the
traceless case, as required.

\begin{lemma}\label{esc:line}
For a nonzero real traceless matrix \(X\), the subgroup
\[
        L_X=\{g\in\SL(\Q):\Ad(g)X\in\R^\times X\}
\]
is metabelian, and \(g\in L_X\) if and only if
\([X,\Ad(g)X]=0\).
\end{lemma}

\begin{proof}
Choose \(T_0\) with \(\langle T_0,X\rangle\ne0\), which is
possible by testing the matrix units against the nonzero entries
of \(X\). If \([X,Y]=0\), then \eqref{esc:triple} gives
\[
       \langle T_0,X\rangle Y^\circ=\langle T_0,Y\rangle X .
\]
Hence the centralizer of \(X\) in \(M_2(\R)\) is the commutative
space \(\R I+\R X\). Taking \(Y=\Ad(g)X\), which is traceless
and nonzero, proves the equivalence. The action of \(L_X\) on the
line \(\R X\) is by nonzero scalars. Its commutator subgroup
therefore fixes \(X\) pointwise under conjugation and is contained
in this commutative centralizer.
\end{proof}

\subsection{Reading the last part of a sampled string}

\begin{proof}[Proof of Proposition~\ref{flat:escape}]
Fix \(0\le j\le\ell\). Split the second string as \(v=v_0w\),
where \(v_0\) has length \(\ell-j\). For \(u\in\mathcal W_\ell\),
\(v_0\in\mathcal W_{\ell-j}\), put \(a=\bar u^{-1}\bar v_0\)
and
\[
            F_j(a)=\{w\in\mathcal W_j:a\bar w\in B\}.
\]
Adding \(|F_j(a)|\) over these pairs counts exactly
\(\rho s_\Sigma^{2\ell}\) pairs of full strings. There are
\(s_\Sigma^{2\ell-j}\) prefix choices \((u,v_0)\), so we may
choose one with
\begin{equation}\label{esc:sample}
                      |F_j(a)|\ge\rho s_\Sigma^j .
\end{equation}
The choice can depend on \(j\). Each letter of \(\Sigma\) has
entries in \(d^{-8}\Z\), since inversion preserves the denominator.
Hence every \(\bar w\) with \(w\in\mathcal W_j\) has entries in
\(d^{-8j}\Z\).

For \(1\le M\le N^{2\ell}\), let \(j\) be the least integer
with \(N^{2j}\ge M\). Then
\begin{equation}\label{esc:minimum}
               j\le\ell,\qquad d^{8j}\le d^8 M^{4T}.
\end{equation}
This is immediate for \(j=0\). Otherwise
\(d^{8(j-1)}\le (N^{2(j-1)})^{4T}<M^{4T}\).

\paragraph{Moving every line}
Use \eqref{esc:minimum} with \(M=2/\rho\), permissible at all
large scales since \(\rho^{-1}=Z^{o(1)}\) and \(N^{2\ell}\ge Z^4\).
Take \(F=F_j(a)\) as in \eqref{esc:sample} and set
\[
                D=\{\bar w^{-1}\bar w':w,w'\in F\}.
\]
It is finite, symmetric and contains \(I\), since \(F\ne\varnothing\).
As \(\bar w^{-1}\bar w'=(a\bar w)^{-1}(a\bar w')\), we have
\(D\subseteq B^{-1}B=K\). If \eqref{esc:moves} failed at \(X\),
then Lemma~\ref{esc:line} would give \(D\subseteq L_X\).
Fixing one \(w\in F\), all products of \(F\) would belong to
\(\bar wL_X\). Lemma~\ref{esc:coset} would imply
\(N^{2j}|F|\le s_\Sigma^j\), whereas \eqref{esc:sample} gives
\(N^{2j}|F|\ge2s_\Sigma^j\). This proves \(\mathrm{Moves}(D)\)
for all traceless lines at once. The common denominator satisfies
\[
               d_0=d^{16j}\le d^{16}(2/\rho)^{8T}=Z^{o(1)} .
\]

\paragraph{Separation after translation}
Use \eqref{esc:minimum} again, now with \(M=Z^b/\rho\), which is
at most \(N^{2\ell}\) for all large scales because \(b<4\).
Use the resulting \(j\) and another choice in \eqref{esc:sample}.
In the image
\[
                  P=\{a\bar w:w\in F_j(a)\}\subseteq B
\]
each point comes from at most \(s_\Sigma^j/N^{2j}\) strings by
Lemma~\ref{esc:coset} with \(L=\{I\}\). Thus
\(|P|\ge \rho N^{2j}\ge Z^b\).

For distinct image points \(a\bar w,a\bar w'\), the two suffix
products differ by at least \(d^{-8j}\) in some entry. Each string
of length \(i\) has product of height at most \((2V)^i\). Hence
\(\norm a\le(2V)^{2\ell+1}\), and
\[
 d^{-8j}\le\norm{\bar w-\bar w'}
    \le 2\norm{a^{-1}}\norm{a\bar w-a\bar w'}
    \le 2(2V)^{2\ell+1}\norm{a\bar w-a\bar w'} .
\]
By \eqref{esc:minimum} and \(\ell\ge1\),
\[
       2(2V)^{2\ell+1}d^{8j}
        \le 2(2V)^{3\ell}d^8(Z^b/\rho)^{4T}=Z^{4Tb+o(1)}.
\]
This is at most \(Z^c\) eventually for each \(c>4Tb\), as required.
The separated points already lie in \(B\subseteq K\) since \(I\in B\).
\end{proof}

\section{Arithmetic growth of scalar sets}\label{sec:scalar}

Let \(A\subset\R\) be finite.  Write \(\operatorname{Pack}(A,\rho,M)\)
if \(A\) contains a set of at least \(M\) elements with
\(|u-v|\ge\rho\) for every two distinct elements \(u,v\).
We allow \(M\) to be real.  Define finite sets of values of arithmetic
expressions by
\begin{equation}\label{scal:expr}
 \mathcal E_0(A)=A,\qquad
 \mathcal E_{j+1}(A)=F\cup(F+F)\cup(F-F)\cup(F\cdot F),
 \quad F=\mathcal E_j(A).
\end{equation}
Here all pairs from \(F\) are allowed, including equal elements.
The sets increase with \(j\) and
\(\mathcal E_l(\mathcal E_j(A))=\mathcal E_{j+l}(A)\).
We use quotients to select expressions, but all values we count are
built with the operations in \eqref{scal:expr}.

For an integer \(m\ge2\) define
\begin{equation}\label{scal:parameters}
 \begin{aligned}
 s_m&=80000m,\qquad &T_m&=m s_m,\qquad &h_m&=T_m-2s_m,\\
 I_m&=T_m^{h_m}, &d_m&=(T_m+6)h_m .
 \end{aligned}
\end{equation}
The stride \(s_m\) is the initial exponent on each of \(T_m\)
levels in a single step.  The full iteration requires a supply of
\(I_m\) input scales and uses expressions of depth at most \(d_m\).

\begin{proposition}\label{flat:scalar}
Let \(m\ge2\) be an integer and \(z\ge16,\ B\ge2\) real numbers.
Suppose
\[
 \{0,1\}\subseteq A\subseteq[-B,B],\qquad B^{2^{d_m}}\le z,
\]
and for each integer \(1\le i\le I_m\) suppose
\begin{equation}\label{scal:input}
 \operatorname{Pack}(A,z^{-iT_m},z^{i s_m}).
\end{equation}
Then
\begin{equation}\label{scal:output}
 \operatorname{Pack}\bigl(\mathcal E_{d_m}(A),
                 z^{-I_m T_m},z^{I_m(T_m-s_m)}\bigr).
\end{equation}
\end{proposition}

At the final resolution the exponent relative to the reciprocal
spacing has increased from \(1/m\) to \(1-1/m\).
We prove the result by gaining one unit in the numerator of the
exponent at each step.  The subsets witnessing the input bounds may
vary with \(i\).

\subsection{One step at several resolutions}

\begin{lemma}\label{scal:step}
Let \(x\ge16,\ y\ge1,\ \rho=1/x\).  Let \(a,b,T\) be integers with
\[
 a\ge8,\qquad b\ge7a+2,\qquad T\ge6a+b+2,
 \qquad x^4\le y^{a-6},\qquad 6xy^T\rho^{T-6a-b}\le1 .
\]
If \(\{0,1\}\subseteq A\subseteq[-x,x]\) and
\(\operatorname{Pack}(A,\rho^i,y^i)\) for every \(0\le i\le T\),
then
\[
 \operatorname{Pack}(\mathcal E_{T+6}(A),\rho^T,xy^T).
\]
\end{lemma}

Define the finite set of directions
\[
 \mathcal D=\{n/d:n,d\in A-A,\ |d|\ge\rho^a\}.
\]
Since \(0,1\in A\), we have \(0\in\mathcal D\).
In the proof below write \(A_i\) for any \(\rho^i\)-separated
subset of \(A\) with \(|A_i|\ge y^i\).
We distinguish two cases according to how closely \(\mathcal D\)
approximates \([0,1]\).

\subsection{When the directions form a net}

Suppose every \(t\in[0,1]\) is within distance strictly less than
\(\rho^{T-5a}\) of a direction.  Put
\[
 M=\lceil 2xy^T\rceil,\qquad \delta=\rho^{T-6a-b}.
\]
We have \(2xy^T\le M\le3xy^T\).
Since \(b-6a\ge a-6\), we have \(y^{b-6a}\ge x^4\ge3x\).
Consequently
\[
 |A_{T-6a}\times A_b|\ge y^{T-6a+b}\ge M .
\]
Choose \(M\) points in this product and denote their set by \(E\).
For \(0\le j<2M\) the point \(t_j=j\delta\) belongs to \([0,1]\)
by the last hypothesis on the parameters.
Choose \(n_j,d_j\in A-A\) with
\[
 |d_j|\ge\rho^a,\qquad |t_j-n_j/d_j|<\rho^{T-5a}.
\]
For \((u,v)\in E\) the value
\(\phi_j(u,v)=d_j u+n_jv\) lies in \(\mathcal E_3(A)\).

If the values at two distinct points \((u,v),(u',v')\in E\) differ
by less than \(\rho^T\), then
\begin{equation}\label{scal:near}
 |(u-u')+t_j(v-v')|
 \le\rho^{T-a}+2x\rho^{T-5a}
 \le\tfrac14\rho^{T-6a}.
\end{equation}
For the last bound use \(x\rho=1\) and \(\rho\le1/16\).
If \(v=v'\), separation in the first coordinate contradicts
\eqref{scal:near}.  Otherwise \(|v-v'|\ge\rho^b\).
If \eqref{scal:near} holds at two indices \(j,k\), subtraction gives
\(|t_j-t_k|\le\delta/2\), so \(j=k\).

Thus each ordered pair of distinct points contributes at most one
collision of size less than \(\rho^T\) among all \(2M\) projections.
Their total number is at most \(M^2\).
Some \(j\) has at most \(M/2\) such ordered pairs.  Delete from \(E\)
the first point of every such pair for this \(j\).
The remaining points have \(\rho^T\)-separated images and there are
at least \(M/2\ge xy^T\) of them.  This proves Lemma~\ref{scal:step}
in the first case.

\subsection{When the directions leave a gap}

Suppose now that \(t_0\in[0,1]\) has distance at least
\(\rho^{T-5a}\) from every element of \(\mathcal D\).
We first construct a positive offset using only our allowed operations.
For \(v\in A_a\) the integers \(\lfloor x(v+x)\rfloor\) take at most
\(\lfloor2x^2\rfloor+1<x^4\le y^a\) values.
Two points share such an integer, so there is an \(h\in A-A\) with
\(\rho^a\le h\le\rho\).
Take the least integer \(j\ge0\) with \(h^j\le\rho^{T-4a}\).
We have \(1\le j\le T\), and \(s=h^j\) satisfies
\[
 s\in\mathcal E_{T+1}(A),\qquad
 \rho^{T-3a}\le s,\qquad 2s\le\rho^{T-5a}.
\]
Indeed the lower bound uses \(h^{j-1}>\rho^{T-4a}\) and
\(h\ge\rho^a\).  The membership follows by successive multiplication
starting with \(h\in\mathcal E_1(A)\).

Let \(n/d\) be the largest member of \(\mathcal D\) at most \(t_0\),
with \(n,d\in A-A\) and \(|d|\ge\rho^a\).
The point \(t=n/d+s\) belongs to \([0,t_0]\).
Every direction at most \(t_0\) is at most \(n/d\), and
\(t_0-t\ge\rho^{T-5a}-s\ge s\).
We obtain
\begin{equation}\label{scal:far}
 |t-q|\ge\rho^{T-3a}\qquad(q\in\mathcal D).
\end{equation}

Choose the least \(i\ge0\) with \(\rho^i\le |d|\).  Then
\[
 0\le i\le a,\qquad |d|\rho^2\le\rho^i\le |d|.
\]
The upper bound on \(|d|\rho^2\) follows from \(|d|\le2x\) if \(i=0\),
and from \(|d|<\rho^{i-1}\) otherwise.
On \(A_{T-i}\times A_a\) consider the values
\(\psi(u,v)=d(u+tv)\).
At fixed \(v\), distinct \(u\)'s give differences of magnitude at
least \(\rho^i\rho^{T-i}=\rho^T\).  If \(v\ne v'\), the quotient
\((u'-u)/(v-v')\) belongs to \(\mathcal D\) by separation in \(A_a\).
Then
\[
 |\psi(u,v)-\psi(u',v')|
 =|d|\,|v-v'|\left|t-\frac{u'-u}{v-v'}\right|
 \ge\rho^a\rho^a\rho^{T-3a}\ge\rho^T .
\]

To compensate for the use of \(T-i\) in the first coordinate, add a
third coordinate from \(Z=A_{i-6}\) if \(i\ge6\), and from \(Z=\{0\}\)
otherwise.  When \(i\ge6\),
\[
 |\psi(u,v)|\le2x|d|\le2\rho^{i-3}\le\tfrac14\rho^{i-6}.
\]
Thus the values \(\psi(u,v)+w\) with distinct \(w\in Z\) are
separated by at least \(\rho^{i-6}/2\ge\rho^T\), even if the other
coordinates change.  At equal \(w\) we already have separation.
All these values are in \(\mathcal E_{T+6}(A)\), since
\[
 \psi(u,v)+w=d u+(n+d s)v+w .
\]
Indeed \(s\) is available at depth \(T+1\), \(n+ds\) at depth
\(T+3\), and the last multiplication and two additions cost three
more levels.  The number of values is at least
\[
 y^{T-i} y^a y^{\max\{i-6,0\}}\ge y^{T+a-6}\ge xy^T .
\]
This completes the proof of Lemma~\ref{scal:step}.

\subsection{Iteration over the prescribed grids}

Fix \(m\ge2\) and abbreviate \(T=T_m,\ s=s_m\).  For \(z\ge16\) put
\[
 \mathcal P(F,z,k)\quad\Longleftrightarrow\quad
             \operatorname{Pack}(F,z^{-T},z^k).
\]
We first verify a single increment.  Assume
\(s\le k\le T-s\), \(\{0,1\}\subseteq F\subseteq[-z,z]\),
and \(\mathcal P(F,z^i,k)\) for \(1\le i\le T\).
Then
\begin{equation}\label{scal:increment}
 \mathcal P\bigl(\mathcal E_{T+6}(F),z^T,k+1\bigr).
\end{equation}
To see this, in Lemma~\ref{scal:step} take
\[
 x=z^T,\quad y=z^k,\quad a=100m,\quad b=2000m .
\]
We have \(x\le y^m\le x^{m-1}\) by the bounds on \(k\), hence
\(x^4\le y^{4m}\le y^{a-6}\).  Also \(s\ge2600m+2\), so
\[
 6xy^T\le x^{2+(m-1)s}\le x^{T-6a-b}.
\]
The other parameter inequalities follow directly.  The required
packing for \(i=0\) follows from \(0\in F\), and for \(1\le i\le T\)
it is exactly the assumed bound.  The output has spacing
\(x^{-T}=(z^T)^{-T}\) and size at least \(xy^T=(z^T)^{k+1}\),
as claimed.

\begin{proof}[Proof of Proposition~\ref{flat:scalar}]
If \(A\subseteq[-B,B]\) with \(B\ge2\), induction in \eqref{scal:expr}
gives
\begin{equation}\label{scal:box}
 |v|\le B^{2^j}\qquad(v\in\mathcal E_j(A)).
\end{equation}
Indeed squaring the previous bound dominates both its double and
all products.

For \(0\le l\le h_m\), suppose that \(B^{2^{(T+6)l}}\le z\)
and that \(\mathcal P(A,z^i,s)\) holds for \(1\le i\le T^l\).
We prove by induction on \(l\), simultaneously for all \(z\ge16\), that
\begin{equation}\label{scal:grid}
 \mathcal P\bigl(\mathcal E_{(T+6)l}(A),z^{T^l},s+l\bigr).
\end{equation}
The case \(l=0\) is the input at \(i=1\).
Suppose now the hypotheses hold for \(l+1\le h_m\).
For every \(1\le i\le T\) apply the induction hypothesis with base
\(z^i\).  The requisite scales have exponents \(ij\le T^{l+1}\)
for \(1\le j\le T^l\), and the size assumption persists since
\(B^{2^{(T+6)l}}\le z\le z^i\).
Set \(F=\mathcal E_{(T+6)l}(A)\) and \(z'=z^{T^l}\).
This gives \(\mathcal P(F,(z')^i,s+l)\) for \(1\le i\le T\).
By \eqref{scal:box}, \(F\subseteq[-z',z']\), and \(F\) contains
\(0,1\).  As \(s+l\le T-s\), we may use \eqref{scal:increment}.
The identities \((z')^T=z^{T^{l+1}}\) and
\(\mathcal E_{T+6}(F)=\mathcal E_{(T+6)(l+1)}(A)\)
prove the next case of \eqref{scal:grid}.

Take \(l=h_m\).  We have \(s+h_m=T-s\), which gives
\eqref{scal:output} with exactly the input list \eqref{scal:input}.
This includes \(m=2\), when \(h_m=d_m=0\) and \(I_m=1\).
\end{proof}

\section{Adjoint coordinates and scalar expressions}\label{sec:lie}

We now turn separation at several scales into a large set of
products in the matrix group. The construction has two parts.
Nine real coordinates recover an adjoint action, and a rank-one
operator lets us implement scalar multiplication by composing
operators. We will then realize the resulting linear expressions
by group words near the identity.

\begin{proposition}\label{flat:lie}
Let \(Z=2^n\to\infty\) along a sequence, and fix an integer \(T\ge1\).
For each \(Z\) let \(K\subset\SL(\Q)\) be finite and symmetric,
with \(I\in K\) and \(\max_{g\in K}\norm{g}\le Z^{o(1)}\).
Suppose there is a symmetric subset \(D\subseteq K\) containing
\(I\) and a positive integer \(d_0\le Z^{o(1)}\) with
\(d_0 g\in M_2(\Z)\) for every \(g\in D\). Assume
\(\mathrm{Moves}(D)\) from \eqref{esc:moves}, meaning that
\[
 \text{for every }0\ne X\in\mathfrak{sl}_2(\R)
 \text{ there exists }g\in D\text{ with }[X,\Ad(g)X]\ne0 .
\]
Suppose also that for every fixed \(0<b<4\) and \(c>4Tb\),
for all sufficiently large \(Z\) the set \(K\) contains at least
\(Z^b\) points at pairwise distance at least \(Z^{-c}\).
Then for every fixed \(x<18\) there is a fixed positive integer
\(k\) such that, for all sufficiently large \(Z\), \(K^k\)
contains at least \(Z^x\) points at pairwise distance at least
\(Z^{-6}\). Distances here are given by the maximum absolute
entry of a difference.
\end{proposition}

Proposition~\ref{flat:escape} provides these hypotheses for its
set \(K=B^2\), since the height bound passes to products of fixed
length. In the proof below the notation for the frame and its
scalar set is local. All word lengths and expression depths are fixed
before taking the limit. They may depend on \(T,x\) and the fixed
auxiliary parameters. The sets and individual words may vary with
\(Z\). The notation \(Z^{o(1)}\) in upper bounds allows multiplication
by fixed constants and taking fixed powers. In lower bounds
\(Z^{-o(1)}\) allows the reciprocal losses. These estimates will
be uniform in the elements of the indicated finite sets.
The elementary bounds
\[
 \norm{XY}\le 2\norm X\norm Y,\qquad
 \norm{g^{-1}}=\norm g,\qquad
 \norm{\Ad(g)X}\le4\norm g^2\norm X
 \quad(g\in\SL(\R))
\]
show that every fixed power of \(K\) has height at most \(Z^{o(1)}\).
As \(I\in K\), any shorter product can be padded to the prescribed
length.

\subsection{A rank-one operator from short words}

Write \(\mathfrak g=\mathfrak{sl}_2(\R)\) for the space of
traceless real matrices. Recall the notation
\[
 X^\circ=X-\tfrac12\operatorname{tr}(X)I,\qquad
 \langle X,Y\rangle=\operatorname{tr}(X)\operatorname{tr}(Y)
                    -2\operatorname{tr}(XY),\qquad [X,Y]=XY-YX .
\]
Both the bracket and this pairing ignore scalar parts. The pairing
is symmetric and invariant under conjugation, and
\(\langle X,[Y,W]\rangle=\langle [X,Y],W\rangle\)
by cyclicity of the trace. We use \eqref{esc:triple} in the form
\[
 [X,[Y,W]]=\langle X,W\rangle Y^\circ-\langle X,Y\rangle W^\circ .
\]

For any \(X\) with \(X^\circ\ne0\) we can choose \(u\in D\)
and \(v\in D^2\) with
\begin{equation}\label{lie:orbit}
 \langle\Ad(v)X,[X,\Ad(u)X]\rangle\ne0 .
\end{equation}
Indeed, first choose \(u\) so \(Y=[X,\Ad(u)X]\ne0\) by applying
\(\mathrm{Moves}(D)\) to \(X^\circ\). Choose \(w\in D\) with
\([Y,\Ad(w)Y]\ne0\). Since
\(\Ad(w)Y=[\Ad(w)X,\Ad(wu)X]\), the triple bracket identity
gives \eqref{lie:orbit} for at least one of \(v=w,wu\).

Some \(g\in D^2\) has nonscalar square. In fact \(D\) contains
a nonscalar \(a\) by the movement hypothesis. Choose \(b\in D\)
with \([a,\Ad(b)a]\ne0\). If \(a^2,b^2,(ab)^2\) were all scalar,
the operators \(\Ad(a),\Ad(b)\) and their product would all square
to the identity. Hence \(\Ad(a)\) and \(\Ad(b)\) would commute.
Then \(\Ad(a)\) would fix \(\Ad(b)a\), a contradiction.

Apply \eqref{lie:orbit} to \(B=g^2\) and set
\[
 f=ugu^{-1},\qquad s_0=v^{-1},\qquad
 V=\Ad(s_0)[g^2,f^2],\qquad \lambda=\langle B,V\rangle .
\]
Thus \(g,f,s_0\in D^4\), \(V\in\mathfrak g\), and \(\lambda\ne0\)
since \(f^2=\Ad(u)B\). Define the rank-one operator
\(P(X)=\langle B,X\rangle V\) on \(\mathfrak g\). For
\(a\in\SL(\R)\) put \(D_a=\Ad(a)-\Ad(a^{-1})\). The two-by-two
identity \(a^{-1}=\operatorname{tr}(a)I-a\) gives
\(D_a X=[a^2,X]\). Consequently
\begin{equation}\label{lie:project}
 P=\Ad(s_0)D_g(D_gD_f-D_fD_g).
\end{equation}
Indeed the inner difference acts by bracketing with \([g^2,f^2]\),
and
\([B,[[B,f^2],X]]=\langle B,X\rangle[B,f^2]\)
since \(\langle B,[B,f^2]\rangle=0\). This realizes \(P\)
using conjugations, additions and subtractions, with no scalar
division.

\subsection{Two bases and nine coordinates}

Apply \eqref{lie:orbit} separately to \(B\) and \(V\). This gives
\(u_i,v_j\in D^2\), \(1\le i,j\le3\), with \(u_1=v_1=I\), such
that
\[
 B_i=\Ad(u_i)B,\qquad V_j=\Ad(v_j)V
\]
are two triples of nonzero volume, where
\(\omega(C_1,C_2,C_3)=\langle C_3,[C_1,C_2]\rangle\).
The \(B_i^\circ\) and the \(V_j\) are bases of \(\mathfrak g\).
We record quantitative bounds because the triples depend on \(Z\).

Let \(L\ge1\) bound the heights in \(D^4\) with \(L\le Z^{o(1)}\),
and set \(R=256L^8+d_0^{80}\). Each \(B_i,V_j\) has norm at most
\(R\). Indeed \(\norm{B}\le2L^2,\ \norm{V}\le64L^6\), using
\(\norm{[X,Y]}\le4\norm X\norm Y\), and each further conjugation
costs at most \(4L^2\). Furthermore
\begin{equation}\label{lie:den}
 |\lambda|,\quad|\omega(B_1,B_2,B_3)|,\quad
 |\omega(V_1,V_2,V_3)|\ \ge R^{-1}.
\end{equation}
To see this, the denominators of \(B,V\) divide \(d_0^8,d_0^{24}\),
respectively, since a word of length \(l\) in \(D\) is cleared by
\(d_0^l\). Thus \(d_0^{32}\) clears \(\lambda\). For either triple,
if \(d_0^l\) clears its first matrix, the other two are cleared by
\(d_0^{l+4}\), so \(d_0^{3l+8}\) clears the volume. The largest
exponent needed is \(80\). All three numbers in \eqref{lie:den}
are nonzero.

For either triple \((C_1,C_2,C_3)\) let \(\omega\) denote its
volume. For \(X\in\mathfrak g\),
\begin{equation}\label{lie:coordinates}
 \omega X
 =\sum_{\mathrm{cyc}}\langle C_1,X\rangle[C_2,C_3]
 =\sum_{\mathrm{cyc}}\langle[C_2,C_3],X\rangle C_1^\circ .
\end{equation}
In fact \([C_2,C_3]\) pairs to zero with \(C_2,C_3\) and to
\(\omega\) with \(C_1\), and cyclically. This gives two dual
bases up to the common factor \(\omega\), proving the identities.
By \(|\langle U,W\rangle|\le12\norm U\norm W\) and the bracket
bound, we obtain
\begin{equation}\label{lie:control}
 \begin{aligned}
 \norm X&\le12R^3\max_i|\langle B_i,X\rangle|,\\
 \max_j |a_j|&\le48R^3\norm{\sum_j a_j V_j},\\
 \norm{F(X)}&\le144R^3\norm X\max_j\norm{F(V_j)}
 \end{aligned}
\end{equation}
for every real linear map \(F\) on \(\mathfrak g\). The second
line pairs the sum with each complementary bracket, and the last
applies \(F\) to the last expansion in \eqref{lie:coordinates}.

Define
\begin{equation}\label{lie:scalars}
 \sigma(b)=\langle B,\Ad(b)V\rangle,\qquad
 A=\{0,1\}\cup\{\sigma(b):b\in K^5\}.
\end{equation}
If \(M\ge1\) bounds the heights in \(K^5\), then
\(A\subseteq[-48R^2M^2,48R^2M^2]\). For \(b\in K\) all nine
coordinates
\[
 p_{ij}(b)=\langle B_i,\Ad(b)V_j\rangle
          =\sigma(u_i^{-1}bv_j)
\]
belong to this one set \(A\).

\begin{lemma}\label{lie:recover}
There is a factor \(J\ge1\), \(J\le Z^{o(1)}\), such that
for \(b,c\in K\)
\[
 \min\{\norm{b-c},\norm{b+c}\}
 \le J \max_{i,j}|p_{ij}(b)-p_{ij}(c)|.
\]
Consequently, if a subset of \(K\) of size \(N\) has pairwise
distances at least \(s\) and \(4Jr<s\) for \(r>0\), then \(A\)
has an \(r\)-separated subset of size at least \((N/2)^{1/9}\).
\end{lemma}

\begin{proof}
Choose \(M\le Z^{o(1)}\) as above. Denote the maximum on the right
by \(\eta\), and put \(F=\Ad(b)-\Ad(c)\). The first and third
lines of \eqref{lie:control} give
\(\norm{F(X)}\le1728R^6\eta\norm X\) for \(X\in\mathfrak g\).
For \(Y=c^{-1}b\) we have \([Y,X]=c^{-1}F(X)b\). Testing with
the off-diagonal matrix units \(E_{12},E_{21}\) gives
\[
 |Y_{12}|,\ |Y_{21}|,\ |Y_{11}-Y_{22}|\le
 d,\qquad d=4M^2\cdot1728R^6\eta .
\]
Replace \(Y\) by \(-Y\) if needed to have \(Y_{11}\ge0\).
Since \(\norm Y\le2M^2\) and \(\det Y=1\),
\[
 |Y_{11}-1|\le|Y_{11}^2-1|
 =|Y_{11}(Y_{11}-Y_{22})+Y_{12}Y_{21}|\le4M^2d.
\]
Thus \(\norm{Y-I}\le(4M^2+1)d\) after the choice of sign.
Multiplication by \(c\) gives the first assertion with
\(J=2M(4M^2+1)4M^2\cdot1728R^6\).

Let \(S\) be a maximal \(r\)-separated subset of \(A\).
Round each of the nine coordinates to an element of \(S\)
at distance less than \(r\). If two distinct matrices receive
the same nine labels, the estimate just proved forces their sum
to have norm at most \(2Jr\), since their difference has norm at
least \(s\). Three matrices cannot share the labels, as subtracting
two such sums would give a difference of norm at most \(4Jr<s\).
Hence \(N\le2|S|^9\).
\end{proof}

\subsection{Implementing scalar expressions}

Let \(\mathcal B\subseteq\SL(\R)\) be a symmetric set containing \(I\).
Starting at depth zero with \(X\in\mathfrak g\) and \(0\), we allow
one more level to retain a previous expression, conjugate one by
an element of \(\mathcal B\), or add or subtract two previous
expressions. These operations preserve trace zero. Composing
two such linear constructions costs at most the sum of their
depths, by substitution. Each depth-\(l\) expression is a signed
sum of at most \(2^l\) terms \(\Ad(w)X\) with \(w\in\mathcal B^l\),
as follows inductively by distributing conjugations.

Suppose \(\mathcal B\) contains \(D^4\) and \(K^5\).
Formula \eqref{lie:project} produces \(P(X)\) in depth at most
eight. Each \(D_a\) costs two levels, the difference of the two
compositions one additional level, and the last conjugation one.
For every \(b\in K^5\) the identity
\[
 P\Ad(b)P=\sigma(b)P
\]
produces \(\sigma(b)P(X)\) in depth at most \(17\).
This also works for the two extra scalars \(0,1\) in \(A\).

Use the scalar expressions \(\mathcal E_l(A)\) of
\eqref{scal:expr}, starting from \(A\) and allowing
retention, addition, subtraction and multiplication at each level.
Set \(P_l=P^{2^l}\) with powers taken under composition. For every
\(a\in\mathcal E_l(A)\) we can produce \(aP_l(X)\) in depth
at most \(c_l\), where
\[
 c_0=17,\qquad c_{l+1}=2c_l+1,\qquad
 P_l(X)=\lambda^{2^l-1}\langle B,X\rangle V .
\]
Indeed \(P^2=\lambda P\). For a product of scalars, compose their
level-\(l\) operators to obtain the level-\((l+1)\) operator.
For a retained scalar, first compose with the operator for \(1\)
at level \(l\). This also puts two summands or terms of a difference
on the same power of \(P\) before adding or subtracting.

For a given \(X\) choose \(i\) maximizing
\(|\langle B_i,X\rangle|\). First use \(\Ad(u_i^{-1})X\)
as input, then use the operator for \(a_j\), and conjugate the
output by \(v_j\). Thus for each triple of scalars
\(a_j\in\mathcal E_l(A)\) the expression
\begin{equation}\label{lie:cube}
 Y(a_1,a_2,a_3)=
 \lambda^{2^l-1}\langle B_i,X\rangle\sum_{j=1}^3 a_j V_j
\end{equation}
has depth at most \(c_l+4\), including the final two additions.
By \eqref{lie:den} and \eqref{lie:control}, for any two triples
\(\mathbf a,\mathbf a'\) we have
\begin{equation}\label{lie:cubegap}
 \norm{Y(\mathbf a)-Y(\mathbf a')}
 \ge
 \frac{\norm X\max_j|a_j-a_j'|}
      {(48R^3)(12R^3)R^{2^l-1}} .
\end{equation}
For fixed \(l\) the denominator here is at most \(Z^{o(1)}\).

\subsection{From linear expressions to group products}

Put \(d(w)=\norm{w-I}\) for \(w\in\SL(\R)\). Since
\(\det(w-I)=2-\operatorname{tr}(w)\), the traceless part satisfies
\begin{equation}\label{lie:linear}
 \norm{w-I-w^\circ}\le d(w)^2,\qquad
 \norm{w^\circ}\ge d(w)/2\quad\text{if } d(w)\le1/2 .
\end{equation}
The first estimate uses \(|\det U|\le2\norm U^2\), and the second
follows from the first by the triangle inequality.

\begin{lemma}\label{lie:realize}
Suppose \(w\in\mathcal B\), \(\rho=d(w)\le1\), and
\(M\ge1\) bounds the heights in \(\mathcal B\).
For every depth-\(l\) linear expression \(Y\) starting from
\(X=w^\circ\), there is \(y\in\mathcal B^{N_l}\) with
\[
 d(y)\le F_l\rho,\qquad \norm{y-I-Y}\le F_l\rho^2,
\]
where \(N_0=F_0=1\) and
\[
 N_{l+1}=2N_l+2,\qquad
 F_{l+1}=2F_l+2F_l^2+4M^2F_l .
\]
\end{lemma}

\begin{proof}
For \(X\) use \(w\) and \eqref{lie:linear}, and for \(0\) use \(I\).
Inversion realizes negation with no increase of either bound.
Indeed the adjugate is linear and norm preserving for two-by-two
matrices, equals the inverse at determinant one, and sends a
traceless matrix to its negative. Conjugation multiplies both
bounds by at most \(4M^2\) and adds two letters. To realize
addition use the product \(y_1y_2\). The difference from
\(I+Y_1+Y_2\) is the sum of the two errors and
\((y_1-I)(y_2-I)\), of norm at most \(2F_l^2\rho^2\) for the
last term. In the same way \(d(y_1y_2)\le2F_l\rho+2F_l^2\rho^2\).
These bounds also handle subtraction by inverting the second
factor. They give the stated recurrences, allowing padding by \(I\).
\end{proof}

In particular, if \(\mathcal B=K^j\) for fixed \(j\ge5\) and
\(l\) is fixed, all \(F_l\) here are at most \(Z^{o(1)}\).
For a scalar set \(S\subseteq\mathcal E_l(A)\) separated at
distance \(r>0\), use \eqref{lie:cube} on every triple in \(S^3\)
with \(X=w^\circ,\ 0<\rho=d(w)\le1/2\).
From \eqref{lie:cubegap}, \eqref{lie:linear} and
Lemma~\ref{lie:realize}, the resulting words have distance at
most \(Z^{o(1)}\rho\) from \(I\), and the distance between words
from distinct triples is at least
\begin{equation}\label{lie:realgap}
 Z^{-o(1)}r\rho-Z^{o(1)}\rho^2 .
\end{equation}
Here the first loss is twice the denominator in
\eqref{lie:cubegap}, and the second is \(2F_{c_l+4}\).
The words lie in \(K^{jN_{c_l+4}}\). Once the lower bound is
positive, this gives exactly \(|S|^3\) distinct matrices.

\section{Packing at successive radii}\label{lie:packing}

We continue the proof of Proposition~\ref{flat:lie}. To use
\eqref{lie:realgap} we must choose the size of \(w-I\). An
initial pair of nearby matrices gives only a range of sizes.
Short commutators let us move down that range with control of
how far we go in one step.

\subsection{A transverse conjugate}

\begin{lemma}\label{lie:transverse}
For \(X,Y\in\mathfrak g\) there is a \(g\in D^{40}\) such that
\[
 \norm X\norm Y\le
 J_1\norm{[X,\Ad(g)Y]},\qquad
 J_1=(144R^3)(12R^3)2^{10}.
\]
\end{lemma}

\begin{proof}
If \(X\) or \(Y\) is zero take \(g=I\). Otherwise,
commutation with \(E_{12},E_{21}\) tests the two off-diagonal
entries and the difference of the diagonal entries. Thus for
traceless \(X\),
\[
 \norm X\le\max\{\norm{[X,E_{12}]},\norm{[X,E_{21}]}\}.
\]
Apply the last line of \eqref{lie:control} to the map
\(W\mapsto[X,W]\). Some \(j\) satisfies
\(\norm X\le144R^3\norm{[X,V_j]}\), and some \(i\) satisfies
\(\norm Y\le12R^3|\langle B_i,Y\rangle|\).
The matrix
\[
 \langle B_i,Y\rangle V_j
 =\Ad(v_j)P\Ad(u_i^{-1})Y
\]
is a depth-ten expression from \(Y\) using \(\mathcal B=D^4\)
by \eqref{lie:project}. Expand it into at most \(2^{10}\) signed
conjugates \(\Ad(g)Y\), \(g\in D^{40}\).
Bracketing with \(X\) and taking the largest term proves the
claim by the triangle inequality.
\end{proof}

Let \(L_1\ge1\) bound the heights in \(D^{40}\), with
\(L_1\le Z^{o(1)}\). Suppose \(w,y\) satisfy
\[
 d(w),d(y)\le1/2,\qquad 4L_1^2d(y)\le1 .
\]
Take \(g\) from Lemma~\ref{lie:transverse} for \(w^\circ,y^\circ\),
put \(b=gyg^{-1}\), and form the group commutator
\(w'=wbw^{-1}b^{-1}\). Then
\begin{equation}\label{lie:shrink}
 \frac{d(w)d(y)}{64J_1}\le d(w')\le
 256L_1^2 d(w)d(y).
\end{equation}
In fact \(d(b)\le4L_1^2d(y)\le1\), so \(bw\) and its inverse
have norm at most \(8\). The exact identity
\[
 [w^\circ,\Ad(g)y^\circ]=[w,b]=(w'-I)bw
\]
bounds the bracket by \(16d(w')\). With \eqref{lie:linear}
and Lemma~\ref{lie:transverse} this gives the lower bound.
For the upper bound use
\([w,b]=[w-I,b-I]\), of norm at most \(4d(w)d(b)\),
and multiply by \((bw)^{-1}\). For word lengths in this step, use
\(K^2\) as the alphabet. If \(w\in (K^2)^l,\ y\in K^2\),
then \(w'\in (K^2)^{2l+162}\), since \(D\subseteq K^2\),
the conjugate \(b\) uses at most \(40+1+40\) letters,
and \(K^2\) is symmetric.

\subsection{One scale of the packing}

\begin{lemma}\label{lie:segment}
Under the hypotheses of Proposition~\ref{flat:lie}, fix
\(0<a<1/100\) and \(0<e\le6\). Some fixed power of \(K\)
contains, for all sufficiently large \(Z\), a set of cardinality
at least \(Z^{(1-16a)e}\), with separation at least
\(Z^{-(1-a)e}\), all of whose points lie within
\(Z^{-(2/3+a)e}\) of \(I\).
\end{lemma}

\begin{proof}
We choose a word near the identity and a scalar set at a compatible
resolution, then use the three coordinates in \eqref{lie:cube}.

\paragraph{Choosing a near-identity word}
Put
\[
 \delta=\frac{ae}{1000T},\qquad
 b_*=(2/3+2a)e,\qquad q_*=Z^{-b_*}.
\]
Choose \(b\) with \(4\delta<b<4\) and \(4Tb<ae/2\).
This is possible since \(16T\delta<ae/2\). By hypothesis \(K\)
contains \(Z^b\) or more points separated at distance \(Z^{-ae/2}\).
Partition the four entries into intervals of length \(Z^{-\delta}\).
Since the height bound is \(Z^{o(1)}\), at most
\(Z^{4\delta+o(1)}\) cells occur. Two distinct points \(u,v\)
therefore lie in the same cell. For \(y=u^{-1}v\in K^2\),
\[
 Z^{-ae/2-o(1)}\le d(y)\le Z^{-\delta+o(1)} .
\]
These follow from \(u(y-I)=v-u\) and the bounds on \(u,u^{-1}\).

Start at \(w=y\) and apply \eqref{lie:shrink} with this same \(y\)
until \(d(w)\le q_*\) for the first time. Each step multiplies the
distance by at most \(256L_1^2d(y)\le Z^{-\delta+o(1)}\),
so the hypotheses persist and any fixed integer \(j>b_*/\delta\)
bounds the number of steps for large \(Z\). All word lengths
are thus bounded independently of \(Z\). At the first crossing
the preceding distance exceeded \(q_*\), giving
\(d(w)\ge q_*d(y)/(64J_1)\). This holds also for an immediate
stop. In particular
\begin{equation}\label{lie:tune}
 Z^{-(2/3+3a)e}\le \rho=d(w)\le Z^{-(2/3+2a)e}
\end{equation}
for all sufficiently large \(Z\), since \(J_1\le Z^{o(1)}\)
and \(b_*+ae/2<(2/3+3a)e\).

\paragraph{Obtaining the scalar sets}
Choose an integer \(m\ge100T\) with \(1/m\le a\).
Recall the parameters in \eqref{scal:parameters} for the scalar argument,
\[
 s_m=80000m,\qquad T_m=m s_m,\qquad h_m=T_m-2s_m,\qquad
 I_m=T_m^{h_m},\qquad d_m=(T_m+6)h_m .
\]
Set
\[
 \beta=\frac{(1/3-5a)e}{I_m T_m}>0,\qquad z=Z^\beta .
\]
For each \(1\le i\le I_m\) we want a subset of \(A\) of size at
least \(z^{i s_m}\) separated at distance \(r_i=z^{-iT_m}\).
Let \(b_i=9\beta i s_m\), \(c_i=\beta i T_m/2\). We have
\[
 0<b_i\le 9(1/3-5a)e/m<4,\qquad
 4Tb_i<c_i
\]
because \(72T<m\). Increase \(b_i\) slightly to \(b_i'<4\) while
keeping \(4Tb_i'<c_i\). For all sufficiently large \(Z\), the
separation hypothesis supplies at least
\(Z^{b_i'}\ge2(z^{i s_m})^9\) elements of \(K\) separated by
\(Z^{-c_i}\). Since \(4Jr_i<Z^{-c_i}\) for large \(Z\),
Lemma~\ref{lie:recover} gives the desired subset. There are only
finitely many \(i\) after \(m\) has been fixed, so these bounds
hold simultaneously for the same \(A\), giving \eqref{scal:input}.

The set \(A\) contains \(0,1\). The size bound after
\eqref{lie:scalars} gives \(A\subseteq[-B_0,B_0]\) with
\(2\le B_0\le Z^{o(1)}\), hence \(B_0^{2^{d_m}}\le z\) and
\(z\ge16\) eventually. Proposition~\ref{flat:scalar} supplies
\(S\subseteq\mathcal E_{d_m}(A)\) with
\[
 |S|\ge z^{I_m(T_m-s_m)},\qquad
 \text{separation at least }\ r=z^{-I_m T_m}
                              =Z^{-(1/3-5a)e}.
\]

\paragraph{Realizing three independent coordinates}
Choose a fixed integer \(j_0\ge5\) large enough that the word
in \eqref{lie:tune} lies in \(K^{j_0}\), and take
\(\mathcal B=K^{j_0}\). Apply \eqref{lie:realgap} with
\(l=d_m\) to the triples from \(S^3\).
From \eqref{lie:tune},
\[
 r\rho\ge Z^{-(1-2a)e},\qquad
 \rho^2\le Z^{-(4/3+4a)e}.
\]
Thus the lower bound in \eqref{lie:realgap} exceeds
\(Z^{-(1-a)e}\) for all sufficiently large \(Z\), since
\(1-2a<1-a<4/3+4a\). Also the distance from \(I\) is at most
\(Z^{o(1)}\rho\le Z^{-(2/3+a)e}\).
The number of distinct matrices obtained is at least
\[
 |S|^3\ge Z^{3\beta I_m(T_m-s_m)}
       = Z^{(1-15a)(1-1/m)e}
       \ge Z^{(1-16a)e}.
\]
The last inequality uses \(1/m\le a\). All these matrices belong
to the same fixed power of \(K\), proving the lemma.
\end{proof}

\subsection{Joining the scales}

\begin{proof}[Proof of Proposition~\ref{flat:lie}]
Fix \(0<a<1/100\) so small that \(x<18(1-16a)\).
For each fixed integer \(j\ge0\) and \(0<e\le6\) we claim that
there exist a fixed integer \(k\) and \(v>0\) such that, eventually,
\(K^k\) has a \(Z^{-e}\)-separated subset within \(Z^{-v}\)
of \(I\) of size at least
\begin{equation}\label{lie:series}
 Z^{3(1-16a)e(1-(2/3)^{j+1})}.
\end{equation}
The case \(j=0\) follows from Lemma~\ref{lie:segment}, since
\(Z^{-(1-a)e}\ge Z^{-e}\).

For the induction step, take the set \(A_1\) obtained for
\(j\) at scale \(2e/3\), with radius \(Z^{-v_1}\) about \(I\).
Take \(A_2\) from Lemma~\ref{lie:segment} at scale \(e\), with
radius \(s=Z^{-(2/3+a)e}\). We multiply in this order.
For \(b,b'\in A_1\) and \(c,c'\in A_2\) the estimates
\[
 \norm{bc-b}\le4s,\qquad
 \norm{bc-bc'}\ge\tfrac14\norm{c-c'}
\]
follow from \(\norm b=\norm{b^{-1}}\le2\).
If \(b\ne b'\), the products \(bc,b'c'\) are separated by at
least \(Z^{-2e/3}-8s\ge Z^{-e}\) eventually. If \(b=b'\) and
\(c\ne c'\), their distance is at least
\(Z^{-(1-a)e}/4\ge Z^{-e}\) eventually. Thus the multiplication
map on \(A_1\times A_2\) is injective and preserves the required
separation. Its image lies within
\[
 Z^{-v_1}+s+2Z^{-v_1}s\le Z^{-v},\qquad
 v=\tfrac12\min\{v_1,(2/3+a)e\}>0
\]
of \(I\) for large \(Z\). The word lengths add, and the exponents
in the two size bounds give
\[
 3(1-16a)\tfrac{2e}{3}\big(1-(2/3)^{j+1}\big)+(1-16a)e
 =3(1-16a)e\big(1-(2/3)^{j+2}\big).
\]
This proves the induction. Take \(e=6\) and choose a fixed \(j\)
so that the exponent in \eqref{lie:series} exceeds \(x\).
Only finitely many scales were used, each with its own fixed
length and threshold. Their sum of lengths gives the required
power of \(K\).
\end{proof}

\subsection{Conclusion of the word estimate}\label{sec:flat-end}

\begin{proof}[Proof of Theorem~\ref{growth:slab}]
Return to the sequence in Section~\ref{sec:slab}. With the
length \(l\) from \eqref{eq:doubling} and the set \(B\) from
Proposition~\ref{flat:gate}, all hypotheses of
Proposition~\ref{flat:escape} hold. In particular, a denominator
for the letters is \(D\le N^T\), the length satisfies
\(N^{2l}\ge Z^4\), and \((2V_0)^l\le Z^{o(1)}\).
The set \(K=B^2\) therefore meets the hypotheses of
Proposition~\ref{flat:lie}. Take \(x=18-\ep/4\) there.
For a fixed positive integer \(j\), the power \(B^{2j}\) contains
at least \(Z^{18-\ep/4}\) points separated by \(Z^{-6}\).
Two points in one half-open cell of side \(r=Z^{-6}\)
have distance strictly less than \(r\). Thus
\(\mathcal N(B^{2j})\ge Z^{18-\ep/4}\), contradicting
\eqref{eq:gate-cap} for large \(Z\).
\end{proof}

This completes the real growth argument of
Proposition~\ref{growth:real}. We resume the analysis of the minimal
obstruction. Our next objective is to force growth of nearly full
exponent at a single finite place.

\section{Rectangles and congruence classes}\label{sec:rectangles}

We need to count products in two progressions modulo an arbitrary
integer \(m\), and to count matrices of \(\La\) in one congruence
class of level \(h\). In the matrix count, fixing an entry of
absolute value \(m\) gives a fractional linear congruence in the
two adjacent entries. Its leading coefficient \(h\) may have prime
factors in common with \(m\). We keep this coefficient in the
congruence and track its cost in a fourth moment.

Write \(B_m=\Z/m\Z\), \(e_m(x)=\exp(2\pi\mathrm{i}x/m)\) and
\(\tau(m)=\#\{d>0:d\mid m\}\) for \(m\ge1\). Unless specified
otherwise, variables in congruences are in \(B_m\). We allow
\(m=1\), with a single residue and a single unit.

\subsection{Fourth moments of two finite sums}

Two elementary counts will be useful. First,
\begin{equation}\label{lat:triples}
 \#\{(u,v,w)\in B_m^3:uvw=0\}\le \tau(m)^2m^2 .
\end{equation}
In fact \(m\mid uvw\) allows a factorization \(m=d_1d_2d_3\)
with \(d_1\mid u,\ d_2\mid v,\ d_3\mid w\), by distributing
each prime power among the three factors. There are at most
\(\tau(m)^2\) choices of \(d_1,d_2\), and each choice allows
\((m/d_1)(m/d_2)(m/d_3)=m^2\) triples.
Second, write \(g(a,b)=\gcd(m,a,b)\) using any representatives.
The equations \(ar=br=0\) have precisely \(g(a,b)\) solutions
\(r\), namely the multiples of \(m/g(a,b)\) by B\'ezout's identity.
In particular \(cr=z\), for a positive integer \(c\), has at most
\(\gcd(c,m)\le c\) solutions.

For a set \(\cC\subseteq B_m^2\) define its Fourier sum and its
additive energy by
\[
 \begin{aligned}
 K_{\cC}(a,b)&=\sum_{(x,y)\in\cC}e_m(ax+by),\\
 \mathcal E(\cC)&=\#\{(P_1,P_2,P_3,P_4)\in\cC^4:
                         P_1+P_2=P_3+P_4\}.
 \end{aligned}
\]
Expanding two copies of the sum and two conjugates gives
\begin{equation}\label{lat:fourth}
 \sum_{a,b\in B_m}|K_{\cC}(a,b)|^4=m^2\mathcal E(\cC).
\end{equation}
Indeed \(\sum_{a\in B_m}e_m(ar)\) is \(m\) for \(r=0\) and
zero otherwise by a geometric sum, applied in both coordinates.

\begin{lemma}\label{lat:energy}
For a positive integer \(h\) and \(A,D,k\in B_m\) suppose
\(\Delta=AD+hk\) is a unit. Let
\begin{equation}\label{lat:curve}
 \cC=\{(x,y)\in B_m^2:(hx+A)y+Dx=k\}.
\end{equation}
Each coordinate determines the other on \(\cC\), and
\[
 \mathcal E(\cC)\le 2h^2\tau(m)^2m^2,\qquad
 \sum_{a,b\in B_m}|K_{\cC}(a,b)|^4\le 2h^2\tau(m)^2m^4.
\]
For \(h=1,\ A=D=0,\ k=\kappa\) a unit, this is the fourth
moment of the sums \(\sum_{x\in B_m^\times} e_m(ax+b\kappa x^{-1})\).
\end{lemma}

\begin{proof}
Write \(\lambda(x)=hx+A\) in this proof. Every point satisfies
\(\lambda(x)(hy+D)=\Delta\), so both factors are units. The original
equation is linear in each coordinate with the corresponding
unit coefficient, proving uniqueness. In particular \(|\cC|\le m\).
For any first coordinate \(x\) occurring on \(\cC\), let \(x^*\)
be its second coordinate. Subtracting the fractions
\(x^*=(k-Dx)/\lambda(x)\) gives
\begin{equation}\label{lat:diff}
 (x^*-z^*)\lambda(x)\lambda(z)=(z-x)\Delta .
\end{equation}

For the unit hyperbola \(xy=\kappa\), a quadruple in the energy
has first coordinates \(x,y,z,w\) with
\(x+y=z+w\) and \(x^{-1}+y^{-1}=z^{-1}+w^{-1}\).
Clearing the unit denominators yields
\[
 0=(x+y)(xy-zw)=(x+y)(z-x)(z-y).
\]
The triple \((x+y,z-x,z-y)\) determines \(2z\) by summation.
There are at most two choices of \(z\), after which all the
other coordinates follow. This gives the bound for the hyperbola
by \eqref{lat:triples}, even for even \(m\).

For the general curve let
\(x+y=z+w\) and \(x^*+y^*=z^*+w^*\).
Apply \eqref{lat:diff} to the pairs \((x,z)\) and \((w,y)\).
Since \(x^*-z^*=w^*-y^*\) and \(z-x=y-w\), multiplying by
the complementary factors and cancelling the unit \(\Delta\) gives
\[
 (z-x)\big(\lambda(x)\lambda(z)-\lambda(w)\lambda(y)\big)=0.
\]
Substitution of \(w=x+y-z\) factors the left side as
\[
 h\big(h(x+y)+2A\big)(z-x)(z-y).
\]
Thus
\((u,v,w')=(h(h(x+y)+2A),z-x,z-y)\) is a triple counted
in \eqref{lat:triples}. It determines
\[
 2h^2 z=u+h^2(v+w')-2hA .
\]
There are at most \(2h^2\) choices for \(z\), which then fixes
\(x,y,w\) and their second coordinates. This proves the energy
bound, and \eqref{lat:fourth} proves the moment bound.
\end{proof}

\subsection{Orbits of frequencies}

\begin{lemma}\label{lat:point}
For the curve \eqref{lat:curve} under the hypotheses of
Lemma~\ref{lat:energy}, one has
\[
 |K_{\cC}(a,b)|^4\le 2m^3\tau(m)^3h^3 g(a,b).
\]
In particular the ordinary Kloosterman sum
\(K(a,b)=\sum_{x\in B_m^\times}e_m(ax+b x^{-1})\) satisfies
\(|K(a,b)|^4\le2m^3\tau(m)^3g(a,b)\).
\end{lemma}

\begin{proof}
Consider the units
\[
 \mathcal U_h=\{t\in B_m^\times:t=1+hr
                              \text{ for some }r\in B_m\}.
\]
They number at least \(\varphi(m)/h\). To see this, partition the
least nonnegative representatives of the units by their remainder
modulo \(h\). In a nonempty part, fix \(t_0\). The map
\(t\mapsto tt_0^{-1}\) injects that part into \(\mathcal U_h\),
because the difference of representatives is divisible by \(h\).

For \(t=1+hr\in\mathcal U_h\), the affine map
\[
 (x,y)\longmapsto \big(tx+Ar,\ t^{-1}(y-Dr)\big)
\]
permutes \(\cC\). Indeed \(h(tx+Ar)+A=t(hx+A)\), so substitution
preserves \((hx+A)y+Dx\), and the map is injective.
Changing variables in the Fourier sum gives
\[
 K_{\cC}(a,b)=e_m(aAr-bt^{-1}Dr)\, K_{\cC}(at,bt^{-1}).
\]
For the ordinary Kloosterman sum all units act and the phase is
one. For either sum the absolute value is constant on the image
of \(t\mapsto(at,bt^{-1})\). If \(t,u\) have the same image,
then \(a(t-u)=b(t-u)=0\), the second equality following by
multiplication by \(tu\). Each fiber has size at most \(g(a,b)\).

Finally \(m=\sum_{d\mid m}\varphi(d)\le\tau(m)\varphi(m)\).
The equality counts residues by additive order, and reduction on
units onto each divisor modulus is surjective by the Chinese
remainder theorem. The image therefore has size at least
\(m/(\tau(m)hg(a,b))\). Its contribution alone to the fourth
moment in Lemma~\ref{lat:energy} proves the result.
\end{proof}

\subsection{Counting in rectangles}

Write \(L_m=1+\lfloor\log_2 m\rfloor\) and
\begin{equation}\label{lat:error}
 T_m=\big(2m^3\tau(m)^3\big)^{1/4},\qquad
 E(m)=T_m\big(1+2\tau(m)L_m\big)^2 .
\end{equation}
The quantity \(E(m)\) is \code{rectError} in the Lean development.
We count indices in progressions, so if a residue recurs it is
counted with its multiplicity.

For \(j\in B_m\) let \(I_X(j)=\sum_{x=1}^X e_m(jx)\). Using
representatives \(0\le j<m\), define
\[
 c(0)=w(0)=1,\qquad
 c(j)=\gcd(m,j),\quad w(j)=c(j)\left(\frac1j+\frac1{m-j}\right)
 \quad (j\ne0).
\]
For \(0\le X\le m\) we have
\begin{equation}\label{lat:weight}
 c(j)|I_X(j)|\le m w(j),\qquad
 \sum_{j\in B_m}w(j)\le1+2\tau(m)L_m.
\end{equation}
At \(j=0\) the first inequality uses \(I_X(0)=X\). For \(j\ne0\)
the geometric sum is bounded by
\(1/\sin(\pi j/m)\le m/(2\min(j,m-j))\), using concavity of
sine on \([0,\pi/2]\). To sum \(c(j)/j\), write \(j=d r\) with
\(d=c(j)\mid m\). For each \(d\), the terms \(1/r\) sum to at
most \(L_m\) because \(1\le r<2^{L_m}\) and each range
\(2^i\le r<2^{i+1}\) contributes at most one. The other sum is
equal to this one by \(j\mapsto m-j\).

\begin{lemma}\label{lat:box}
For \(\cC\) as in Lemma~\ref{lat:energy}, any \(u,v\in B_m\)
and integers \(X,Y\ge0\), let \(N_{\cC}\) count pairs of integers
\(1\le x\le X,\ 1\le y\le Y\) with \((u+x,v+y)\in\cC\) modulo \(m\).
Then
\[
 N_{\cC}\le
 \begin{cases}
 XY/m+hE(m), & X,Y\le m,\\
 2XY/m, & \max(X,Y)>m .
 \end{cases}
\]
\end{lemma}

\begin{proof}
If \(X\ge m\), each fixed \(y\) allows at most one residue of
\(x\) by Lemma~\ref{lat:energy}. This gives at most
\((\lfloor X/m\rfloor+1)Y\le2XY/m\) pairs. The same argument
applies when \(Y\ge m\). For the sharper estimate when \(X,Y\le m\),
orthogonality in both coordinates gives
\[
 m^2N_{\cC}=\sum_{a,b\in B_m}
 K_{\cC}(a,b)e_m(-au-bv)I_X(-a)I_Y(-b).
\]
Indeed the two frequency sums test the coordinates of each curve
point against \((u+x,v+y)\). The zero frequency contributes
\(|\cC|XY\le mXY\). For \((a,b)\ne(0,0)\), \(g(a,b)\le c(a)c(b)\),
because \(g(a,b)\) divides \(c(j)\) for either nonzero coordinate \(j\).
By Lemma~\ref{lat:point},
\[
 |K_{\cC}(a,b)|\le T_m h^{3/4} g(a,b)^{1/4}
                 \le T_m h c(a)c(b).
\]
As \(|I_X(-a)|=|I_X(a)|\), the remaining terms in absolute value
sum by \eqref{lat:weight} to at most
\[
 T_m h\,m^2\left(\sum_{a\in B_m} w(a)\right)^2
 \le m^2 hE(m).
\]
Division by \(m^2\) proves the lemma.
\end{proof}

\begin{lemma}\label{lattice:rectangle}
For \(m\ge1,\ u,v\in B_m,\ \alpha,\beta,\kappa\in B_m^\times\)
and nonnegative integers \(X,Y\),
\[
 \#\left\{(x,y)\in\Z^2:
 \begin{array}{l}
   1\le x\le X,\quad 1\le y\le Y,\\
   (u+\alpha x)(v+\beta y)\equiv\kappa\bmod m
 \end{array}\right\}
 \le\frac{2XY}{m}+E(m).
\]
For an absolute constant \(C_0\ge1\) one has
\(E(m)^{20}\le C_0m^{16}\), hence \(E(m)\ll m^{4/5}\).
In particular, for positive integers \(h,R\),
\begin{equation}\label{lat:level}
 m\le R,\quad h^{15}\le R
 \quad\Longrightarrow\quad h^3 E(m)\le(1+C_0)R .
\end{equation}
\end{lemma}

\begin{proof}
Divide the two factors by \(\alpha,\beta\) respectively. This
replaces the offsets by \(\alpha^{-1}u,\beta^{-1}v\) and the
target by the unit \(\kappa/(\alpha\beta)\). Apply
Lemma~\ref{lat:box} with \(h=1,\ A=D=0\) and this target as \(k\).
Arbitrary consecutive intervals of the given lengths are included
by translating the offsets.

For the error, set \(U_m=\max(\tau(m),L_m)\). We first check
for each integer \(r\ge1\) that
\[
 U_m^r\le (r^r)^{2^r}m.
\]
For \(e\ge0\), writing \(j=\lfloor e/r\rfloor\) gives
\(e+1\le r(j+1)\le r2^j\), hence \((e+1)^r\le r^r2^e\).
This handles \(L_m\) by taking \(e=\lfloor\log_2 m\rfloor\).
For a prime power \(\ell^e\) exactly dividing \(m\), the same
bound gives \((e+1)^r\le r^r\ell^e\). For \(\ell\ge2^r\)
we have the stronger \((e+1)^r\le2^{er}\le\ell^e\).
Multiplying and using that at most \(2^r\) primes are smaller than
\(2^r\) gives the result for \(\tau(m)\).

Since \(1+2\tau(m)L_m\le3U_m^2\), \eqref{lat:error} now gives
\[
 E(m)^{20}
 \le 2^5 3^{40}m^{15} U_m^{95}
 \le C_0 m^{16},\qquad C_0=2^5 3^{40}(95^{95})^{2^{95}} .
\]
Under the conditions in \eqref{lat:level} we have
\((h^3 E(m))^{20}\le R^4 C_0 R^{16}\), proving the assertion.
\end{proof}

\subsection{An entry of fixed value}

When the modulus \(m\) and the congruence level \(h\) share
factors, the residue of the opposite entry also matters. We use
it before reducing the determinant equation modulo \(m\).

\begin{lemma}\label{lattice:slice}
Let \(h,R\) be positive integers with \(h^{15}\le R\), and fix
an integer \(c\) with \(0<|c|\le R\). Consider a finite family
of triples \((a,b,d)\in\Z^3\) such that
\[
 ad-bc=1,\qquad |a|,|d|\le |c|,
\]
with \(a,b,d\) each in a fixed residue class modulo \(h\).
If \((a,d)\) determines the member of the family, its cardinality
is at most \((21+C_0)R/h^2\).
\end{lemma}

\begin{proof}
We may assume the family nonempty. Put \(m=|c|\) and
\(X=\lfloor2m/h\rfloor+1\). In the prescribed residue classes write
\[
 a=A+hx,\qquad d=D+hy,\qquad 1\le x,y\le X .
\]
Explicitly, take \(A=((a+m)\bmod h)-m-h\) using the least
nonnegative remainder, and \(x=\lfloor(a+m)/h\rfloor+1\).
The former is constant on the family. Use the same rule for \(D,y\).
The determinant equation becomes
\begin{equation}\label{lat:split}
 AD+hP(x,y)=1+bc,\qquad P(x,y)=(hx+A)y+Dx .
\end{equation}
For a fixed member \((a_0,b_0,d_0)\) write \(k=P(x_0,y_0)\).
Subtract its identity \eqref{lat:split} from the current one.
Since \(b-b_0\) is divisible by \(h\), we get the integer equality
\[
 P(x,y)-k=\frac{b-b_0}{h}\,c .
\]
Thus \(P(x,y)\equiv k\bmod m\), and \(AD+hk\equiv1\bmod m\).
All cancellation of \(h\) took place in \(\Z\).

The map into the pairs \((x,y)\) is injective. By
Lemma~\ref{lat:box} with zero offsets the cardinality is at most
\(2X^2/m+hE(m)\). We have
\[
 h^2X^2\le(2m+h)^2\le8m^2+2h^2\le10Rm ,
\]
since \(m\le R\) and \(h^2\le R\le Rm\). Multiplication by \(h^2\)
and \eqref{lat:level} give the bound \(20R+(1+C_0)R\) for \(h^2\)
times the cardinality.
\end{proof}

\begin{lemma}\label{lattice:class}
There is an absolute constant \(C\ge1\) such that for positive
integers \(h,R\) with \(h^{15}\le R\), and any fixed matrix
\(g_0\) modulo \(h\),
\[
 \#\{g\in\La:\norm{g}\le R,\quad g\equiv g_0\bmod h\}
 \le C R^2/h^3 .
\]
One can take \(C=12(21+C_0)\). In particular the ball of radius
\(R\) in \(\La\) has at most \(C R^2\) elements.
\end{lemma}

\begin{proof}
Choose a largest entry in absolute value for each matrix, using
a fixed order to break ties. Write \(c=g_{ij}\) for this signed
entry and put \(i'=3-i,\ j'=3-j\), indexing rows and columns
by \(1,2\). Let \(\epsilon=-1\) if \(i=j\) and \(1\) otherwise.
For a fixed position and value of \(c\), take
\[
 a=g_{i'j},\qquad b=\epsilon g_{i'j'},\qquad d=\epsilon g_{ij'} .
\]
Then \(ad-bc=\det g=1\), \(|a|,|d|\le |c|\) and \(c\ne0\).
The residues of all three entries are fixed, and \(a,d\)
determine \(b=(ad-1)/c\), hence the matrix.
Lemma~\ref{lattice:slice} applies. There are four positions and,
per position, at most \(\lfloor 2R/h\rfloor+1\le3R/h\)
possible values of \(c\), since its residue is prescribed and
\(h\le R\). Multiplication gives the asserted estimate.
Take \(h=1\) for the full ball.
\end{proof}

\section{Growth at one finite place}\label{sec:fullplace}

Keep the minimal counterexample and the notation of
Section~\ref{sec:geometry}. The integral shells have normalized
sizes \(g_j=b_j/2^{2j}\), and we write
\(M_g(h)=\sum_{i=0}^h2^i g_i\).
At first we allow every denominator supported on \(S\).
The key estimate compares a layer of denominator \(D\) to all
the layers of denominators dividing \(D^2\). We will show that
two different primes in \(S\) force a growth bound incompatible
with the supply of distinct matrices.

\begin{proposition}\label{growth:joint}
The denominator \(t\) is a power of one prime \(p\).
With \(a_n=A(p^n)\) and \(f_n=a_n/p^{2n}\) we have both of the
following assertions.
\begin{enumerate}
\item For each integer \(R\ge0\) there are positive integers \(w,c\)
with \(Rc\le w\) such that
\begin{equation}\label{fp:blocks}
                   2^{jw}\le 2^{jc}M_g(jw)\qquad(j\ge1).
\end{equation}
\item For every pair of nonnegative integers \(B,L\) there are
nonnegative integers \(n,\alpha\) with
\begin{equation}\label{fp:seeds}
              L\le\alpha,\qquad B\alpha\le n,\qquad
                           1\le 2^\alpha f_n .
\end{equation}
\end{enumerate}
\end{proposition}

The block bound \eqref{fp:blocks} follows from
Proposition~\ref{growth:real}, using \(R=1\) when \(R=0\) is requested.
We derive the rest using a finite counting inequality and
Lemma~\ref{lattice:class}. In this section \(\omega(D)\) counts
the distinct prime factors of \(D\), and \(\tau(D)\) counts its
positive divisors.

\subsection{Two coordinates on a finite set}

Let \(X\) be a finite subset of a group. Assign each \(x\in X\)
a location \(\lambda(x)\) and a bin \(\nu(x)\). Define
\[
 \begin{aligned}
  E(X,\lambda)&=\sum_{i\in\lambda(X)}
                  |\{x\in X:\lambda(x)=i\}|^2,\\
  Q_i&=\{y^{-1}x:x,y\in X,\ \lambda(x)=i,\ \nu(x)=\nu(y)\},\\
  P(X,\lambda,\nu)&=\sum_{i\in\lambda(X)}|Q_i|.
 \end{aligned}
\]
In particular \(Q_i\) is a set of distinct quotients. The same
quotient can contribute once at each of several locations.
We have
\begin{equation}\label{fp:cubic}
       |X|^3\le P(X,\lambda,\nu)\, E(X,\lambda)\,|\nu(X)|.
\end{equation}
To prove this, let \(b(x),d(x)\) count the elements sharing,
respectively, the bin and the location of \(x\). For fixed \(x\)
the map \(y\mapsto y^{-1}x\) on its bin is injective, so
\(b(x)\le |Q_{\lambda(x)}|\). Thus
\[
       \sum_{x\in X}\frac{b(x)}{d(x)}\le P(X,\lambda,\nu),
       \quad \sum_{x\in X}d(x)= E(X,\lambda),
       \quad \sum_{x\in X}\frac1{b(x)}=|\nu(X)|.
\]
Repeated Cauchy--Schwarz gives
\[
 \begin{aligned}
    |X|^4 &\le \left(\sum_{x\in X}\sqrt{b(x)}\right)^2
                    \left(\sum_{x\in X}\frac1{\sqrt{b(x)}}\right)^2\\
           &\le \left(\sum_{x\in X}\frac{b(x)}{d(x)}\right)
                 \left(\sum_{x\in X}d(x)\right)
                   |X|\left(\sum_{x\in X}\frac1{b(x)}\right).
 \end{aligned}
\]
This proves \eqref{fp:cubic}, including the empty case.

\subsection{The finite sphere and its stabilizers}

For positive integers \(D,m\) write
\[
  \Omega_D=\{x\La:x\in\SL(\Q),\ D(x)=D\},
       \qquad G_m=\SL(\Z/m\Z).
\]
Multiplication on either side by an integral determinant-one
matrix preserves the exact denominator, since its inverse is
also integral.

\begin{lemma}\label{fp:transport}
The left action of \(\La\) on \(\Omega_D\) induces a transitive
action of \(G_{D^2}\), and
\begin{equation}\label{fp:sphere-volume}
               D^2\le|\Omega_D|\le2^{\omega(D)}D^2 .
\end{equation}
For any \(i,j\in\Omega_D\) at most \(D^4\) elements of \(G_{D^2}\)
send \(i\) to \(j\).
\end{lemma}

\begin{proof}
For \(D(x)=D\), the entries of \(Dx\) are relatively prime as
a family. Indeed any prime dividing them all divides \(D\) by
the determinant, contradicting minimality. Integral row and column
operations of determinant one reduce \(Dx\) to \(\diag(1,D^2)\).
For clarity, take the least positive nonzero entry attainable
in absolute value, move it to the top left by signed interchanges
and make it positive using \(-I\) if necessary. Division with
remainder shows that it divides both neighboring entries, which
can therefore be cleared. In the resulting diagonal matrix it
also divides the other diagonal entry, by adding the second row
to the first and repeating division. These operations preserve
the gcd of all entries, so the pivot equals \(1\).
This proves transitivity of \(\La\) with base point
\(\omega_0=\diag(D^{-1},D)\La\).

Diagonal conjugation shows that the stabilizer of \(\omega_0\)
consists of the matrices with lower left entry divisible by \(D^2\).
The normal kernel of reduction modulo \(D^2\) therefore fixes every
point. Reduction \(\La\to G_m\) is onto for every \(m\).
Indeed the construction in Lemma~\ref{alg:index} lifts any primitive
first column modulo \(m\) to an integral determinant-one matrix.
After its removal the remaining matrix modulo \(m\) is an upper
shear and also lifts. Thus we have the asserted action.

The translates \(L(v)\omega_0\), \(0\le v<D^2\), are distinct.
For the upper bound, \(x\La=y\La\) on this layer is equivalent
to equality of all forward labels \(v_p(x),v_p(y)\), \(p\mid D\).
Indeed \(D(x^{-1}y)\mid D^2\), so checking each of these primes
suffices for integrality. Apply Lemma~\ref{geom:tree} at each
\(p\mid D\) and multiply the bounds. In particular
\(x^{-1}\La\) is equivalently encoded by the tuple
\((\ell_p(x))_{p\mid D}\).

Finally \(|G_m|\le m^3\). There are at most \(m^2\) first columns,
and two matrices with the same first column differ on the right by
an upper shear. For a fixed \(i\), the numbers of elements sending
\(i\) to each \(j\) are equal by transitivity. Each number is thus
\(|G_{D^2}|/|\Omega_D|\le D^6/D^2=D^4\).
\end{proof}

\subsection{An incidence bound at any exact denominator}

We first count how many different locations can contribute a
prescribed quotient. This uses all denominator primes at once.

\begin{lemma}\label{fp:midpoint}
Fix \(D\ge1\) and \(Y\in\SL(\Q)\) with \(D(Y)\mid D^2\).
Among matrices \(x\) with \(D(x)=D(xY^{-1})=D\) the number of
different locations \(x^{-1}\La\) is at most
\[
                         \frac{2^{\omega(D)}D^2}{D(Y)} .
\]
\end{lemma}

\begin{proof}
For each \(p\mid D\) put \(n=v_p(D)\).
By Lemma~\ref{geom:tree}, the conditions on the two denominators
leave at most \(2p^{2n-e_p(Y)}\) possibilities for \(\ell_p(x)\).
Their tuple determines \(x^{-1}\La\), since for two candidates
\(x,y\) the denominator of \(xy^{-1}\) divides \(D^2\).
The factors \(p^{e_p(Y)}\) over these primes multiply to \(D(Y)\).
\end{proof}

\begin{proposition}\label{fp:mixed}
For all positive \(D\) and all \(r\ge0\) with \(D^{30}\le2^r\),
\begin{equation}\label{fp:estimate}
             A(D)g_r^3\ll_q\sum_{d\mid D^2}\frac{A(d)}d .
\end{equation}
\end{proposition}

\begin{proof}
We may assume \(A(D)>0\), so \(\omega(D)\le|S|\). Let
\(V=2^{2r}\) and take the set of distinct products
\[
                 X={\cal A}(D)\,{\cal B}_r .
\]
The exact denominator of \(x=uh\) with \(u\in{\cal A}(D)\),
\(h\in{\cal B}_r\) is \(D\), since \(h,h^{-1}\) are integral.
Also \(2^r/8\le\norm{x}\le16\cdot2^r\) by the product bound,
applied also to \(h=u^{-1}x\). Two representations \(uh=u'h'\)
give \(u'^{-1}u=h'h^{-1}\in\La\) of height at most \(32\).
Once one representation is fixed, this matrix determines the other.
Consequently
\begin{equation}\label{fp:product}
                  A(D)b_r\ll |X|\le A(D)b_r\ll A(D)V .
\end{equation}
The last bound uses Lemma~\ref{lattice:class} at modulus one.

Give \(x\in X\) the location \(\lambda(x)=x^{-1}\La\)
and the real bin \(\nu(x)\) of Lemma~\ref{geom:bucket}.
Thus \(|\nu(X)|\ll V\). A quotient \(Y=y^{-1}x\) of elements
in the same bin belongs to \(\Ga\), has height at most \(4\)
and has denominator dividing \(D^2\). If \(Y\in Q_i\), then
\(i=x^{-1}\La\) for some \(x\) with \(xY^{-1}=y\in X\).
Lemma~\ref{fp:midpoint} bounds the number of these \(i\) for each
fixed \(Y\). Summing by its exact denominator gives
\begin{equation}\label{fp:union}
     P(X,\lambda,\nu)\le
           2^{\omega(D)}D^2\sum_{d\mid D^2}\frac{A(d)}d .
\end{equation}

For a fixed \(u\in{\cal A}(D)\), the condition \(\lambda(uh)=i\)
says \(h i=u^{-1}\La\). By Lemma~\ref{fp:transport}, at most
\(D^4\) residues of \(h\) modulo \(D^2\) are possible.
Since \((D^2)^{15}\le2^r\), Lemma~\ref{lattice:class} at height
\(2^{r+1}\) bounds the size of each class by \(O(V/D^6)\).
Thus each location receives \(O(A(D)V/D^2)\) products.
Multiplying this maximum by the total in \eqref{fp:product} gives
\begin{equation}\label{fp:energy}
               E(X,\lambda)\ll A(D)^2 V^2/D^2 .
\end{equation}
The factors \(D^2\) in \eqref{fp:union} and \eqref{fp:energy}
cancel. By \eqref{fp:cubic},
\[
       (A(D)b_r)^3
       \ll_q A(D)^2 V^3\sum_{d\mid D^2}\frac{A(d)}d .
\]
Divide by \(A(D)^2 V^3\) and use \(g_r=b_r/V\).
\end{proof}

\subsection{Choosing the real shell}

The mass bound \eqref{fp:blocks} implies that for every integer
\(B\ge1\) there are integers \(w,c>0\), \(Bc\le w\), such that
\begin{equation}\label{fp:products}
      \text{for every }j\ge1\text{ there exists }r\ge jw
                       \text{ with }2^{jc}g_r\ge1 .
\end{equation}
To see this, take \(K\ge1\) with \(g_i\le2^K\) for all \(i\)
as in \eqref{fp:product}. Use \eqref{fp:blocks} with
\(R=(B+2)(K+4)\), and let \(w_0,c_0\) be its two parameters.
Set \(c=c_0+K+3\le(K+4)c_0\), \(w=w_0-c\). Thus \(w\ge(B+1)c\).
If \eqref{fp:products} failed at \(j\), then
\[
 \begin{aligned}
  2^{jw_0+j(K+3)}
      &\le 2^{jc} M_g(jw_0+K)\\
      &\le 2^{jc+K}\sum_{i<jw}2^i+
                        \sum_{jw\le i\le jw_0+K}2^i\\
      &< 2^{jw_0+K}+2^{jw_0+K+1},
 \end{aligned}
\]
a contradiction. In particular the same progression of losses
works for every \(j\), though the selected indices \(r\) can vary.

For each fixed positive integer \(m\) we will use
\begin{equation}\label{fp:divisor}
                           \tau(N)^m\ll_m N\qquad (N\ge1).
\end{equation}
For \(p^e\) exactly dividing \(N\), if \(p\ge2^m\) then
\((e+1)^m\le 2^{em}\le p^e\). For the finitely many smaller
primes use \(e+1\le m(\lfloor e/m\rfloor+1)\le m2^{\lfloor e/m\rfloor}\).
Multiplication gives the assertion.

\begin{lemma}\label{fp:choice}
Fix a positive integer \(R\). Uniformly for \(D\ge1\) there exist
nonnegative integers \(r,\alpha\) such that
\[
       D^{30}\le2^r,\qquad 1\le 2^\alpha g_r,\qquad
                  \bigl(2^{3\alpha}\tau(D^2)\bigr)^R\ll_{q,R} D .
\]
\end{lemma}

\begin{proof}
Take \(w,c\) from \eqref{fp:products} with \(B=180R\).
Choose the least positive \(j\) with \(D^{30}\le 2^{jw}\).
Thus \(2^{(j-1)w}\le D^{30}\), including when \(D=1\).
Use \eqref{fp:products} for this \(j\) and set \(\alpha=jc\).
Since \(180Rc\le w\),
\[
       2^{6R(j-1)c}\le D,\qquad 2^{6R\alpha}\le 2^{6Rc}D .
\]
Now
\[
    \bigl(2^{3\alpha}\tau(D^2)\bigr)^{4R}
          =(2^{6R\alpha})^2\tau(D^2)^{4R}
          \ll_{q,R} D^2D^2
\]
by \eqref{fp:divisor}. Taking the fourth root proves the lemma.
\end{proof}

\subsection{Descent of the growth exponent}

For fixed integers \(R\ge1\) and \(k\ge0\), consider a uniform bound
\begin{equation}\label{fp:power}
                   A(D)^R\ll_{q,R,k}D^k\qquad(D\ge1).
\end{equation}
This bound implies the same assertion with \(k\) replaced by
\begin{equation}\label{fp:step}
                        k'=2\max\{k-R,0\}+1 .
\end{equation}
Indeed choose \(r,\alpha\) by Lemma~\ref{fp:choice}, and take
\(d\mid D^2\) maximizing \(A(d)/d\). Equation~\eqref{fp:estimate}
implies
\[
         A(D)\ll_q 2^{3\alpha}\tau(D^2)\frac{A(d)}d .
\]
Raise to the \(R\)-th power and use \eqref{fp:power} at \(d\).
Using \(1\le d\le D^2\) gives
\[
           A(D)^R\ll_{q,R,k}D\,d^{k-R}\le D^{1+2\max\{k-R,0\}}.
\]
For \(2\le k\le 2R-2\) we have \(k'<k\), so any initial
\eqref{fp:power} with \(k\le2R-2\) gives
\begin{equation}\label{fp:collapse}
                         A(D)^R\ll_{q,R,k}D .
\end{equation}

We show that \eqref{fp:collapse} is impossible for \(R\ge16t+1\).
For all sufficiently large integers \(l\), put \(T=t^{16l}\).
Lemma~\ref{alphabet:many} supplies a divisor \(d\mid T\) with
\[
                           2^{2l}\ll_q\tau(T)A(d).
\]
The divisor factor allows for the choice of an exact denominator
among all matrices cleared by \(T\). Equations~\eqref{fp:collapse}
and~\eqref{fp:divisor} give
\[
          2^{2lR}\ll_{q,R,k}\tau(T)^R A(d)^R
            \ll_{q,R,k} T d\le T^2\le 2^{32lt},
\]
using \(t\le 2^t\). This contradicts \(2R\ge32t+2\) as
\(l\) tends to infinity. We have proved that
\begin{equation}\label{fp:excluded}
 \text{No bound of the form }\eqref{fp:power}\text{ holds for }
               R\ge16t+1,\qquad 0\le k\le2R-2 .
\end{equation}

\paragraph{Uniqueness of the prime}
If \(p,p'\in S\) are distinct, put \(u=p^{v_p(D)}\),
\(v=(p')^{v_{p'}(D)}\). Lemma~\ref{geom:fibres} applied separately
at the two primes gives
\[
                  A(D)\ll\min(u^2,v^2)\le uv\le D.
\]
This is \eqref{fp:power} with \(k=R\) for any \(R\ge16t+1\),
contrary to \eqref{fp:excluded}. Since \(t>1\), it is a power
of one fixed prime \(p\). Every nonempty layer has \(D=p^n\),
with \(n=0\) allowed.

\paragraph{Growth at this prime}
Suppose that \eqref{fp:seeds} fails for some \(B,L\), and put
\(M=B+1\). For \(n\ge0\) take \(\alpha=\lfloor n/M\rfloor\).
Then \(B\alpha\le n\), so for \(\alpha\ge L\) we must have
\(2^\alpha f_n<1\). The bound \(f_n\ll1\) from
Lemma~\ref{geom:fibres} covers the other indices. Thus
\[
                         2^{\lfloor n/M\rfloor} f_n\ll_L1 .
\]
Fix an integer \(R\ge\max\{16t+1,2pM+1\}\). Since
\(n\le M(1+\alpha)\) and \(p\le 2^p\),
\[
                     p^{2n}\le 2^{2pM}2^{R\alpha}.
\]
Consequently
\[
              A(p^n)^R=p^{2nR}f_n^R
                 \ll_{L,R} p^{2nR}2^{-R\alpha}
                 \ll_{p,M,L,R}(p^n)^{2R-2}.
\]
The other layers are empty, so this contradicts
\eqref{fp:excluded} at \(k=2R-2\). This proves
Proposition~\ref{growth:joint}. In particular
\(\limsup_{n\to\infty}a_n^{1/n}=p^2\), since
\eqref{fp:seeds} gives arbitrarily large \(n\) with
\(a_n\ge p^{2n}2^{-n/B}\) for every \(B\ge1\), and
\(a_n\ll p^{2n}\).

\section{Mixing at prime powers}\label{sec:mix}

We need an estimate uniform in the exponent of a prime power, even when
the integral matrices lie in a very sparse subset of a shell.  The proof
counts products in residue classes and uses the last kernel in a tower
of finite groups.

For a positive integer \(m\) put
\(G_m=\SL(\Z/m\Z)\) and \(V_m=|G_m|\).
All function norms in this section use counting measure.
Locally write \(S\) for a subset of \(\La=\SL(\Z)\) in the shell
\(2^r\le\norm{x}<2^{r+1}\).  We write \(\bar x\) for reduction
modulo the level in use and put
\[
 T_m z(x)=\sum_{s\in S}z(\bar s^{-1}x),\qquad
 R=2^r,\qquad Z_r=2^{\lfloor r/100\rfloor}.
\]
The sum counts every matrix of \(S\), including matrices having the
same reduction.

\begin{proposition}\label{mom:regular}
For a fixed prime \(p\), every sufficiently large integer \(k_0\)
has the following property.  For \(r\ge k_0\), \(S=S^{-1}\),
\(m=p^e\) with \(e\ge0\), and \(z:G_m\to\C\),
\begin{equation}\label{mom:regular-est}
 V_m\norm{T_m z}_2^2
 \le 2^{k_0} R^4
       \left(\norm{z}_1^2+\frac{V_m}{Z_r}\norm{z}_2^2\right).
\end{equation}
\end{proposition}

\subsection{Counting words modulo a level}

Let \(C\ge1\) be the constant in Lemma~\ref{lattice:class}.
A primitive first column modulo \(m\) has exactly \(m\)
completions to a determinant-one matrix.  Indeed the determinant
is a surjective linear map on the second column, with kernel of
size \(m\).  Thus \(V_m\le m^3\).  In particular for \(m^{15}\le R\),
each residue class of \(S\) contains at most \(4CR^2/m^3\)
matrices.  Grouping the terms at a fixed \(x\) by \(\bar s^{-1}x\)
gives \(V_m |T_m z(x)|\le4CR^2\norm{z}_1\), whence
\begin{equation}\label{mom:small}
 V_m\norm{T_m z}_2^2\le (4C)^2 R^4\norm{z}_1^2
 \qquad(m^{15}\le R).
\end{equation}
Taking \(m=1\) in the count gives \(|S|\le4CR^2\).

For a matrix \(M\) indexed by \(G_m\times G_m\) let
\(\mathcal E(M)=\sum_{x,y}|M(x,y)|^2\).
Write \(L_r=(2r+7)C_{\rm sh}\) for the factor in the one-step
shell estimate of Lemma~\ref{geom:shell}.

\begin{lemma}\label{mom:words}
For every \(k\ge1\) with \(m^{18}\le R^k\),
\[
 \mathcal E(T_m^k)\le 16C(16C L_r)^k R^{4k}.
\]
\end{lemma}
\begin{proof}
Let \(P_k(z)\) count the ordered \(k\)-tuples from \(S\) whose
product in \(\La\) is \(z\).  Put \(P_0=\one_{\{1\}}\).
For \(2^j\le\norm{z}<2^{j+1}\), the recurrence
\(P_{k+1}(z)=\sum_{s\in S}P_k(zs^{-1})\)
and Lemma~\ref{geom:shell} give by induction
\[
 2^j P_k(z)\le (L_r R)^k .
\]
In fact each step multiplies the upper bound on the left by at most
\(L_r R\).  Also \(\norm{z}\le 2^{k(r+2)}\) on the support by the
product bound for the maximum entry.

Set \(B=(L_r R)^k\) and \(J=k(r+2)\).  For a fixed residue \(g\in G_m\)
sum \(P_k\) over all \(z\) reducing to \(g\).  The contribution from
shell \(j\), multiplied by \(m^3\), is at most \(4CB2^j\) if
\(m^{15}\le2^{j+1}\), by Lemma~\ref{lattice:class}.  On the other
shells use that lemma at level one, obtaining \(4CB2^j m^3\).
Since every element of \(\La\) has norm at least one, these shells
are indexed by \(0\le j\le J\).  We have
\[
 \sum_{j=0}^J 2^j\le 2\cdot 2^J,\qquad
 m^3\sum_{2^{j+1}<m^{15}}2^j\le 2m^{18}\le 2\cdot 2^J .
\]
Consequently the number \(P_{k,m}(g)\) of words reducing to \(g\)
satisfies
\[
 m^3 P_{k,m}(g)\le16CB2^J=16C(4L_r)^k R^{2k}.
\]
The kernel of \(T_m^k\) at \((x,y)\) is \(P_{k,m}(xy^{-1})\).
Thus \(\mathcal E(T_m^k)=V_m\sum_g P_{k,m}(g)^2\).
Use \(V_m\le m^3\), the pointwise bound and
\(\sum_g P_{k,m}(g)=|S|^k\le(4C R^2)^k\) to conclude.
\end{proof}

\subsection{A bound on the last congruence kernel}

Let \(m=p^e\) with \(e\ge2\), \(d=m/p\), and
\(N=\ker(G_m\to G_d)\).  The reduction is surjective since integral
matrices lift every residue in \(G_d\).  Call \(z:G_m\to\C\)
\emph{balanced} if \(\sum_{u\in N}z(xu)=0\) for every \(x\in G_m\).
An operator with kernel satisfying
\(M(xg,yg)=M(x,y)\) for every \(x,y,g\in G_m\) commutes with right
translations \(R_g z(x)=z(xg)\).  In particular it preserves balanced
functions.  We use \(M\) also for the operator with this kernel.

\begin{lemma}\label{mom:new}
Every such kernel satisfies
\[
 m\norm{Mz}_2^2\le320\,\mathcal E(M)\norm{z}_2^2
 \quad\text{for all balanced }z .
\]
\end{lemma}
\begin{proof}
Write \(U(v)\) and \(L(v)\) for the upper and lower elementary
shears over \(\Z/m\Z\).  With \(\chi(v)=\exp(2\pi i v/m)\), put
\[
 P_a z(x)=\frac1m\sum_{v\bmod m}\chi(av)z(xU(v)),\qquad
 E_a=\sum_{x\in G_m}\norm{P_a(M(x,\cdot))}_2^2 .
\]
By summing the finite geometric progression for
\(\sum_a\chi(a(v-w))\) one obtains
\(\sum_a\norm{P_a z}_2^2=\norm{z}_2^2\) and
\(\sum_a E_a=\mathcal E(M)\).
Also \(MP_a=P_a M\) and \(P_a z(xU(v))=\chi(-av)P_a z(x)\).
If \(w=P_a z\), then
\[
 \sum_y M(x,y)w(y)=\sum_y P_{-a}(M(x,\cdot))(y)w(y).
\]
This follows by replacing \(y\) by \(yU(v)\) in the pairing and
averaging over \(v\).  Cauchy--Schwarz on each row gives
\(\norm{Mw}_2^2\le E_{-a}\norm{w}_2^2\).

For any unit \(u\), the diagonal matrix \(g=\diag(u,u^{-1})\)
satisfies \(gU(v)g^{-1}=U(u^2v)\).
Changing \(v\) to \(u^2v\) shows
\[
 P_{au^2}(M(xg,\cdot))(yg)=P_a(M(x,\cdot))(y),
 \qquad E_{au^2}=E_a .
\]
For \(ad\ne0\) modulo \(m\), the parameter \(a\) is a unit.
Its orbit under squares has size at least \(m/8\).
Indeed there is a unit of order at least \(m/4\).
For odd \(p\) start with a generator of \((\Z/p\Z)^\times\).
Such a generator exists since the exponent of this abelian group
is attained by multiplying elements of maximal prime-power orders,
and a polynomial of degree less than \(p-1\) of the form \(X^d-1\)
with \(d>0\) cannot vanish on all its elements.
Lift the generator to an integer \(v\) with
\(v^{p-1}\not\equiv1\pmod{p^2}\).
One of two lifts differing by \(p\) works by the binomial theorem.
Successive \(p\)-th powers of \(v^{p-1}\) increase the valuation of
the difference from one by exactly one, so the order modulo \(p^e\)
is \((p-1)p^{e-1}\).
For \(p=2\), the identity
\(v_2(5^{2^i}-1)=i+2\) follows by factoring a difference of squares,
giving order \(2^{e-2}\).
The even powers with exponents below the order give the asserted
orbit bound.  Hence \(m E_{-a}\le8\mathcal E(M)\) whenever \(ad\ne0\).

For a function \(w\) with \(P_a w=0\) for \(ad=0\), sum the row bound
over all projections to get
\[
 m\norm{Mw}_2^2\le8\mathcal E(M)\norm{w}_2^2 .
\]
For \(w=(1-R_{U(dv)})z\) the required vanishing follows from the
translation rule for \(P_a\).  Also \(\norm{w}_2^2\le4\norm{z}_2^2\).
Commuting the translations with \(M\) therefore gives
\[
 m\norm{(1-R_h)Mz}_2^2\le32\mathcal E(M)\norm{z}_2^2
\]
for \(h=U(dv)\), and for every conjugate of \(h\) by translating \(z\).

In \(\Z/m\Z\) we have \(d^2=0\), so the determinant condition gives
every element of \(N\) the form
\(I+d\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)\).
For \(W=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
this matrix factors as
\[
 U(d(b+a))\,
 \bigl(WU(d(a-c))W^{-1}\bigr)\,
 \bigl(L(1)U(-da)L(1)^{-1}\bigr).
\]
One can check the identity by retaining the terms linear in \(d\).
Using \(1-R_{gh}=(1-R_g)+R_g(1-R_h)\) twice and
\(\norm{v+w}_2^2\le2(\norm{v}_2^2+\norm{w}_2^2)\)
gives the preceding difference bound with \(320\) for every \(h\in N\).
Finally \(Mz\) is balanced when \(z\) is, so \(Mz\) equals the average
over \(h\in N\) of \((1-R_h)Mz\).  Convexity of the squared norm
proves the lemma.
\end{proof}

\subsection{Choosing the length and summing the levels}

\begin{proof}[Proof of Proposition~\ref{mom:regular}]
Take \(r\) sufficiently large that
\[
 p^{15}\le R,\qquad 320\cdot16 C\le Z_r,\qquad 16C L_r\le Z_r .
\]
This is possible since \(L_r\) grows linearly in \(r\).
At any level \(m=p^e\) with \(m^{15}>R\) we then have \(e\ge2\).
Choose the least \(k\) with \(R^k\ge m^{18}\).  It satisfies
\(k\ge1\) and \(R^k\le m^{33}\).
The kernel of \(T_m^k\) is invariant under simultaneous right
translations, so Lemmas~\ref{mom:words} and~\ref{mom:new} give
\[
 m\norm{T_m^k z}_2^2
 \le320\cdot16 C(16C L_r)^k R^{4k}\norm{z}_2^2
 \quad (z\text{ balanced}).
\]

By symmetry of \(S\), \(T_m\) is self-adjoint.
With \(u_j=\norm{T_m^j z}_2^2\), Cauchy--Schwarz gives
\(u_{j+1}^2\le u_j u_{j+2}\).  Thus \(u_0 u_1^k\le u_k u_0^k\),
by monotonicity of successive ratios when \(u_1>0\), and directly
when \(u_1=0\).  In the former case the same inequalities force
all \(u_j>0\) successively.  Moreover
\[
 320\cdot16 C(16C L_r)^k Z_r^k
 \le Z_r^{1+2k}\le m
\]
since \(33(1+2k)\lfloor r/100\rfloor\le rk\).
Combining these bounds and taking a \(k\)-th root gives
\begin{equation}\label{mom:balanced}
 \norm{T_m z}_2^2\le (R^4/Z_r)\norm{z}_2^2
 \quad (z\text{ balanced}).
\end{equation}

We now prove by induction on \(e\) the bound
\[
 V_m\norm{T_m z}_2^2\le
 (4C)^2 R^4\norm{z}_1^2+(R^4/Z_r)V_m\norm{z}_2^2 .
\]
For \(m^{15}\le R\), including \(m=1\), use \eqref{mom:small}.
Otherwise let \(\pi:G_m\to G_d\) denote reduction, put \(b=|N|\),
and let \(z_0\) be the average of \(z\) on each fiber.
Write \(z=z_1+z_0\circ\pi\), where \(z_1\) is balanced.
Then \(b\norm{z_0}_1\le\norm{z}_1\) and
\[
 \begin{aligned}
 \norm{z}_2^2&=\norm{z_1}_2^2+b\norm{z_0}_2^2,\\
 \norm{T_m z}_2^2&=\norm{T_m z_1}_2^2+b\norm{T_d z_0}_2^2 .
 \end{aligned}
\]
Indeed balanced functions are orthogonal to pullbacks, and convolution
commutes with pullback and preserves the balanced subspace.
Multiply the second identity by \(V_m=bV_d\) and use
\eqref{mom:balanced} and the induction hypothesis.
The first term in the inductive bound contributes at most
\((4C)^2 R^4(b\norm{z_0}_1)^2\).
The two terms with coefficient \(R^4/Z_r\) combine exactly by the first
identity.  Thus the error coefficient is independent of the number of
levels.  Choosing \(k_0\) beyond the three initial thresholds and with
\(2^{k_0}\ge(4C)^2\) gives \eqref{mom:regular-est}.
\end{proof}

\section{Two midpoint inequalities}\label{sec:moments}

Keep \(q=s/t\), \(H=\Ga_q\cap\La\) and the prime \(p\mid t\)
from Proposition~\ref{growth:joint}.  We use the sets
\[
 \mathcal A_n=\mathcal A(p^n)
   =\{x\in\Ga_q:D(x)=p^n,\ \norm{x}\le4\},
 \qquad
 \mathcal B_j=\{h\in H:2^j\le\norm{h}<2^{j+1}\}.
\]
Thus \(a_n=|\mathcal A_n|\), \(b_j=|\mathcal B_j|\),
\(f_n=a_n/p^{2n}\) and \(g_j=b_j/2^{2j}\).
For \(z=f,g\) define \(M_z(h)=\sum_{j=0}^h 2^j z_j\).
In particular the weight on the finite side is also dyadic.

\begin{proposition}\label{mom:bounds}
For some integer \(K\ge 20\), both sequences take values in
\([0,2^K]\) and we have
\begin{align}
 2^{2n}g_r^3 f_n^2
 &\le 2^{6K}\bigl(f_n+2^{-\lfloor r/100\rfloor}\bigr) M_f(2n+K)
 &&(n,r\ge K),\label{mom:finite}\\
 2^{2n}f_r^3 g_n^2
 &\le 2^{6K}g_n M_g(2n+K)
 &&(n\ge K,\ r\ge Kn).\label{mom:real}
\end{align}
\end{proposition}

We prove these inequalities for sets of distinct products.  On each
set one coordinate specifies which pairs we compare and the other
specifies where we count the resulting quotients.  We will interchange
the real and finite coordinates, keeping track of the inversions.

\subsection{A cubic counting inequality}

For a finite set \(X\) with locations \(\lambda\) and bins \(\nu\),
recall the notation of \eqref{fp:cubic}.  The quantity \(E(X,\lambda)\)
is the sum of the squares of the sizes of the location fibers, and
\(P(X,\lambda,\nu)=\sum_i|Q_i|\) counts the distinct quotients
\(y^{-1}x\) with \(\nu(y)=\nu(x)\) separately at each
location \(i=\lambda(x)\).

For positive volumes \(U,V\) and nonnegative \(A,B,\epsilon,W\),
suppose we have the four bounds
\begin{equation}\label{mom:four}
 \begin{aligned}
 UVAB&\le 2^K|X|, &|\nu(X)|&\le 2^K V,\\
 E(X,\lambda)&\le 2^K UV^2 A(A+\epsilon),&
 P(X,\lambda,\nu)&\le 2^K U^2 W .
 \end{aligned}
\end{equation}
Cubing the first and applying \eqref{fp:cubic} gives
\begin{equation}\label{mom:amplify}
 B^3 A^2\le 2^{6K}(A+\epsilon)W
\end{equation}
after cancellation of \(U^3 V^3 A\) when \(A>0\).
For \(A=0\) the conclusion holds directly.

\subsection{The second moment on a finite sphere}

For \(D=p^n\), recall the transitive action of \(G_{D^2}\) on
\(\Omega_D=\{x\La:x\in\SL(\Q),\ D(x)=D\}\) from
Lemma~\ref{fp:transport}.  Here \eqref{fp:sphere-volume} gives
\(D^2\le|\Omega_D|\le2D^2\).
On this layer \(x\La\) and the forward label \(v_p(x)\)
determine each other by Lemma~\ref{geom:tree}.  Indeed
\(D(y^{-1}x)\mid p^{2n}\), so integrality at \(p\) suffices
for integrality over \(\Z\).

Apply Proposition~\ref{mom:regular} with \(S=\mathcal B_r=S^{-1}\)
at level \(D^2\).  Fix \(\omega_0\in\Omega_D\).  For \(F:\Omega_D\to\C\) pull back to
\(g\mapsto F(g\omega_0)\).  All fibers of the orbit map have the
same positive size \(b=V_{D^2}/|\Omega_D|\).
Pullback multiplies the one-norm and the squared two-norm by \(b\)
and sends the action sum
\(T F(\omega)=\sum_{h\in\mathcal B_r}F(h^{-1}\omega)\)
to convolution by \(S\).  Divide \eqref{mom:regular-est} by \(b^2\)
to obtain for \(r\ge k_0\)
\begin{equation}\label{mom:sphere}
 |\Omega_D|\norm{T F}_2^2\le 2^{k_0}2^{4r}
 \left(\norm{F}_1^2+
  |\Omega_D|\,2^{-\lfloor r/100\rfloor}\norm{F}_2^2\right).
\end{equation}

For \(D(x)=D\) use \(\lambda_p(x)=x^{-1}\La\), which encodes
exactly the label \(\ell_p(x)\).
Let \(F(\omega)\) count \(x\in\mathcal A_n\) with
\(\lambda_p(x)=\omega\), and put
\[
 J_0=\#\{h\in\La:\norm{h}\le32\}.
\]
Within a nonempty fiber fix \(z\).  The elements \(xz^{-1}\)
are distinct integral matrices of norm at most \(32\).
Consequently
\[
 F\le J_0,\qquad \norm{F}_1=a_n,\qquad
 \norm{F}_2^2\le J_0 a_n,\qquad a_n\le2J_0 p^{2n}.
\]
The location of \(xh\) is \(h^{-1}\lambda_p(x)\).
The number of distinct products at \(\omega\) in
\(X=\mathcal A_n\mathcal B_r\) is at most
\(\sum_{h\in\mathcal B_r} F(h\omega)=T F(\omega)\) by symmetry.
Together with \eqref{fp:sphere-volume} and \eqref{mom:sphere}
this yields
\begin{equation}\label{mom:tree-energy}
 E(X,\lambda_p)
 \le 2^{k_0} J_0\,p^{2n}2^{4r}
 f_n\bigl(f_n+2^{-\lfloor r/100\rfloor}\bigr).
\end{equation}

\subsection{A determinant count in short intervals}

The reverse order of multiplication requires a second moment for the
real coordinate.  Here the assumption \(r\ge20n\) will allow us to
absorb a rectangle error with no dependence on the prime power.

\begin{lemma}\label{mom:box}
Let \(D=p^r\ge4\), let \(L\) be a positive integer with
\(D^9\le L^{10}\), and fix an integer \(\Delta\) with
\(|\Delta|=D^2\).
Consider any finite set of integer quadruples \((a,b,c,d)\) with
\[
 ad-bc=\Delta,\qquad D/8\le |c|\le4D .
\]
Suppose the \(d\)-coordinates have diameter at most \(L\) and,
for each fixed \(c\), the \(a\)-coordinates have diameter at most \(L\).
The set has size at most \(C_{\rm box}L^2\), where with \(C_0\) from
Lemma~\ref{lattice:rectangle} we may take
\[
 C_{\rm sl}=225+4^{16}C_0,\qquad C_{\rm box}=192 C_{\rm sl}.
\]
\end{lemma}
\begin{proof}
Write \(|c|=p^\ell m\) with \(p\nmid m\).
Since \(|c|\le4D\le D^2\), we have \(\ell\le2r\).
Thus \(p^\ell\) divides \(\Delta\) and hence \(ad\).
Cover the set by choices \(i+j=\ell\), \(h=p^i,\ k=p^j\)
such that \(h\mid a,\ k\mid d\).  This also covers \(a=0\) or \(d=0\).

Fix \(i,j,c\) and put \(z=hk\), so \(|c|=zm\).
The \(a\)- and \(d\)-coordinates lie in progressions of steps \(h,k\)
and lengths at most
\[
 X=\lfloor 2L/h\rfloor+1,\qquad Y=\lfloor 2L/k\rfloor+1.
\]
For example, center each interval of radius \(L\) at a coordinate in
this class and retain the multiples of its step.  Both steps and
\(\Delta\) are units modulo \(m\).  The relation
\(ad\equiv\Delta\pmod m\) and the uniqueness of \(b\) given \(a,c,d\)
allow us to bound the number \(N\) in the class by
Lemma~\ref{lattice:rectangle}.  Thus
\[
 N\le 2XY/m+E(m),\qquad E(m)^{20}\le C_0 m^{16}.
\]
This also holds for \(m=1\) by direct counting.
Since \(1\le z\le4D\le4L^2\) and \(h+k\le2z\),
\[
 XYz\le(2L+h)(2L+k)\le4L^2+5Lz\le14L^2\sqrt z .
\]
The error satisfies \(D E(m)\le(1+4^{16}C_0)L^2\), as follows by
raising to power \(20\), using \(m\le4D\) and \(D^{36}\le L^{40}\).
Since \(D\le8zm\), we obtain
\[
 DN\le16XYz+D E(m)\le C_{\rm sl} L^2\sqrt z .
\]
There are at most \(12D/z\) possible nonzero values of \(c\) divisible
by \(z\) in \([-4D,4D]\).  Summing over \(c\) thus costs at most
\(12C_{\rm sl} L^2 p^{-i/2}p^{-j/2}\) for a fixed \(i,j\).
Finally \(\sum_{i\ge0}p^{-i/2}\le4\).  Summing over both indices
proves the bound.
\end{proof}

\subsection{The second moment for real buckets}

Write \(\theta_n(y)\) for the triple of labels of Lemma~\ref{geom:bucket}.
This bucket records the maximizing row, a radial interval and an angular
interval.  The slope is the ratio of the other entry in a maximizing
column to the selected entry, with consistent choices in case of ties.
Equal buckets imply that the slopes differ by at most \(2^{-2n}\).

\begin{lemma}\label{mom:angular}
Let \(r\ge20n,\ D=p^r\ge4,\ J=2^{2n}\) and
\(2^n\le\norm{x}<2^{n+1}\) for \(x\in\SL(\Q)\).
For any fixed bucket, the number of \(u\in\SL(\Q)\) with
\[
 Du\in M_2(\Z),\qquad \norm{u}\le4,\qquad
 \theta_n(ux)\text{ equal to that bucket}
\]
is at most \(C_{\rm ang}D^2/J\), where
\(C_{\rm ang}=72\cdot520^2 C_{\rm box}\).
\end{lemma}
\begin{proof}
Choose the pivot \((i,j)\) used for the slope of \(ux\), and choose
\(k\) maximizing the absolute value in row \(i\) of \(u\).
Let \(i',k'\) denote the other row and column, respectively.  Write
\[
 a=u_{i'k},\quad b=u_{i'k'},\quad c=u_{ik},\quad d=u_{ik'},
 \qquad ad-bc=\sigma,\quad \sigma\in\{-1,1\}.
\]
The sign depends only on \(i,k\).  As \(|d|\le|c|\),
we have \(1\le8|c|\).  If \(P=(ux)_{ij}\) and \(\tau\) is the slope
of \(ux\), then
\[
 P=c x_{kj}+d x_{k'j},\qquad
 (a-c\tau)P=\sigma x_{k'j}.
\]
We have \(|P|=\norm{ux}\ge 2^n/8\) by applying the product bound
to \(u^{-1}(ux)\).  Hence \(|x_{k'j}|\le16|P|\).

Partition further by \((i,j,k,\lfloor Jd\rfloor)\), giving at most
\(8(8J+1)\le72J\) classes.  Within a class \(|d-\tilde d|\le1/J\).
When \(c=\tilde c\), the difference of the two expressions for \(P\)
is \((d-\tilde d)x_{k'j}\).  It follows that
\[
 \left|(a-c\tau)-(\tilde a-c\tilde\tau)\right|
 =\frac{|x_{k'j}|^2\,|d-\tilde d|}{|P\tilde P|}
 \le 256|d-\tilde d|.
\]
Using \(|c|\le4\) and the slope bound gives
\(|a-\tilde a|\le260/J\) at each fixed \(c\).
The interval for \(a\) can therefore depend on \(c\).

Take \(L=260(\lfloor D/J\rfloor+1)\).
We have \(J^{10}\le D\), so \(260D\le JL\le520D\) and
\(D^{10}\le J^{10}L^{10}\le D L^{10}\).
Apply Lemma~\ref{mom:box} to the integer coordinates
\((Da,Db,Dc,Dd)\), of determinant \(\sigma D^2\), in each class.
They determine \(u\) uniquely there.
The total is at most \(72J C_{\rm box} L^2\le C_{\rm ang}D^2/J\).
\end{proof}

Now take \(Y=\mathcal B_n\mathcal A_r\) and
\(\lambda_\infty(y)=\theta_n(y^{-1})\).
For a fixed \(h\in\mathcal B_n\), the inverse of \(hv\) for
\(v\in\mathcal A_r\) is \(v^{-1}h^{-1}\).  Lemma~\ref{mom:angular}
applies with \(u=v^{-1}\) and \(x=h^{-1}\).
Each location in \(Y\) thus has at most
\(b_n C_{\rm ang}p^{2r}/2^{2n}\) elements.
Since \(|Y|\le b_n a_r\le2J_0 b_n p^{2r}\), we obtain
\begin{equation}\label{mom:angular-energy}
 E(Y,\lambda_\infty)\le C_{\rm en}\,2^{2n}p^{4r}g_n^2,
 \qquad C_{\rm en}=2J_0 C_{\rm ang}
 \quad (r\ge20n,\ p^r\ge4).
\end{equation}

\subsection{Counting the locations of a quotient}

\begin{proof}[Proof of Proposition~\ref{mom:bounds}]
Fix \(k_0\) as in Proposition~\ref{mom:regular}.
Choose an integer \(j_0\ge0\) with \(C_{\rm en}\le2^{j_0}\) and put
\[
 K=k_0+(J_0+38)+20+j_0 .
\]
We have \(f_n\le2J_0\) by the finite sphere bound.
In a shell \(\mathcal B_n\), at most \(2^{20}2^{2n}\) real buckets
occur by Lemma~\ref{geom:bucket}, since there are two choices of
row, at most \(257\) radial labels and at most \(512\cdot2^{2n}+1\)
angular labels.  Within each, fixing \(z\) and
sending \(x\) to \(z^{-1}x\) gives distinct integral matrices of norm
at most \(4\).  Hence \(g_n\le2^{20}J_0\), proving the claimed uniform
bounds.

In either order of multiplication a product of a matrix of norm at
most \(4\) and an integral matrix has at most \(J_0\) representations
of this type.  In fact, if \(uh=u'h'\) with \(h,h'\in\La\), then
\(u^{-1}u'=h(h')^{-1}\) is integral of norm at most \(32\), and for
fixed \(u,h\) it determines \(u',h'\).  For \(hu=h'u'\) use
\(u'u^{-1}=(h')^{-1}h\).  Multiplication on either side by an integral
matrix in \(\La\) leaves \(D(u)\) unchanged.  Also if \(h\) is in shell
\(j\), either product has norm between \(2^j/8\) and \(16\cdot 2^j\).
This is exactly the range for Lemma~\ref{geom:bucket}.

For \eqref{mom:finite}, use \(X=\mathcal A_n\mathcal B_r\),
\(\lambda=\lambda_p\), \(\nu=\theta_r\).  In \eqref{mom:four} take
\[
 U=p^{2n},\quad V=2^{2r},\quad
 A=f_n,\quad B=g_r,\quad
 \epsilon=2^{-\lfloor r/100\rfloor},\quad W=2^{-2n}M_f(2n+K).
\]
The first three bounds follow from the multiplicity bound,
the bucket count and \eqref{mom:tree-energy}, respectively.
If \(z=y^{-1}x\) occurs in \(Q_i\), equal real buckets give
\(\norm{z}\le4\).  Its denominator divides \(p^{2n}\), so
\(z\in\mathcal A_j\) for some \(j\le2n\).
For this fixed \(z\), the elements \(x\) and \(xz^{-1}=y\) both have
denominator \(p^n\).  By the midpoint bound in Lemma~\ref{geom:tree}
there are at most \(2p^{2n-j}\) possible inverse vertices of \(x\).
Count pairs \((i,z)\) by \(z\) first to obtain
\[
 P(X,\lambda,\nu)\le
 \sum_{j=0}^{2n}2p^{2n-j} a_j
 \le 2p^{4n}\sum_{j=0}^{2n}2^{j-2n}f_j
 \le 2U^2 W .
\]
The middle inequality uses \(p^{j-2n}\le2^{j-2n}\).
Thus \eqref{mom:amplify} yields \eqref{mom:finite}.

For \eqref{mom:real}, use \(Y=\mathcal B_n\mathcal A_r\),
\(\lambda=\lambda_\infty\), and the forward vertex
\(\nu(y)=y\La\).  This time take
\[
 U=2^{2n},\quad V=p^{2r},\quad
 A=g_n,\quad B=f_r,\quad
 \epsilon=0,\quad W=2^{-2n}M_g(2n+K).
\]
The multiplicity bound, \eqref{fp:sphere-volume} and
\eqref{mom:angular-energy} give the first three bounds of
\eqref{mom:four}, since \(r\ge Kn\) and \(n\ge K\).
Equal forward vertices imply \(z=y^{-1}x\in H\).
The norm of \(z\) is at most \(2(16\cdot 2^n)^2=2^{2n+9}\),
so \(z\in\mathcal B_j\) for some \(j\le2n+9\).
Again \(x,xz^{-1}\) both lie in the prescribed range of norms.
Lemma~\ref{geom:bucket} gives at most
\(2^{29}2^{\max\{2n-j,0\}}\) possible buckets of \(x^{-1}\).
Indeed for each row the slopes have diameter at most \(512/\norm{z}\)
by that proof.  The number of angular records is at most
\(2+256\cdot 2^{2n}\cdot512/\norm{z}\), to be multiplied by
\(2\cdot257\) for the row and radial records.
Consequently
\[
 P(Y,\lambda,\nu)
 \le\sum_{j=0}^{2n+9} b_j 2^{29}2^{\max\{2n-j,0\}}
 \le 2^{38}2^{4n}\sum_{j=0}^{2n+9}2^{j-2n}g_j
 \le 2^{38}U^2 W .
\]
Here \(2^9\) absorbs the possible excess of \(j\) over \(2n\).
Apply \eqref{mom:amplify} to conclude \eqref{mom:real}.
\end{proof}

\section{Iteration at integer scales}\label{sec:scales}

Fix the prime \(p\mid t\) supplied by Proposition~\ref{growth:joint}.  Write
\(f_n=a_n/p^{2n}\) for the normalized count at denominator \(p^n\)
and \(g_n=b_n/2^{2n}\) for the normalized count in the integral shell
of index \(n\).  For either sequence \(z\) put
\[
 M_z(h)=\sum_{i=0}^{h}2^i z_i,\qquad
 \mathsf F(n,\alpha)\ \Longleftrightarrow\ 2^\alpha f_n\ge1,\qquad
 \mathsf G(n,\alpha)\ \Longleftrightarrow\ 2^\alpha g_n\ge1.
\]
All indices and losses are nonnegative integers.  Increasing the loss
preserves either predicate.  We will need the following two inputs from
Proposition~\ref{growth:joint}.
\begin{enumerate}
\item For every \(B,L\) there exist \(n,\alpha\) with
\(\mathsf F(n,\alpha)\), \(\alpha\ge L\) and \(n\ge B\alpha\).
\item For every \(R\) there exist positive \(w_0,c_0\) with
\(Rc_0\le w_0\) such that
\(2^{jw_0}\le 2^{jc_0}M_g(jw_0)\) for every \(j\ge1\).
\end{enumerate}
The two midpoint estimates allow us to turn these inputs into quantitative
lower bounds at arbitrarily large prescribed scales.  Their ranges differ.
In particular, the real midpoint estimate requires the auxiliary index
to dominate the current index, which can be much larger than the loss.

\subsection{Selecting a single layer}

\begin{lemma}\label{sc:nearby}
Suppose \(0\le z_i\le2^k\) for all \(i\) and
\(2^h\le 2^b M_z(h+k)\).  Put \(c=b+k+3\).
Some \(m\le h+k\) satisfies \(h\le m+c\) and \(2^c z_m\ge1\).
\end{lemma}
\begin{proof}
Otherwise the terms with \(i+c\ge h\) in \(2^c M_z(h+k)\)
sum to at most \(\sum_{i=0}^{h+k}2^i<2^{h+k+1}\).
The terms with \(i+c<h\) sum to at most
\(2^k\sum_{i+c<h}2^{i+c}\le2^{h+k}\).
This contradicts \(2^c M_z(h+k)\ge2^{h+k+3}\).
\end{proof}

Fix a common positive integer \(K\) as in \eqref{mom:finite}
and \eqref{mom:real}, with \(f_i,g_i\le2^K\) for all \(i\).  Set
\[
 k=6K,\qquad A=100+2k+7 .
\]
\begin{lemma}\label{sc:steps}
Let \(n\ge A\) and \(\alpha,\delta\ge1\).
In each of the following cases there is an \(m\) satisfying
\begin{equation}\label{sc:index}
 2n-A(\alpha+\delta)\le m\le2n+A .
\end{equation}
\begin{enumerate}
\item If \(\mathsf F(n,\alpha)\), \(\mathsf G(r,\delta)\)
and \(r\ge A\alpha\), then \(\mathsf F(m,\alpha+A\delta)\).
\item If \(\mathsf G(n,\alpha)\), \(\alpha\le n\),
\(\mathsf F(r,\delta)\) and \(r\ge An\),
then \(\mathsf G(m,\alpha+A\delta)\).
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case \(2^{-\lfloor r/100\rfloor}\le 2^{-\alpha}\le f_n\).
Apply \eqref{mom:finite}, cancel one positive factor \(f_n\),
and use monotonicity of \(M_f\) to get
\[
 2^{2n}\le2^{\alpha+3\delta+k+1}M_f(2n+k).
\]
Lemma~\ref{sc:nearby} gives a loss at most
\(\alpha+3\delta+2k+4\le\alpha+A\delta\).
In the second case \eqref{mom:real} applies since \(r\ge Kn\).
Cancelling \(g_n>0\) gives
\[
 2^{2n}\le2^{\alpha+3\delta+6K}M_g(2n+K).
\]
Apply Lemma~\ref{sc:nearby} with \(K\) in place of \(k\).
The loss is at most \(\alpha+3\delta+7K+3\le\alpha+A\delta\).
Both applications give \eqref{sc:index}.
\end{proof}

If \(4A\alpha\le n\) and \(1000A\delta\le\alpha\), then in either
case of Lemma~\ref{sc:steps}, with \(\beta=\alpha+A\delta\), we have
\begin{equation}\label{sc:hop}
 \frac32 n\le m\le3n,\qquad
 \alpha\le\beta\le\frac{1001}{1000}\alpha,\qquad
 4A\beta\le m,\qquad \frac{\beta^{100}}m\le\frac{\alpha^{100}}n .
\end{equation}
Indeed \(A(\alpha+\delta)\le 2A\alpha\le n/2\) and
\((1001/1000)^{100}\le\sum_{i\ge0}10^{-i}<3/2\)
by the binomial theorem.

\subsection{Reaching a prescribed index from either side}

Use \eqref{fp:products}, obtained from the second growth input.
For every integer \(R\ge1\) there exist positive \(w,c\) with \(Rc\le w\)
such that for each \(j\ge1\) there is \(r\ge jw\)
with \(\mathsf G(r,jc)\).
In particular the first growth input holds also with \(\mathsf G\)
in place of \(\mathsf F\), by taking \(R=\max\{B,1\}\) and \(j=L+1\).

\begin{lemma}\label{sc:cross}
There are positive integer constants \(C_f,C_g\) such that for
every integer \(v\ge1\) one has both
\begin{align*}
 &\exists r\ge v,\ \delta\ge1
    \quad \mathsf F(r,\delta),\qquad \delta^{100}\le C_f v,\\
 &\exists r\ge v,\ \delta\ge1
    \quad \mathsf G(r,\delta),\qquad \delta^{100}\le C_g v .
\end{align*}
\end{lemma}
\begin{proof}
Fix \(w,c\) from \eqref{fp:products} with \(R=2000A^2\).
Whenever \(\alpha\ge w\), take \(j=\lfloor A\alpha/w\rfloor+1\).
Then \(A\alpha\le jw\le2A\alpha\), so \eqref{fp:products}
supplies \(\mathsf G(r,\delta)\) with \(r\ge A\alpha\)
and \(1000A\delta=1000Ajc\le\alpha\).
Start with \(\mathsf F(n_0,\alpha_0)\) where
\(\alpha_0\ge w\) and \(4A\alpha_0\le n_0\).
Apply the first part of Lemma~\ref{sc:steps} repeatedly using this
choice of \(r,\delta\).  By \eqref{sc:hop} we retain
\(\alpha\ge w\), \(4A\alpha\le n\) and
\(\alpha^{100}\le\alpha_0^{100}n\).
The first index at least \(v\) is at most \((3+n_0)v\), including
the case \(v\le n_0\).  This proves the first assertion with
\(C_f=(3+n_0)\alpha_0^{100}\).

For the real shells put
\[
 N_*=(4A\cdot1000A)^{100} C_f A .
\]
Choose \(\mathsf G(n_1,\alpha_1)\) with \(\alpha_1\ge N_*+1\)
and \(4A\alpha_1\le n_1\), using \eqref{fp:products}.  Put
\(M=(1000A)^{100} C_f A+\alpha_1^{100}\).
Maintain
\[
 \mathsf G(n,\alpha),\qquad n\ge N_*,\qquad
 1\le\alpha,\qquad 4A\alpha\le n,\qquad \alpha^{100}\le Mn .
\]
By the first assertion at \(v=An\) there is \(\mathsf F(r,\delta)\)
with \(r\ge An\), \(1\le\delta\) and \(\delta^{100}\le C_f An\).
We may increase the current loss to
\(\alpha'=\max\{\alpha,1000A\delta\}\).
Indeed
\[
 (4A\cdot1000A\delta)^{100}\le N_*n\le n^2\le n^{100},
 \qquad (1000A\delta)^{100}\le Mn .
\]
Thus \(\alpha'\) still satisfies all the displayed bounds and
the second part of Lemma~\ref{sc:steps} applies with \(\alpha'\).
By \eqref{sc:hop} the bounds persist at \(m,\beta=\alpha'+A\delta\),
with \(3n/2\le m\le3n\).
At the first index at least \(v\) we can therefore take
\(C_g=(3+n_1)M\).
\end{proof}

\subsection{Controlling the accumulated loss}

\begin{theorem}\label{sc:density}
For the fixed \(p\) from Proposition~\ref{growth:joint}, for every sufficiently
large integer \(u\) there is an integer \(n\ge2^{u^{100}}\) such that
\[
 a_n=\#\{x\in\Ga_q:D(x)=p^n,\ \norm{x}\le4\}
       \ \ge\ p^{2n}2^{-u^{102}}.
\]
\end{theorem}
\begin{proof}
At an index \(n\) with \(\mathsf F(n,\alpha)\), suppose
\[
 \alpha\ge L_*=(1000A)^{100}C_g A,\qquad 4A\alpha\le n .
\]
Use the second part of Lemma~\ref{sc:cross} at \(v=A\alpha\).
The resulting \(\mathsf G(r,\delta)\) has \(r\ge A\alpha\) and
\((1000A\delta)^{100}\le L_*\alpha\le\alpha^2\le\alpha^{100}\).
The first part of Lemma~\ref{sc:steps} produces
\(\mathsf F(m,\beta)\) satisfying \eqref{sc:hop} and
\begin{equation}\label{sc:increment}
 (\beta-\alpha)^{100}=(A\delta)^{100}\le A^{100} C_g A\alpha .
\end{equation}
This time the estimate controls the increment of the loss.

Fix an initial \(\mathsf F(n_0,\alpha_0)\) satisfying the two
requirements above.  The first growth input provides one.
Iterate to obtain \(n_i,\alpha_i\).  Define
\[
 U_i=\max\bigl(\{\alpha_0\}\cup
       \{\alpha_{j+1}-\alpha_j:0\le j<i\}\bigr),
 \qquad C_*=A^{100} C_g A+\alpha_0^{100}.
\]
By monotonicity of the losses and \eqref{sc:increment},
\(U_i^{100}\le C_*\alpha_i\).
Summing the increments gives \(\alpha_i\le(i+1)U_i\),
hence \(\alpha_i^{99}\le C_*(i+1)^{100}\).
Each two successive steps at least double the index by \eqref{sc:hop},
so \(n_{2j}\ge2^j\).
For \(u\ge C_*3^{100}+1\), put \(j=u^{100}\).  Then
\[
 \alpha_{2j}^{99}
 \le C_*3^{100}u^{10000}
 \le u^{10001}\le(u^{102})^{99}.
\]
Taking \(n=n_{2j}\) in \(\mathsf F(n,\alpha_{2j})\) proves the claim.
\end{proof}

\section{A return with a small numerator}\label{sec:return}

Keep the least counterexample \(q=s/t>0\) and the prime \(p\mid t\)
from Theorem~\ref{sc:density}. Recall that
\[
 a_n=\#\{g\in\Ga_q:D(g)=p^n,\ \norm{g}\le4\},
 \qquad \norm{g}=\max_{i,j}|g_{ij}|.
\]
We will take a quotient of two of these matrices. Its first column
must retain a large power of \(p\) in the denominator after cancellation.
For this we need a small \emph{nonzero} determinant of the two original
first columns. Equal directions require some care because many matrices
can have the same first column.

\begin{lemma}\label{ret:column}
Let \(G\le\SL(\Q)\) have the property that every \(y\in G\) with
\(y_{21}=0\) is \(U(z)\) for some \(z\in\Z\).
Let \(D_0=p^n\) and suppose that \(0<B<D_0\) is an integer.
If a finite set \(\mathcal A\subset G\) satisfies
\[
 D_0g\in M_2(\Z),\quad \norm{g}\le4\quad(g\in\mathcal A),
 \qquad B|\mathcal A|>5000D_0^2,
\]
there is a \(y\in G\) with
\begin{equation}\label{ret:primitive}
 ye_1=\frac1d\binom{A}{c},\qquad
 d>0,\quad p^n\mid d,\quad \gcd(A,c)=1,\quad 0<|c|\le B
\end{equation}
for integers \(A,c,d\).
\end{lemma}

\begin{proof}
Set \(K=\lfloor 16D_0^2/B\rfloor+1\), so that
\(16D_0^2\le KB\le17D_0^2\). For \(g\in\mathcal A\) choose the
row \(i\in\{1,2\}\) maximizing \(|g_{i1}|\), taking \(i=1\)
in case of equality. Since \(1=|\det g|\le8|g_{i1}|\), the ratios
\[
 \alpha(g)=g_{3-i,1}/g_{i1},\qquad \beta(g)=g_{i2}/g_{i1}
\]
satisfy \(|\alpha(g)|\le1\) and \(|\beta(g)|\le32\).
Label \(g\) by \((i,\lfloor K\alpha(g)\rfloor,\lfloor\beta(g)\rfloor)\).
There are at most \(2(2K+1)\cdot65\) labels, and
\[
 130(2K+1)B\le(260\cdot17+130)D_0^2< B|\mathcal A|.
\]
Choose distinct \(g,h\) with the same label and put \(y=g^{-1}h\).
If \(y_{21}=0\), then \(h=gU(z)\) with \(z\in\Z\). This adds \(z\)
to \(\beta(g)\), so equality of the last labels forces \(z=0\),
a contradiction. On the common chart the determinant gives
\[
 0<|y_{21}|=|\det(ge_1,he_1)|
   =|g_{i1}h_{i1}|\,|\alpha(h)-\alpha(g)|\le16/K .
\]
The adjugate formula shows that \(D_0^2y\) is integral. Write its
first column as \((A_0,k)^{\mathsf T}\). We have
\(0<|k|\le16D_0^2/K\le B<D_0\). Now
\[
 d_0=\gcd(A_0,k)\mid\det(D_0^2 y)=D_0^4,\qquad
 1\le d_0\le |k|<p^n.
\]
Thus \(d_0\) is a power of \(p\) dividing \(p^n\).
Taking \(A=A_0/d_0,\ c=k/d_0,\ d=D_0^2/d_0\) proves
\eqref{ret:primitive}.
\end{proof}

For \(n\ge1\) define
\begin{equation}\label{ret:scale}
 T=T(n)=\max\{j\in\Z_{\ge0}:2^{j^{100}}\le n\},\qquad
 B_{\rm num}(n)=2^{T^{103}}.
\end{equation}
The distinction between the scale supplied by the count and \(T(n)\)
allows the next section to use a bound depending only on \(n\).

\begin{corollary}\label{ret:return}
For arbitrarily large \(n\) there is \(y\in\Ga_q\) satisfying
\eqref{ret:primitive} with \(B=B_{\rm num}(n)\).
\end{corollary}

\begin{proof}
By Theorem~\ref{sc:density}, for every sufficiently large integer \(u\)
we can take \(n\ge2^{u^{100}}\) with
\(a_n\ge p^{2n}2^{-u^{102}}\). Then \(T\ge u\). For \(u\ge660\),
\[
 5000\cdot2^{u^{102}}<2^{u^{102}+13}\le B_{\rm num}(n),\qquad
 T^{103}\le 2^{103T}<2^{T^{100}}\le n.
\]
In particular \(B_{\rm num}(n)a_n>5000p^{2n}\) and
\(B_{\rm num}(n)<2^n\le p^n\). Corollary~\ref{alg:rigidity}
supplies the triangular condition in Lemma~\ref{ret:column}.
Apply it to the set counted by \(a_n\), which is finite since
\(p^n g\) is integral and bounded. This gives the required column.
\end{proof}

Only this column will be used. In particular, \(A\) is unrestricted
and there is no requirement that \(d\) clear the second column of \(y\).

\section{From shifted primes to a fractional translation}\label{sec:smooth}

For a column as in \eqref{ret:primitive} the lower left entry of
\(y^{-1}U(k)L(s)\) is \((As-c-ksc)/d\). We will choose \(k\)
so that the numerator \(v=As-c-ksc\) admits a useful congruence
modulo \(v^2\). The square comes from conjugating \(U(1)\) by
this matrix. The special form of the congruence will give a product
of five shears.

\begin{proposition}\label{sm:congruences}
Fix \(s\in\Z\setminus\{0\}\) and a prime \(p\nmid s\). For all
sufficiently large \(n\), uniformly for \(A,c\in\Z\) with
\(\gcd(A,c)=1\) and \(0<|c|\le B_{\rm num}(n)\), there exist integers
\(k,v,R,j,E\) such that
\begin{equation}\label{sm:goal}
 \begin{gathered}
 v=As-c-ksc>0,\qquad j,E\ge1,\qquad j+E\le2n,\\
 v^2\mid 1-p^j R,\qquad R\mid p^E-1.
 \end{gathered}
\end{equation}
\end{proposition}

We prove the proposition in stages. First we choose a set of primes
whose distinct products all divide \(p^E-1\) for one \(E\le n\).
We then select \(v\) from an arithmetic progression, avoiding all
but a fixed part of the exceptional conductors of character sums
over those primes. Finally, character orthogonality gives a subset
with the required product modulo \(v^2\).

\subsection{Primes with a common exponent}

The only deep number-theoretic input in this construction is the
following form of the shifted-prime result of OpenAI
\cite[Theorem~1.2]{OAI}, as formalized by Yao Xu \cite{Xu}.

\begin{theorem}[Smooth shifted primes]\label{sm:supply}
For each real \(0<\delta<1/4\) and every real \(\sigma>0\), all
sufficiently large real \(w\) satisfy
\[
 w^{1-\sigma}\le
 \#\left\{\ell\in\N:
 \begin{array}{l}
 \lfloor 2w\rfloor<\ell\le\lfloor 5w\rfloor,\quad \ell\text{ prime},\\
 r\le w^\delta\text{ for every prime }r\mid\ell-1
 \end{array}\right\}.
\]
\end{theorem}

The accompanying Lean project compiles the proof of this statement
along with the group argument. Its adaptation of Xu's release
v1.0.0 ends in \code{XU078.lean}, where
\code{Erdos821.Final.supply} assembles the result. The source map
in \code{provenance/} records Xu's modules and the contributions
from OpenAI and PrimeNumberTheoremAnd. In \code{IVCore.lean},
\code{PaperIV.supply\_statement} checks by definitional equality
that the statement used here is the one proved there, and
\code{PaperIV.prime\_supply} applies that proof.

Take \(T=T(n)\) as in \eqref{ret:scale}. We can and do require
\(T\ge\max\{6605^2,p,s^2\}\) and \(T\) sufficiently large for
Theorem~\ref{sm:supply} with
\[
 w=T^{330}/5,\qquad \delta=1/5,\qquad \sigma=1/660 .
\]
Indeed \(T(n)\to\infty\) with \(n\). Put \(x=T^{330}\) and
\(z=T^{98}\). Since \(w^{1/5}\le T^{66}\le z\) and
\(w^{1/660}\le\sqrt T\), the lower bound gives
\[
 w^{1-1/660}\ge \frac{\sqrt T}{5}\,T^{329}\ge1321T^{329}.
\]
Deleting \(p\) if it occurs, we obtain a set \(\cP\) of primes
with
\begin{equation}\label{sm:primes}
 N=|\cP|\ge1320T^{329},\qquad
 \ell\le x,\quad \ell\ne p,\quad
 (r\text{ prime},\ r\mid\ell-1)\ \Longrightarrow\ r\le z
 \quad(\ell\in\cP).
\end{equation}

Set \(E=\prod_{b=2}^{z}b^{\lfloor\log_b x\rfloor}\), including
composite bases. For each prime power \(r^\nu\mid\ell-1\)
with \(\ell\in\cP\), the factor with base \(r\) is divisible by
\(r^\nu\). Hence \(\ell-1\mid E\). Fermat's theorem and pairwise
coprimality give
\begin{equation}\label{sm:common}
 \prod_{\ell\in S'}\ell\mid p^E-1\qquad(S'\subseteq\cP).
\end{equation}
The exponent fits because \(T\le2^T\) and \(T\ge660\), giving
\[
 1\le E\le x^{z+1}\le 2^{330T(T^{98}+1)}
 \le 2^{660T^{99}}\le2^{T^{100}}\le n.
\]

\subsection{The progression of numerators}

Write
\[
 h=\gcd(As-c,sc),\qquad a=(As-c)/h,\qquad b=sc/h .
\]
We have \(h>0\) and \(h\mid s^2\). In fact \(h\) divides both
\(As^2=s(As-c)+sc\) and \(cs^2\), and \(\gcd(A,c)=1\).
In particular \(h\le T\) and \(p\nmid h\).
Put
\[
 M=|b|\,(T^{52})!,\qquad
 X=2^{T^{104}},\qquad J=2^{T^{104}-4T^{103}} .
\]
Choose \(1\le y_0\le M\) with \(y_0\equiv a\bmod |b|\) and
\(\gcd(y_0,M)=1\). Since \(\gcd(a,b)=1\), we can use the Chinese
remainder theorem to impose residue \(1\) at the primes of \(M\)
absent from \(b\). Set
\begin{equation}\label{sm:grid}
 y_i=y_0+iM,\qquad v_i=hy_i \qquad (0\le i<J).
\end{equation}
Every \(v_i\) has the form \(As-c-ksc\) for an integer \(k\),
since \(b\mid a-y_i\). Also
\[
 (T^{52})!\le (T^{52})^{T^{52}}\le 2^{52T^{53}}\le2^{T^{103}},
 \qquad hM=|s|\,|c|\,(T^{52})!\le 2^{4T^{103}},
\]
where \(|s|\le T\) and \(|c|\le2^{T^{103}}\).
Thus \(0<v_i\le (i+1)hM\le X\).
All \(y_i\) are coprime to \(M\). As \(p\le T\), we have
\(p\nmid v_i\). More generally, with \(m=h^2\),
\begin{equation}\label{sm:small}
 m\mid v_i^2,\qquad
 1\le f\le T^{52},\ f\mid v_i^2\ \Longrightarrow\ f\mid m .
\end{equation}
Indeed such an \(f\) divides \(M\), so it is coprime to \(y_i^2\).
This construction works even when \(As-c=0\).

\subsection{Character correlations on an interval}

We use Dirichlet characters extended by zero on nonunits. A
character modulo \(Q\) factors through \(f\mid Q\) if its restriction
to the units is pulled back from the units modulo \(f\).
Reduction on units is surjective by the same lifting argument as
above. To see that there is a least such divisor, decompose the
units into their prime-power factors. At each prime take the least
exponent through which the local character factors, allowing
exponent zero for a trivial character. The product of these prime
powers is its conductor. Thus a character factors through a divisor
exactly when the conductor divides it, and lifting to any larger
multiple preserves the conductor. The inducing character at the
conductor is primitive.

\begin{lemma}\label{sm:pv}
Let \(\chi\) be a nonprincipal character modulo \(Q\), with
\(Q\le2^L\) for an integer \(L\ge0\). For every integer \(Z\ge0\),
\[
 \left|\sum_{a=1}^{Z}\chi(a)\right|\le8L\sqrt Q.
\]
\end{lemma}

\begin{proof}
First let \(\psi\) be the primitive character inducing \(\chi\)
and let \(f\) be its conductor. It is nonprincipal. Write
\(e_f(u)=\exp(2\pi\mathrm{i}u/f)\) and put
\[
 \widehat\psi(j)=\sum_{a\bmod f}\psi(a)e_f(-ja),\qquad
 \tau=\sum_{a\bmod f}\psi(a)e_f(a).
\]
For \(\gcd(j,f)=1\), changing variables gives
\(\widehat\psi(j)=\overline{\psi(-j)}\tau\).
For \(\gcd(j,f)>1\), multiplication by any unit congruent to \(1\)
modulo \(f/\gcd(j,f)\) preserves the additive phase. Some such
unit has nontrivial character value by primitivity, so
\(\widehat\psi(j)=0\). This proves the same formula at every
frequency and in particular \(\widehat\psi(0)=0\).
By additive orthogonality,
\[
 f=f\psi(1)=\sum_{j\bmod f}\widehat\psi(j)e_f(j)
   =\tau\sum_{j\bmod f}\overline{\psi(-j)}e_f(j)=|\tau|^2.
\]
Thus \(|\widehat\psi(j)|\le\sqrt f\). For \(1\le j<f\), a geometric
sum and the chord bound for sine on \([0,\pi/2]\) give
\[
 \left|\sum_{a=1}^Z e_f(ja)\right|
 \le\frac{1}{\sin(\pi j/f)}
 \le \frac{f}{2\min(j,f-j)}
 \le f\left(\frac1j+\frac1{f-j}\right).
\]
Each interval \(2^u\le j<2^{u+1}\) contributes at most one to
the sum of \(1/j\), so \(\sum_{j=1}^{f-1}1/j\le L\).
Summing the inversion formula over \(a\) now yields
\[
 f\left|\sum_{a=1}^Z\psi(a)\right|
 \le\sqrt f\sum_{j=1}^{f-1}\left|\sum_{a=1}^Z e_f(ja)\right|
 \le 2Lf\sqrt f .
\]

To pass from \(\psi\) to \(\chi\), omit the multiples of every
prime dividing \(Q/f\). If \(S(Z)\) is the sum with some primes
already omitted, excluding a new prime \(r\) replaces it by
\(S(Z)-\psi(r)S(\lfloor Z/r\rfloor)\). Thus the uniform bound
is multiplied by at most \(2^{\omega(Q/f)}\), where \(\omega\)
counts distinct prime factors. For every positive integer \(b\)
we have \(2^{\omega(b)}\le4\sqrt b\), since only \(2,3\) are
primes below \(4\) and the product of the other distinct prime
factors divides \(b\). Applying this with \(b=Q/f\) proves the lemma.
\end{proof}

For \(0\le i<T^{104}\) let \(r=i+1\) and set
\[
 D_i=T^{220r},\qquad Z_i=x^r,\qquad V_i=D_iT^{106}.
\]
If \(\psi_f,\psi_g\) are primitive of distinct conductors
\(f,g\le D_i\), the character \(\psi_f\overline{\psi_g}\) modulo
\(fg\) is nonprincipal. Equality of the two lifted characters would
give equality of their conductors. On nonunits modulo \(fg\) at
least one factor vanishes, so their pointwise product with the
second factor conjugated gives the lifted quotient on all integers.
As \(fg\le D_i^2\le 2^{440Tr}\) and
\(8\cdot440Tr\le T^{106}\) for \(T\ge3520,\ r\le T^{104}\),
Lemma~\ref{sm:pv} gives
\begin{equation}\label{sm:pair}
 \left|\sum_{a=1}^{Z_i}\psi_f(a)\overline{\psi_g(a)}\right|
 \le V_i.
\end{equation}

\subsection{Counting exceptional conductors}

Call \(f\) exceptional if some primitive \(\psi_f\) of conductor \(f\)
satisfies \(\big|\sum_{\ell\in\cP}\psi_f(\ell)\big|\ge N/2\).
For \(0\le i<T^{104}\) let \(\mathcal D_i\) be the exceptional
conductors satisfying
\[
 T^{52}< f\le X^2,\qquad T^{220i}<f\le T^{220(i+1)} .
\]
We count conductors, choosing just one witnessing character per
conductor. This ensures that \eqref{sm:pair} applies to each pair
of distinct rows in the following estimate.

\begin{lemma}\label{sm:moment}
For every \(0\le i<T^{104}\) one has
\[
 |\mathcal D_i|\le L_i,\qquad L_i=2T^{106i+2}.
\]
\end{lemma}

\begin{proof}
Let \(r=i+1,\ Z=Z_i,\ V=V_i,\ K=330T\), so \(x\le2^K\).
For \(1\le a\le Z\) let \(c_r(a)\) count ordered \(r\)-tuples
in \(\cP^r\) with product \(a\), allowing repetition. Then
\[
 \sum_{a=1}^Z c_r(a)=N^r,\qquad
 c_r(a)\le K^r r!,\qquad
 \sum_{a=1}^Z c_r(a)^2\le K^r r! N^r.
\]
For the middle inequality, at most \(Kr\) distinct primes of
\(\cP\) can divide \(a\le 2^{Kr}\). Each possible last prime
determines the product of the first \(r-1\) terms, giving the
bound by induction from the empty tuple. The last inequality
follows by multiplying the first by the bound on one coefficient.

Let \(C=|\mathcal D_i|\), and assume \(C>0\). For each chosen row,
\[
 F_f=\sum_{a=1}^Z c_r(a)\psi_f(a)
     =\left(\sum_{\ell\in\cP}\psi_f(\ell)\right)^r,
 \qquad |F_f|\ge(N/2)^r .
\]
Choose \(\eta_f\) of modulus one with \(\eta_f F_f=|F_f|\).
By Cauchy--Schwarz and then expansion of the square,
\[
 \begin{aligned}
 C^2(N/2)^{2r}
 &\le \left(\sum_{f\in\mathcal D_i}|F_f|\right)^2\\
 &\le\left(\sum_{a=1}^Z c_r(a)^2\right)
     \sum_{a=1}^Z\left|\sum_{f\in\mathcal D_i}\eta_f\psi_f(a)\right|^2\\
 &\le K^r r! N^r\, C(Z+CV).
 \end{aligned}
\]
The diagonal sums are at most \(Z\) and the others are bounded by
\eqref{sm:pair}. Dividing gives
\[
 C N^r\le (Z+CV)(4K)^r r! .
\]
Now \(4Kx=1320T^{331}\le T^2 N\) by \eqref{sm:primes},
and \(r!\le r^{r-1}\le T^{104i}\). Thus, with \(A_i=T^{106i+2}\),
\[
 Z(4K)^r r!\le T^{2r+104i} N^r=A_iN^r,\qquad
 2A_i V=2T^{326i+328}\le T^{330i+330}=Z .
\]
Consequently \(C\le A_i+C A_i V/Z\le A_i+C/2\), as required.
\end{proof}

\subsection{Choosing one numerator for all conductors}

\begin{lemma}\label{sm:avoid}
There is an index \(j_0<J\), \(j_0\ge0\), such that for
\(v=v_{j_0}\) every exceptional conductor dividing \(v^2\)
divides \(m=h^2\).
\end{lemma}

\begin{proof}
By \eqref{sm:small} we need only exclude exceptional divisors
\(f>T^{52}\) of some \(v_j^2\). These are all in the indicated
ranges since \(v_j^2\le X^2=4^{T^{104}}\le (T^{220})^{T^{104}}\).
Put
\[
 W_0=T^{26},\qquad W_i=T^{110i}\quad(i\ge1).
\]
For \(f\in\mathcal D_i\) we have \(f>W_i^2\). If
\(f\mid v_j^2\) and \(f\mid v_{j'}^2\) with \(j<j'\),
then \(\gcd(y_j,y_{j'})\mid j'-j\), since this gcd divides
\((j'-j)M\) and is coprime to \(M\). Hence
\[
 f\mid\gcd(v_j,v_{j'})^2\mid \big(h(j'-j)\big)^2,\qquad
 h(j'-j)>W_i .
\]
Thus the integers \(\lfloor hj/W_i\rfloor\) are distinct among
the indices meeting this \(f\). Each conductor excludes at most
\(1+\lfloor hJ/W_i\rfloor\) indices. The total number excluded
is therefore at most
\begin{equation}\label{sm:union}
 \sum_{0\le i<T^{104}}|\mathcal D_i|
   +\sum_{0\le i<T^{104}} L_i\frac{hJ}{W_i}.
\end{equation}

For the first sum it is important to restrict to nonempty
\(\mathcal D_i\). Then \(T^{110i}\le X\), so
\[
 \big(T^{106i+120}\big)^{55}
  =(T^{110i})^{53}T^{6600}
  \le 2^{53T^{104}+6600T}
  \le 2^{55(T^{104}-4T^{103})}=J^{55}.
\]
The last inequality follows from
\((2T-220)T^{103}\ge6600T\) for \(T\ge660\).
In particular \(4T^{104}L_i=8T^{106i+106}\le T^{106i+120}\le J\)
whenever the range is nonempty. Lemma~\ref{sm:moment} gives
a total of at most \(J/4\) for the first sum.

For the second sum, \(8\cdot2^iL_i T=16\cdot 2^i T^{106i+3}
\le W_i\). For \(i=0\) this follows from \(16T^3\le T^{26}\).
For \(i\ge1\), use \(16\cdot 2^i\le T^i\) and \(107i+3\le110i\).
Since \(h\le T\), the second sum is at most
\(\sum_{i\ge0}J/(8\cdot2^i)=J/4\).
Together these estimates leave at least \(J/2>0\) indices.
\end{proof}

Fix \(v\) as in Lemma~\ref{sm:avoid}, put \(Q=v^2\), and let
\[
 S=\{\ell\in\cP:\ell\nmid v\},\qquad b_0=|\cP\setminus S|,
 \qquad N'=|S| .
\]
The product of the deleted primes divides \(v\), so
\(2^{b_0}\le v\le2^{T^{104}}\). Thus \(b_0\le T^{104}\).
Using \eqref{sm:primes} gives \(7b_0\le N\) and \(N'>48T^{104}\).
If a character \(\chi\bmod Q\) does not factor through \(m\),
its primitive inducing character \(\psi_f\) has \(f\mid Q\)
and \(f\nmid m\). By the choice of \(v\), \(f\) is not exceptional.
On \(S\) the two characters agree, since every element is a unit
modulo \(Q\). It follows that
\begin{equation}\label{sm:cut}
 \sum_{\ell\in S}\Re\chi(\ell)
 \le\left|\sum_{\ell\in\cP}\psi_f(\ell)\right|+b_0
 \le\frac N2+b_0\le\frac34 N'.
\end{equation}
Also \(m=h^2\le T^2\) and \(Q\le X^2\), so
\begin{equation}\label{sm:large}
 2^m Q\le2^{3T^{104}}\le \exp(3T^{104})<\exp(N'/16).
\end{equation}

\subsection{The subset product}

Characters factoring through \(m\) may have large sums on \(S\).
Their combined contribution can be bounded from below by counting
subset products modulo \(m\).

\begin{lemma}\label{sm:binary}
Let \(m\ge1\), and take \(l\) labelled units modulo \(m\),
allowing equal residues. At least \(2^{l+1-m}\) subsets of the
labels have product \(1\bmod m\).
\end{lemma}

\begin{proof}
After \(k\) labels let \(b_k(x)\) be the multiplicity of a product
\(x\), and let \(A_k\) be the set of residues with positive
multiplicity. We claim
\[
 b_k(x)\ge2^{k+1-|A_k|}\qquad (x\in A_k).
\]
For \(k=0\) the empty subset gives \(A_0=\{1\}\).
Appending a unit \(u\) gives
\[
 b_{k+1}(x)=b_k(x)+b_k(u^{-1}x),\qquad A_{k+1}=A_k\cup uA_k .
\]
If the set grows, \(|A_{k+1}|\ge |A_k|+1\) and one positive
summand suffices. If it stays the same, multiplication by \(u\)
permutes the finite set \(A_k\), so both summands are positive
for every \(x\in A_{k+1}\). This proves the claim by induction.
Now \(1\in A_l\) and \(|A_l|\le m\).
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{sm:congruences}]
Take \(j=\varphi(m)\). Since \(p\nmid v\) and \(m\mid Q\),
we have \(p^j\equiv1\bmod m\), including \(m=1\) with
\(\varphi(1)=1\). Further,
\[
 1\le j\le m\le T^2\le 2^{T^{100}}\le n.
\]
For each character modulo \(Q\) put
\[
 W(\chi)=\chi(p^j)\prod_{\ell\in S}(1+\chi(\ell)).
\]
Expanding the product, and summing characters of the unit group,
gives
\begin{equation}\label{sm:total}
 \sum_{\chi\bmod Q} W(\chi)=
 \varphi(Q)\,\#\left\{S'\subseteq S:
       p^j\prod_{\ell\in S'}\ell\equiv1\bmod Q\right\}.
\end{equation}
Here the character sum on a unit is the group order at the identity
and zero elsewhere, as follows by summing the geometric series
on each cyclic factor of the finite abelian group.

The characters factoring through \(m\) are precisely the distinct
lifts of the characters modulo \(m\). Since \(p\) and the primes
in \(S\) are units modulo \(Q\), the sum of their weights is the
same expression at modulus \(m\). By \(p^j\equiv1\bmod m\) and
Lemma~\ref{sm:binary} it is a positive real number at least
\(\varphi(m)2^{N'+1-m}\).
For each remaining character use
\[
 |1+z|\le2\exp((\Re z-1)/4)\qquad (|z|\le1),
\]
which follows by squaring and applying \(1+u\le\exp(u)\) to
\(u=(\Re z-1)/2\). From \eqref{sm:cut},
\[
 |W(\chi)|\le
 2^{N'}\exp\left(\frac{\sum_{\ell\in S}\Re\chi(\ell)-N'}4\right)
 \le 2^{N'}\exp(-N'/16).
\]
There are at most \(\varphi(Q)\le Q\) such characters. By
\eqref{sm:large} their total absolute contribution is strictly
less than \(2^{N'-m}\), so the sum in \eqref{sm:total} cannot
vanish. For a subset counted there put
\(R=\prod_{\ell\in S'}\ell\), allowing \(R=1\) for the empty
subset. Then \(v^2\mid1-p^jR\) and \eqref{sm:common} gives
\(R\mid p^E-1\). Both \(j\) and \(E\) are at most \(n\).
The progression \eqref{sm:grid} supplies the requisite integer
\(k\). All thresholds used above depend only on \(s,p\), giving
the asserted uniformity.
\end{proof}

\subsection{Realizing the congruences in the group}

\begin{lemma}\label{sm:word}
Fix \(s,p\) as in Proposition~\ref{sm:congruences}. Suppose
\(G\le\SL(\Q)\) contains \(U(1),L(s)\) and a matrix \(y\)
as in \eqref{ret:primitive} with \(B=B_{\rm num}(n)\), for an \(n\) above
the threshold in that proposition. Then \(U(\xi)\in G\) for some
\(\xi\in\Q\setminus\Z\).
\end{lemma}

\begin{proof}
Take the integers from \eqref{sm:goal}. Direct multiplication gives
\[
 g=y^{-1}U(k)L(s)\in G,\qquad
 \gamma=g_{21}=\frac{As-c-ksc}{d}=\frac vd\ne0 .
\]
Put \(P=p^j,\ F=p^E\), and take \(b\in\Z\) with \(Rb=F-1\).
Then \(p\nmid b\), so \(\xi=-b/P\) is nonintegral.
Also \(PF\mid d^2\) by \(p^n\mid d\) and \(j+E\le2n\). Consequently
\[
 \theta=\frac{1-PR}{PF}
  =\left(\frac{1-PR}{v^2}\right)\left(\frac{d^2}{PF}\right)\gamma^2
  \in\Z\gamma^2 .
\]
Thus all five factors on the left of
\eqref{sm:five} below belong to the auxiliary group
\(\Ga_{\gamma^2}\).
\begin{equation}\label{sm:five}
 L(P\theta)U(-F)L(b\theta)U(1)L(-PF\theta)=U(\xi).
\end{equation}
Indeed the upper right entry is
\(1-F-Fb\theta=-Rb-b(1-PR)/P=-b/P\).
The diagonal entries are
\(1+\theta(-PF\xi-Fb)\) and \(1+\theta(P\xi+b)\), both equal
to one. Since the determinant is one and \(\xi\ne0\), the lower
left entry vanishes.

For the transfer in Lemma~\ref{alg:square} put
\(\lambda=g_{11}/\gamma\).
Then
\[
 gU(1)g^{-1}=
 \begin{pmatrix}1-g_{11}\gamma&g_{11}^2\\
                 -\gamma^2&1+g_{11}\gamma\end{pmatrix}
 =U(\lambda)L(-\gamma^2)U(-\lambda).
\]
Conjugation by \(U(\lambda)\) fixes every upper translation,
and sends \(L(\gamma^2)\) to the inverse of the displayed element
of \(G\). Thus it sends \(\Ga_{\gamma^2}\) into \(G\) and fixes
the right hand side of \eqref{sm:five}. This proves \(U(\xi)\in G\)
without requiring \(U(\lambda)\in G\).
\end{proof}

\begin{corollary}\label{sm:conclusion}
There is no rational parameter satisfying \eqref{alg:bad}.
\end{corollary}

\begin{proof}
If such parameters exist, choose one \(q=s/t\) with the least
number of distinct prime divisors of \(t\). Thus \(0<q<1/1024\),
\(t>1\), and \(\Ga_q\) contains no nonintegral upper translation.
For the prime \(p\mid t\) in Theorem~\ref{sc:density} we have
\(p\nmid s\). Fix the threshold of Proposition~\ref{sm:congruences}
for this pair. Corollary~\ref{ret:return} now supplies a column
above the threshold. Since \(L(s)=L(q)^t\in\Ga_q\),
Lemma~\ref{sm:word} applied to \(G=\Ga_q\) contradicts
\(\neg\mathsf F(q)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollaries~\ref{alg:failure} and~\ref{sm:conclusion} rule out
failure of finite index anywhere in the interval. For \(t>1\)
apply Proposition~\ref{alg:criterion}, and for \(t=1\) apply
Lemma~\ref{alg:integral}. Together with Lemma~\ref{alg:index}
this gives, for every reduced \(q=s/t\) with \(0<|q|<4\) and \(t>0\),
\[
 \Ga_q=\Ga_1(s,R_t),\qquad
 [M_t:\Ga_q]=s^2\prod_{\substack{\ell\ \mathrm{prime}\\ \ell\mid |s|}}
                \big(1-\ell^{-2}\big).
 \qedhere
\]
\end{proof}

\section{Dense rational groups containing a unipotent}\label{sec:dense}

We now prove Theorem~\ref{thm:dense}. For
\(P\in\mathrm{GL}_2(\Q)\) write \(G^P=P^{-1}GP\). This operation
preserves real density, since it extends to a homeomorphism of
\(\SL(\R)\). Our first task is to find a ring \(R=R(S)\)
and a single integer \(m>0\) such that a rational conjugate of
\(G\) contains \(\Ga(m,R)\). At this stage other entries of the
group may still lie outside \(R\). A further change of basis will
put the whole group inside \(\SL(R)\).

\subsection{Real density and normalization}

\begin{lemma}\label{den:density}
A subgroup \(H\le\SL(\R)\) containing \(U(1)\) is dense if and
only if it has an element \(g\) with \(0<|g_{21}|<1\).
\end{lemma}

\begin{proof}
The set \(0<g_{21}<1\) is nonempty and open.
For the converse, if the first column of \(g\) is
\((a,c)^{\mathsf T}\), then
\begin{equation}\label{den:transvection}
 gU(y)g^{-1}=
 \begin{pmatrix}1-yac&ya^2\\-yc^2&1+yac\end{pmatrix}.
\end{equation}
Iterate \(g\mapsto gU(1)g^{-1}\). The absolute lower left entries
are \(|c|^{2^n}\), positive and tending to zero. For any \(x\in\R\)
and any first column \((a',c')^{\mathsf T}\) in this sequence,
left multiplication by \(U(\lfloor(x-a')/c'\rfloor)\) makes the
first entry differ from \(x\) by less than \(|c'|\). We obtain
first columns converging to \((x,0)^{\mathsf T}\). Applying
\eqref{den:transvection} with \(y=1\) to the adjusted matrices
gives \(U(x^2)\in\overline H\). Inversion gives all of \(U(\R)\).

A subgroup containing all upper shears and one \(g\) with \(c\ne0\)
contains \(U(-a/c)g\), whose first column is \((0,c)^{\mathsf T}\).
Conjugation by that matrix takes \(U(y)\) to \(L(-c^2y)\).
The two families generate, since over a field
\begin{equation}\label{den:three}
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
   =U((a-1)/c)L(c)U((d-1)/c)
   \qquad (ad-bc=1,\ c\ne0).
\end{equation}
If \(c=0\), first multiply by \(L(1)\) on the left.
Applying this to \(\overline H\) proves density.
\end{proof}

Suppose now that \(G\le\SL(\Q)\) is dense in \(\SL(\R)\) and contains
\(u\ne I\) of trace \(2\). Then \(N=u-I\) satisfies \(N^2=0\).
Take a coordinate vector \(v\) with \(Nv\ne0\). The columns
\(Nv,v\) are independent, since applying \(N\) to a linear
relation forces the coefficient of \(v\) to vanish. This basis
puts \(u\) in the form \(U(1)\). In the resulting group choose
a matrix with first column \((a,c)^{\mathsf T}\), \(0<|c|<1\),
using Lemma~\ref{den:density}. Change basis once more by \(U(a/c)\).
This fixes \(U(1)\) and takes that first column to \((0,c)^{\mathsf T}\).
Write \(H\) for the resulting group and \(g_0\) for the chosen
matrix in these coordinates. Thus
\begin{equation}\label{den:pivot}
 U(1),g_0\in H,\qquad (g_0)_{11}=0,\qquad
 (g_0)_{21}=c,\qquad 0<|c|<1 .
\end{equation}

\subsection{One principal level for arbitrary support}

Put
\[
 S=\{p\text{ prime}:p\mid\dn(g_{21})\text{ for some }g\in H\},
 \qquad R=R(S).
\]
This set is nonempty by \eqref{den:pivot}. A rational number
belongs to \(R\) precisely when all primes of its reduced
denominator belong to \(S\). Indeed the condition is preserved by
ring operations and gives an expression as an integer times a
finite product of inverted primes. In particular \(g_{21}\in R\)
for every \(g\in H\).

\paragraph{Retaining denominators}
Given \(x\in\Q^\times\) and an integer \(t>1\), let \(r=x/t^k\)
for \(k\) sufficiently large that \(0<|r|<1\) and
\(|\operatorname{num}(x)|<2^k\), where \(\operatorname{num}\) denotes
the reduced numerator. We have
\begin{equation}\label{den:retain}
       \dn(x)\mid\dn(r),\qquad R_t\subseteq R_{\dn(r)} .
\end{equation}
The first assertion follows from \(x=t^kr\). For the second,
\(t^k\mid|\operatorname{num}(x)|\,\dn(r)\) by clearing the
denominators. If any \(p\mid t\) were absent from \(\dn(r)\),
then \(p^k\mid\operatorname{num}(x)\), which is impossible.

\begin{lemma}\label{den:upper}
Under \eqref{den:pivot} one has \(U(R)\subseteq H\).
\end{lemma}

\begin{proof}
First \(0<c^2<1\), so Theorem~\ref{thm:main} and
Lemma~\ref{alg:square} give \(U(R_{t_0})\subseteq H\)
with \(t_0=\dn(c^2)>1\).
For any \(g\in H\) with \(b=g_{21}\ne0\), apply
\eqref{den:retain} to \(x=-b^2\), \(t=t_0\).
The matrix \(B=gU(t_0^{-k})g^{-1}\) belongs to \(H\), has trace
\(2\), and has lower left entry \(r=-b^2/t_0^k\).
As in the proof of Lemma~\ref{alg:square}, it equals
\(U(z)L(r)U(-z)\) with \(z=(B_{11}-1)/r\). Thus every upper
translation in \(\Ga_r\) belongs to \(H\).
By Theorem~\ref{thm:main}, \(H\) contains \(U(R_{\dn(r)})\),
hence \(U(R_{\dn(b)})\) because \(\dn(b)^2=\dn(-b^2)\mid\dn(r)\).
When \(b=0\) the claimed translations are integral.

In particular, for each \(p\in S\) the group contains
\(U(\Z[1/p])\). The set of upper parameters in \(H\) is additive.
For coprime positive integers \(A,B\), write \(iA+jB=1\), so
\(1/(AB)=i/B+j/A\). Combining the prime powers in any one
denominator by this identity proves the assertion, even for
infinite \(S\).
\end{proof}

\begin{proposition}\label{den:principal}
In the coordinates \eqref{den:pivot}, put \(m=\operatorname{num}(c^2)>0\).
Then \(\Ga(m,R)\le H\).
\end{proposition}

\begin{proof}
Fix \(Z=I+mX\) of determinant one with \(X\in M_2(R)\).
Choose a nonempty finite subset of \(S\) containing every prime of
the denominators of the four entries of \(X\), and call the product
of the chosen primes \(t\). Thus \(t>1\) and \(X\in M_2(R_t)\).
Apply \eqref{den:retain} with \(x=-c^2\), obtaining \(r=-c^2/t^k\).
By Lemma~\ref{den:upper}, \(U(t^{-k})\in H\), and now
\eqref{den:transvection} gives the exact lower shear
\[
             g_0U(t^{-k})g_0^{-1}=L(r).
\]
Consequently \(\Ga_r\le H\). Write \(r=s'/t'\) in lowest terms.
We have \(R_t\subseteq R_{t'}\) and
\[
                   m=s'\left(-\frac{t^k\dn(c^2)}{t'}\right).
\]
The parenthesized factor lies in \(R_{t'}\), so
\(Z\in\Ga_1(s',R_{t'})=\Ga_r\) by Theorem~\ref{thm:main}.
The level \(m\) was fixed by \(g_0\) before choosing \(Z\) and is
independent of the finite set of primes used for \(X\).
\end{proof}

\subsection{An invariant lattice and the change of level}

\begin{lemma}\label{den:lattice}
Let \(R\subseteq\Q\) be a subring containing \(1\). Suppose that
every lower left entry of \(H\le\SL(\Q)\) belongs to \(R\), and at
least one is nonzero. There is a matrix
\(P=\begin{pmatrix}1&b\\0&r\end{pmatrix}\), \(b\in\Q\),
\(r\in\Z\setminus\{0\}\), for which \(H^P\le\SL(R)\).
\end{lemma}

\begin{proof}
Let \(A\) be the additive subgroup of \(\Q^2\) generated by the
first columns \(he_1\), \(h\in H\), and let \(B\) be its projection
to the second coordinate. We have \(hA=A\) for each \(h\in H\) and \(0\ne B\subseteq R\).
For all \(v,w\in A\),
\[
                           \det(v,w)\in B .
\]
Indeed if \(v=he_1\), the determinant is the second coordinate of
\(h^{-1}w\in A\), and additivity proves the general case.

Let \(r\) generate \(B\cap\Z\), which is nonzero because the reduced
numerator of every \(y\in B\) belongs to \(B\). Then \(y/r\in R\)
for every \(y\in B\). In fact, writing \(y=a/d\) in lowest terms,
one has \(r\mid a\) and \(1/d\in R\) by B\'ezout applied to \(a,d\).
Choose \(w=(b,r)^{\mathsf T}\in A\).
For \(v=(x,y)^{\mathsf T}\in A\) its coordinates in the basis
\(e_1,w\) are
\[
              \frac{\det(v,w)}r=x-b\,\frac yr,\qquad \frac yr ,
\]
both in \(R\). The two basis vectors belong to \(A\), so their
images under every \(h\in H\) have coordinates in \(R\). This gives
the asserted matrix \(P\). In particular the \(R\)-span of these
vectors is an invariant free \(R\)-module of rank two.
\end{proof}

If \(\Ga(m,R)\le H\) and \(P\in\mathrm{GL}_2(\Q)\), take positive
integers \(u,v\) clearing \(P,P^{-1}\) respectively, so \(uP\)
and \(vP^{-1}\) have entries in \(R\). For \(X\in M_2(R)\),
\[
             P(I+muvX)P^{-1}=I+m(uP)X(vP^{-1}).
\]
Restricting to determinant one proves \(\Ga(muv,R)\le H^P\).
With \(R=R(S)\) as above, Proposition~\ref{den:principal} and
Lemma~\ref{den:lattice} therefore give
\(\Ga(muv,R)\le H^P\le\SL(R)\). Composing the changes of basis
proves the forward implication in Theorem~\ref{thm:dense}.

\paragraph{The reverse implication}
Suppose \(\Ga(m,R(S))\le G^P\le\SL(R(S))\), with \(m>0\)
and \(p\in S\). Then \(G^P\) contains \(U(m)\) and \(L(m/p^j)\)
for all \(j\ge0\). The former gives a nonidentity unipotent in
\(G\), since trace and identity are preserved by conjugation.
Changing basis by \(\diag(m,1)\) takes this pair to \(U(1)\)
and \(L(m^2/p^j)\). Choose \(p^j>m^2\) and apply
Lemma~\ref{den:density}. Real density passes back to \(G\).

\subsection{The prime set and commensurability}

For \(g\in\SL(\Q)\) write \(D(g)\) for the least positive common
denominator of the entries. Every integer clearing the entries
is a multiple of \(D(g)\). We call \(G\) unbounded at \(p\) if
the values \(v_p(D(g))\) for \(g\in G\) are unbounded. Equivalently,
for every \(j\) some entry of some element of \(G\) has reduced
denominator divisible by \(p^j\), since \(D(g)\) is a least common
multiple.

\begin{proposition}\label{den:support}
If \(G^P\) is a congruence subgroup of \(\SL(R(S))\), then
\[
                   S=\{p\text{ prime}:G\text{ is unbounded at }p\}.
\]
\end{proposition}

\begin{proof}
Choose positive integers \(u,v\) with \(uP,vP^{-1}\) integral.
Then \(D(P^{-1}gP)\mid uvD(g)\). Interchanging \(P,P^{-1}\)
shows that the valuations in either basis differ by at most
\(v_p(uv)\). In the basis for the congruence subgroup, all entry
denominators are supported on \(S\). Conversely, for each \(p\in S\)
the level \(m\) supplies every \(U(m/p^j)\). Taking
\(j=k+v_p(m)\) gives denominator \(p^k\).
\end{proof}

\begin{proposition}\label{den:canonical}
If \(G^P\) is a congruence subgroup of \(\SL(R(S))\), then in the
original coordinates \(G\) is commensurable with \(\SL(R(S))\).
In particular
\[
                         [\La:G\cap\La]<\infty .
\]
These conclusions hold for arbitrary \(S\).
\end{proposition}

\begin{proof}
For any unital subring \(R\subseteq\Q\) and integer \(m>0\),
\(R/mR\) has at most \(m\) elements. Indeed, take representatives
of any finite set of distinct classes. Their integer span \(A\)
is cyclic, by clearing one common denominator. Their classes in
\(A/mA\) must still be distinct, and there are at most \(m\)
such classes. Thus reduction of four entries modulo \(mR\) takes
only finitely many values on \(\SL(R)\). Two elements with the
same reduction differ by an element of \(\Ga(m,R)\), so every
congruence subgroup has finite index.

We next check that every rational change of basis preserves the
commensurability class of \(\SL(R)\). More generally, suppose all
\(g\) in a subgroup \(J\le\SL(\Q)\) satisfy \(dg\in M_2(R)\)
for one fixed integer \(d>0\). Record the four entries of \(dg\)
modulo \(d^2R\). Equal records for \(g,h\) give \(h-g\in dM_2(R)\).
Since \(dg^{-1}\) also has entries in \(R\),
\[
                 g^{-1}h=I+g^{-1}(h-g)\in\SL(R).
\]
There are therefore only finitely many cosets of \(J\cap\SL(R)\)
in \(J\). Apply this with \(J=\SL(R)^P\) and \(d=uv\), for the
integers clearing \(P,P^{-1}\) above. Applying it also with
\(P^{-1}\) and conjugating back gives the other finite index.

Take \(R=R(S)\). The preceding two facts and transitivity of
commensurability give the claim in the original coordinates.
Since \(\La\le\SL(R)\), the cosets of \(\La\cap G\) in \(\La\)
inject into those of \(\SL(R)\cap G\) in \(\SL(R)\).
\end{proof}

\subsection{Integral coset representatives}

The next factorization is independent of Theorem~\ref{thm:main}.
It gives the coset correspondence used for the index of the
integral section and the finite generation argument.

\begin{proposition}\label{den:product}
For any reduced \(q=s/t\), \(t>1\), one has
\[
     M_t=\Ga_q\La=\La\Ga_q,\qquad
     [M_t:\Ga_q]=[\La:\La\cap\Ga_q],
\]
where the indices may be infinite.
\end{proposition}

\begin{proof}
Let \(B\) be the ring of rationals with denominators coprime to
\(t\). We have \(B\cap R_t=\Z\). We say a rational matrix can
be approximated if for each integer \(k>0\) some element of
\(\Ga_q\) differs from it entrywise by elements of \(kB\).
For each nonzero \(\delta\in B\), every residue modulo \(\delta B\)
has an integer representative. Indeed \(\delta B=bB\), where \(b\)
is the part of the absolute numerator of \(\delta\) supported on
primes of \(t\). Every denominator in \(B\) is invertible modulo
\(b\). In particular an integer modulus suffices to specify
arbitrary precision at these primes.

Approximable determinant-one matrices form a group. Inversion
is linear in the entries for these matrices. For a product of
two or three factors choose a common positive integer \(d\)
bringing their entries into \(B\) upon multiplication by \(d\).
Approximate each factor modulo \(kd^2 B\). The approximations
also have entries in \(d^{-1}B\), so telescoping gives an error in
\(kB\) for the product, since each error term has at most two
other factors. This argument also applies to any particular choice
of factors and approximations with those denominator bounds.

Write
\[
          N_x(y)=U(x)L(y)U(-x)
             =\begin{pmatrix}1+xy&-x^2y\\y&1-xy\end{pmatrix}.
\]
Fix an integer \(d>0\). We claim there is a single \(x\in B\)
for which \(N_x(y)\) and \(N_{x+1}(y)\) can be approximated for
every \(y\) with \(dy\in B\).
Take \(g=(L(q)U(-1))^n\) with first column
\((a,c)^{\mathsf T}=(X,Y)^{\mathsf T}/t^n\).
The integral recurrence in Proposition~\ref{alg:window} uses
only reducedness to give \((Y,t)=1\), for either sign of \(q\)
and without the restriction \(|q|<4\).
Hence \(x=a/c\in B\). We may take \(n\) so large that
\(c^{-2}=t^{2n}/Y^2\in dB\), since every prime of \(d\)
not dividing \(t\) is a unit in \(B\).

For \(dy\in B\), we have \(yc^{-2}\in B\). By the residue
observation choose an integer \(j\) with
\[
            j\equiv-yc^{-2}\pmod{kc^{-2}B}.
\]
Then \(-c^2j-y\in kB\). By \eqref{den:transvection},
\(gU(j)g^{-1}=N_x(-c^2j)\), so this element approximates
\(N_x(y)\) modulo \(kB\). Conjugating it by \(U(1)\) gives the
same conclusion for \(x+1\). This proves the claim.

For any \(z\in\Q\), choose \(d>0\) with \(dz\in B\) and take
the associated \(x\). Direct multiplication gives
\[
 U(z)=N_x(-1)N_{x+1}(-z)N_x(1).
\]
Thus every upper shear can be approximated. The identity
\(L(z)=U(-x)N_x(z)U(x)\) gives all lower shears too.
Equation~\eqref{den:three} now gives every element of \(\SL(\Q)\).

Finally let \(g\in M_t\) and take \(d>0\) with \(dg\in M_2(B)\).
Choose \(h\in\Ga_q\) agreeing with \(g\) modulo \(dB\).
The difference \(h^{-1}-g^{-1}\) has entries in \(dB\), whence
\[
             h^{-1}g=I+(h^{-1}-g^{-1})g\in\SL(B).
\]
It also belongs to \(M_t\), so it lies in \(\La\). This proves
\(M_t=\Ga_q\La\), and inversion gives the other product.
Consequently \(\lambda(\La\cap\Ga_q)\mapsto\lambda\Ga_q\)
is a bijection from the cosets in \(\La\) to those in \(M_t\).
\end{proof}

\paragraph{Finite generation}
For a finitely generated subgroup of \(\SL(\Q)\) the primes in
the denominators of the generator entries form a finite set.
Products and inverses introduce no new denominator primes. Thus
Proposition~\ref{den:support} implies that \(S\) is finite whenever
\(G\) in Theorem~\ref{thm:dense} is finitely generated.

Conversely, for finite \(S\) put \(T=\prod_{p\in S}p\).
We have \(R(S)=R_T\), since \(1/T\) is a product of the \(1/p\)
and \(1/p=(T/p)/T\). The group \(\La\) is generated by \(U(1)\)
and \(\begin{pmatrix}0&-1\\1&0\end{pmatrix}\) by the Euclidean
algorithm on first columns. If \(T>1\), Proposition~\ref{den:product}
gives \(M_T=\La\Ga_{1/T}\), so \(M_T\) is finitely generated as
well. The group \(G^P\) has finite index in \(M_T\), hence is
finitely generated by Schreier's lemma. So is \(G\).
Together with Propositions~\ref{den:support} and~\ref{den:canonical}
this completes Theorem~\ref{thm:dense}. The formal statement
\code{PaperIV.canonical} includes commensurability for infinite
\(S\) and finite index of \(G\cap\La\) in \(\La\).

\subsection{Integral sections and commensurators}

\begin{corollary}\label{den:section}
For \(q=s/t\) in lowest terms with \(0<|q|<4\), put
\(H_q=\Ga_q\cap\La\). Then
\[
 \begin{aligned}
  \{z\in\Q:U(z)\in\Ga_q\}&=R_t,\\
  H_q&=\{\lambda\in\La:\lambda e_1\equiv e_1\pmod{s\Z^2}\},\\
  \left[\La:H_q\right]&=s^2\prod_{p\mid s}(1-p^{-2}).
 \end{aligned}
\]
If \(t>1\), then \(H_q\) is discrete and Zariski dense in
\(\SL(\R)\), and its real commensurator contains the dense group
\(\Ga_q\).
\end{corollary}

\begin{proof}
The first two equalities follow from Theorem~\ref{thm:main} and
\(sR_t\cap\Z=s\Z\), the latter by \((s,t)=1\). In particular
\(U(1/t)\in\Ga_q\), with a nonintegral parameter when \(t>1\).
The index follows from Proposition~\ref{den:product} for \(t>1\)
and directly from Theorem~\ref{thm:main} for \(t=1\).

Discreteness holds by integrality. For Zariski density,
\(H_q\) contains \(U(1)\) and \(L(s)=L(q)^t\). If a polynomial
\(f\) in the four real entries vanishes on \(H_q\), consider the
set of \(g\) such that \(f(gh)=0\) for all \(h\in H_q\). It contains
the identity and is stable under right multiplication by \(H_q\).
For any such \(g\) and \(h\in H_q\), the polynomial
\(z\mapsto f(gU(z)h)\) vanishes on the integers, hence identically.
The set is therefore also stable under every \(U(z)\), \(z\in\R\).
Together with \(L(s)\) these generate \(\SL(\R)\) by the argument
of Lemma~\ref{den:density}, so \(f\) vanishes on \(\SL(\R)\).

For any \(J\le\SL(\Q)\) and unital subring \(R\subseteq\Q\),
\[
            J\ \le\ \Comm_{\SL(\R)}(J\cap\SL(R)).
\]
Indeed each \(j\in J\) conjugates \(\SL(R)\) to a commensurable
group by the bounded-denominator argument of
Proposition~\ref{den:canonical}. Intersecting both groups with
\(J\) preserves commensurability, since the new coset spaces
inject into the old ones. As \(jJj^{-1}=J\), this gives the
displayed inclusion. Take \(J=\Ga_q\) and \(R=\Z\).
When \(t>1\), the small nonzero entries constructed in
Proposition~\ref{alg:window} for \(|q|\) and Lemma~\ref{den:density}
give real density of \(\Ga_q=\Ga_{|q|}\).
\end{proof}

For a general \(G\) as in Theorem~\ref{thm:dense},
Proposition~\ref{den:canonical} gives finite index of its integral
section in \(\La\), and the same commensurator inclusion applies.
The explicit column and index formulas above concern the marked
pairs. The argument for the commensurator uses rational matrices
and the specified intersection. It gives no classification of
arbitrary discrete Zariski dense subgroups of \(\SL(\R)\) with
dense commensurator.

\clearpage
\section{Formal statements and verification}\label{sec:scope}

The \href{https://github.com/wingsyuyi-satori/math-research/tree/main/rational-arithmeticity/lean}{companion Lean project}
contains a statement file \code{Challenge.lean}, which imports
only Mathlib, and a proof entry point \code{Solution.lean}.
Each result is stated in coordinates and in the language of
subgroups over quotient rings. These are the closed declarations
in the namespace \code{PaperIV.Registry}.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Result} & \textbf{Entrywise form} & \textbf{Group form}\\
\midrule
Theorem~\ref{thm:main} & \code{pair\_entrywise} & \code{pair\_stabilizer}\\
Theorem~\ref{thm:dense} & \code{dense\_entrywise} & \code{dense\_congruence}\\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{The generated group}
The definition of \code{pair} uses ordinary subgroup generation.
The rational number type supplies the signed numerator and the
positive denominator in lowest terms. In the group formulation,
\code{gammaOne} takes the inverse image of the stabilizer of the first
basis vector over \(R_t/sR_t\). This also covers \(|s|=1\).
The index statement asserts finiteness of the coset space and computes
its cardinality. The declarations \code{test\_correct} and
\code{reciprocal} verify the membership test and, for \(t>1\),
the translation \(U(1/t)\), respectively.

\paragraph{The dense subgroup}
The definition of \code{realDenseUnipotent} uses the topology on the
real matrix group and a matrix \(u\ne I\) with \(u-I\) nilpotent.
In \code{congruentOver}, a single rational change of basis and a
single positive level work for the entire subgroup. The containment
is \(\ker(\mathrm{red}_m)\subseteq H\) for a subgroup
\(H\le\SL(R(S))\). No finite generation assumption is imposed.
The definition of \code{unboundedPrimes} tests the \(p\)-adic norms
of the matrix entries. The group formulation also gives
commensurability with \(\SL(R(S))\) for infinite \(S\).

\paragraph{Correspondence with the proof}
The argument follows the Lean construction. The same maximum-entry
height is used throughout. The source comments identify local
declarations. This table lists the main entry points.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Sections} & \textbf{Argument} & \textbf{Selected Lean modules}\\
\midrule
\ref{sec:algebra}--\ref{sec:geometry} & Translation and reduction & \code{IVBase.Translation}, \code{CoreMinimal}\\
\ref{sec:alphabet}--\ref{sec:growth} & Codes and real growth & \code{GrowthAlphabet}, \code{GrowthFinish}\\
\ref{sec:slab}--\ref{lie:packing} & Word estimate & \code{SpecSlab}, \code{FlatGate}, \code{FlatResult}\\
\ref{sec:rectangles}--\ref{sec:fullplace} & Congruences and growth & \code{SpecLattice}, \code{SpecGrowth}\\
\ref{sec:mix}--\ref{sec:scales} & Mixing and iteration & \code{SpecCombine}, \code{CoreMoments}, \code{IVBridge}\\
\ref{sec:return}--\ref{sec:smooth} & Column and translation & \code{ReturnCount}, \code{XuSupply}, \code{CoreClosure}\\
\ref{sec:dense} & Uniform level and support & \code{DenseForward}, \code{DenseLattice}, \code{DenseFinite}\\
\bottomrule
\end{tabular*}
\end{center}

The text groups intermediate calculations and uses asymptotic
notation for some polynomial losses. Theorem~\ref{sm:supply} is
cited in print. The formal proof includes the port of Xu's
development \cite{Xu} and obtains \code{PaperIV.prime\_supply}
from \code{Erdos821.Final.supply}. Neither main result takes a
prime estimate, a Riemann hypothesis or a spectral gap as an assumption.

\paragraph{Checks and provenance}
With Lean and Mathlib 4.35.0, run \code{lake exe cache get},
\code{lake build Solution} and \code{python verify.py}.
The four statement placeholders in \code{Challenge.lean} are
isolated from the solution. The exported proofs were compared
with those targets and replayed by six kernel checks. The only
axioms reported for the four proofs are \code{propext},
\code{Classical.choice} and \code{Quot.sound}.
These checks certify formal declarations. Comparing their meaning
with the mathematics and checking the exposition remain tasks for
the reader. OpenAI Codex assisted with the derivations, formalization,
testing and writing.

\clearpage
\phantomsection

\end{document}